\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{graphicx}
\usepackage[hidelinks,hyperfootnotes=false,pdftitle={The Limits of Rational Expectations: Belief Misspecification, Equilibrium Robustness, Learning, and Welfare},pdfauthor={Tohid Atashbar}]{hyperref}
\DeclareTextCommandDefault{\textasteriskcentered}{\ensuremath{*}}
\DeclareTextCommandDefault{\textbullet}{\ensuremath{\bullet}}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\theoremstyle{definition}

\newcommand{\prog}[1]{\nolinkurl{#1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\clip}{\mathrm{clip}}
\newcommand{\dist}{\mathrm{dist}}
\makeatletter
\renewcommand{\@fnsymbol}[1]{\ensuremath{\ifcase#1\or *\or \dagger\or \ddagger\else\@ctrerr\fi}}
\makeatother
\title{{\normalsize The Limits of Economic Policy --- Research Series, Paper II\thanks{This paper is Paper II of the research series \emph{The Limits of Economic Policy}. All eight papers of the series are work in progress; for the most recent version of each, readers should check its GitHub repository: Paper~I, \emph{The Limits of Economic Reform}, \url{https://github.com/tatashbar/limits-of-economic-reform}; Paper~II, \emph{The Limits of Rational Expectations}, \url{https://github.com/tatashbar/limits-of-rational-expectations}; Paper~III, \emph{The Limits of Policy Counterfactuals}, \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}; Paper~IV, \emph{The Limits of Economic Aggregation}, \url{https://github.com/tatashbar/limits-of-economic-aggregation}; Paper~V, \emph{The Predictive Limits of Nash Equilibrium}, \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}; Paper~VI, \emph{The Limits of Market Stability}, \url{https://github.com/tatashbar/limits-of-market-stability}; Paper~VII, \emph{The Limits of Mechanism Design}, \url{https://github.com/tatashbar/limits-of-mechanism-design}; Paper~VIII, \emph{The Limits of AI and the Value of Human Judgment in Economic Policy}, \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}.}}\\[1.2ex] The Limits of Rational Expectations\\[0.6ex] \large Belief Misspecification, Equilibrium Robustness, Learning, and Welfare}
\author{Tohid Atashbar\thanks{ORCID 0009-0006-9907-2777. The views expressed in this paper are those of the author and do not necessarily represent the views of the IMF, its Executive Board, or IMF management.}}
\date{Version 2.2, 19 December 2026\\[1.2ex] {\normalsize This is ongoing work. For the most recent version, check \url{https://github.com/tatashbar/limits-of-rational-expectations}.}}
\begin{document}
\lefthyphenmin=2 \righthyphenmin=3
\maketitle

\begin{abstract}
\noindent How far can equilibria move when each type's conditional probabilities are wrong by at most $e$ in total variation? For quadratic losses around peer-set targets, a least fixed point gives the attained worst-case distance between equilibrium sets under correct and wrong beliefs; it is $e/(1-\gamma+\gamma e)$ when at least two agents with equal stakes have targets moving at most $\gamma<1$ times the largest peer change. We extend this to constrained scalar choices, bound within a factor of two what one shared statistical model can do, and give exact welfare and regret bounds. When investment buys a chance of a conclusive test, learning corrects the belief, not the stock built before it: for a worthless project, with a permanent stock, a test probability equal to investment and no cleanup cost for the investor, the worst expected long-run price gap tends to $1-\exp(-1)$ as the error vanishes, though at each fixed date it tends to zero. Charging the investor a fixed share of cleanup costs makes this gap of order $e$ as the error vanishes, or $\sqrt e$ if the test probability is the square root of investment. This is Paper~II of the series ``The Limits of Economic Policy'', which has eight papers; the footnote on page~1 lists them with their repositories. The paper has not yet been peer reviewed.
\end{abstract}


\section{Introduction}\label{sec:intro}

How far can small belief errors move an economy? The answer depends on how strongly agents react to each other. Suppose each agent's ideal action changes by at most $\gamma$ times the largest change among peers, and the agent's conditional probabilities are wrong by at most $e$ in total variation. With at least two agents, equally weighted squared losses and $0\le\gamma<1$, the largest possible distance from an equilibrium under the subjective beliefs to the nearest equilibrium under the correct beliefs (and in the other direction), taken over all such economies and measured on a unit scale, is exactly
\[
F(e)=\frac{e}{1-\gamma+\gamma e}
\]
(Corollary~\ref{cor:row}). For $e=1\%$, it is $1.98\%$ at $\gamma=0.5$ and $50.25\%$ at $\gamma=0.99$. At $\gamma=1$ the worst displacement is one for every positive $e$. These are attainable upper limits over a class. A particular economy can be much less sensitive. Figure~\ref{fig:displacement} shows these worst-case displacements together with a critical nonlinear example.

\begin{figure}[t]
\centering
\includegraphics[width=0.82\linewidth]{worst_case_displacement.pdf}
\caption{Exact worst-case displacements with a common error $e$ and equal stakes ($\kappa=1$), computed from the closed forms. Linear curves: $H_i(v)=\gamma\max_{j\ne i}v_j$. Nonlinear curve: $H_i(v)=h(\max_{j\ne i}v_j)$ with the critical peer response $h(s)=s-s^2/2$ (critical means $h'(0)=1$).}\label{fig:displacement}
\end{figure}

A vector recursion gives, in each direction, a bound on the distance between the equilibrium sets under correct and under subjective beliefs that holds for every economy of the class, also with multiple equilibria, and is attained by some economy of the class; every equilibrium has a counterpart within that distance (Theorem~\ref{thm:exact}). For families of such classes, including networks of growing size, the worst displacement tends to zero with the error if and only if the stake ratios are bounded and the peer-response bounds satisfy a uniform gap condition (Theorem~\ref{thm:uniform}). With equal stakes, at $1\%$ error and $\gamma=0.99$, the worst-case loss of average welfare approaches about $0.2501$ on a unit scale as the network grows (a supremum over network size; Theorem~\ref{thm:aggregate}), while each agent's regret at fixed peer actions is at most $0.0001$.

The text then extends this calculation in four directions. Section~\ref{n3:sec} replaces quadratic losses by constrained scalar choices whose marginal utility has bounded curvature. An explicit map again has a least fixed point that is the exact worst case over the class (Theorem~\ref{n3:thm4}), and a uniform test allows large stakes where borrowing limits make the feasible intervals narrow (Theorem~\ref{n3:thm5}). Section~\ref{n4:sec} asks which errors one shared statistical model can produce together: with a common prior or a shared likelihood the worst displacement lies between one half of an explicit fixed-point bound and that bound, with equality for two classes of responses (Theorem~\ref{n4:thm8}), and for linear peer effects an expected number of visits decides uniform robustness (Theorem~\ref{n4:thm9}). Section~\ref{sec:transition} adds the exact private regret of one decision maker who optimizes under a wrong prior (Proposition~\ref{n5:prop-regret}). Sections~\ref{n7:sec7} and~\ref{n8:sec8} turn to learning: one long-lived investor's investment buys a chance of a conclusive public test, while others pay to clean up a stock that the investment creates. Learning corrects the wrong prior, but the stock built before learning stays. When the project is in fact worthless, with a permanent stock and a test probability equal to the investment, the worst expected price gap tends to $1-\exp(-1)\approx0.63$ when time is taken to infinity before the error goes to zero, and to zero in the other order (Corollary~\ref{n7:cor-central}). If the investor pays a fixed positive share of future cleanup costs, the stock is at most of order $e$ for errors below an explicit cap and tests whose probability grows at most linearly in the investment (Theorem~\ref{n8:thm21}); as the error tends to zero, the long-run gap is of order $e$ when the test probability equals the investment (Theorem~\ref{n8:thm22}) and of order $\sqrt e$ when it is the square root of the investment (Theorem~\ref{n8:thm23}).

The results hold for the classes defined in Sections~\ref{sec:model}, \ref{sec:frontier}, \ref{n3:sec} and~\ref{n4:sec} and for the investment model of Sections~\ref{n7:sec7} and~\ref{n8:sec8} (one investor, a conclusive test whose probability does not depend on the quality, and a wrong initial prior as the only misspecification); the question for unrestricted models of rational expectations remains open. Section~\ref{sec:earlier} relates the results to earlier work. Closeness of conditional beliefs type by type appears qualitatively in the characterization of strategically close priors by Kajii and Morris (1998); the tools of the proofs (maximal coupling, comparison with the least fixed point of a monotone map, Brouwer's theorem on an invariant box) are standard, and the sufficiency half of the uniform test follows from the uniform small-gain theorem of Mironchenko, Kawan and Gl\"uck (2021). The curvature bound combines the coupling with the familiar division of a change of marginal utility by a curvature bound (Chaudhuri, Monteleoni and Sarwate, 2011); whether given posteriors admit a common prior is a linear question (Rodrigues-Neto, 2012; see also Samet, 1998, and Feinberg, 2000); the matrix of the expected-visits test has the form of the interaction structure of Golub and Morris (2020); and distorting a productive action to buy information is the active-learning motive of Grossman, Kihlstrom and Mirman (1977) and Easley and Kiefer (1988). What this text adds is an attained worst-case frontier for whole equilibrium sets under a per-type total-variation cap, also for constrained choices with bounded curvature; the necessity half of the uniform test across dimensions; rates at critical network components; the effect of a shared model on the attainable displacement; exact bounds along adjustment and learning paths; exact worst-case welfare and regret bounds; and, for investment that buys information, exact bounds on the stock built before learning and on the price it leaves, and their order when the investor bears a share of the cleanup cost.

Section~\ref{sec:model} sets out the model and Section~\ref{sec:frontier} the class and Theorem~\ref{thm:exact}, proved in Section~\ref{sec:proof}; Section~\ref{sec:uniform} gives the uniform test. Section~\ref{sec:fixed} treats a fixed economy and moving sequences. Sections~\ref{sec:rates}--\ref{sec:critical} give rates and heterogeneous effects. Sections~\ref{sec:paths}--\ref{sec:bayes} cover dynamics. Sections~\ref{sec:welfare}--\ref{sec:transition} cover welfare and policy. Section~\ref{n3:sec} treats constrained choices with general curvature, Section~\ref{n4:sec} beliefs from one shared statistical model, and Sections~\ref{n7:sec7} and~\ref{n8:sec8} investment that buys information and the sharing of cleanup costs. Section~\ref{sec:earlier} compares the results with earlier work; by the worked example of Section~\ref{sec:transition}, it also compares with the welfare bound of Ghosh (2025, Theorem~5) under misspecified Bayesian learning. Section~\ref{sec:open} lists what is proved and what remains open.

\section{What an agent knows and chooses}\label{sec:model}

Two agents can disagree because they received different signals. We call a belief mistaken only when it differs from the objective conditional law given the information the agent actually has. This distinction matters both for the size of an error and for the set of feasible errors.

Let $E=(N,X,A,U,P,I,T)$. There are $n$ agents, each with a finite set of private types $I_i$. The finite state records a type profile and any additional uncertainty. The common objective law $P$ supplies conditionals $P_{it}$ for each agent $i$ and type $t$. Subjective conditionals $Q_{it}$ need not come from a common prior. A strategy profile $x\in X=\prod_i[0,1]^{I_i}$ specifies one action in $A_i=[0,1]$ per type. Only opponents' realized actions enter an agent's target $g_{it}(x,\omega)\in[0,1]$. Write
\[
d_i(x,y)=\max_{t\in I_i}|x_{it}-y_{it}|,\qquad d_X(x,y)=\|d(x,y)\|.
\]
Use any absolute, coordinatewise monotone norm with $\|\one\|=1$. The default is the maximum norm. A weighted mean uses positive weights summing to one. Allowing zero weights gives an observable or pseudometric.

\subsection*{Preferences, optimization and equilibrium}

At a state compatible with type $t$ the payoff from $a$ is
\[
U_{it}(a,x,\omega)=-w_{it}(\omega)\bigl(a-g_{it}(x,\omega)\bigr)^2,\qquad 1/\kappa_i\le w_{it}(\omega)\le1,\quad 1\le\kappa_i<\infty.
\]
We call $w_{it}$ the stake weight and $\kappa_i$ the stake ratio of agent $i$. Thus $-1\le U\le0$. The weights are identical under both laws and independent of actions. Squaring out the loss gives the unique optimal action under a conditional law $R_{it}$,
\[
B_{R,it}(x)=\frac{\E_{R_{it}}[w_{it}g_{it}(x,\omega)]}{\E_{R_{it}}w_{it}}.\qquad X(R)=\{x\in X:x=B_R(x)\}.
\]
The static transition $T$ is simultaneous best response. Later we interpret it as adjustment by successive cohorts. A correct equilibrium is a Bayesian equilibrium under the true conditionals. Different signals can rationally produce different beliefs. Subjective equilibrium uses the same strategy consistency given each state, with subjective probabilities of those states.

\subsection*{The error budget}

Impose $\TV(Q_{it},P_{it})=\frac12\sum_\omega|Q_{it}(\omega)-P_{it}(\omega)|\le e_i\in[0,1]$ for every type. Both laws are supported on states compatible with that type. At null types specify a reference conditional as a primitive, or remove them before defining $X$. The reported result uses specified versions. A subjective law can give positive mass to an objectively null state. All rare types face the same cap. In dynamics use specified conditional kernels at every relevant public history and contemplated action. Section~\ref{sec:bayes} treats a separate on-path learning restriction.

An ex ante average cannot replace this cap for the maximum metric. A type of probability $\eta$ with a binary target can change its best response from zero to one at average cost $\eta$. For fixed type masses bounded below by $p_*>0$, an average budget $\eta$ implies a cap $\min(1,\eta/p_*)$.

\subsection*{The comparison throughout the text}

For each equilibrium under $Q$, ask how close a correct equilibrium can be. Repeating this exercise in reverse detects correct outcomes that disappear. The first calculation is the forward excess and the second is the reverse excess (Section~\ref{sec:frontier}). Each compares equilibria in the same economy. Optimizing across economies is a separate step.

\section{Restrictions and the exact frontier}\label{sec:frontier}

Fix the vector $\kappa$ and a continuous coordinatewise nondecreasing map $H:[0,1]^n\to[0,1]^n$, the peer-response bound. Require $H(0)=0$, each $H_i$ to ignore coordinate $i$, and $H(u+v)\le H(u)+H(v)$ whenever $u+v$ is in the cube. The class consists of \emph{all} the games in Section~\ref{sec:model} satisfying, in each state,
\begin{equation}\label{eq:modulus}
|g_{it}(x,\omega)-g_{it}(y,\omega)|\le H_i(d(x,y)).
\end{equation}
It includes substitutes, complements and nonmonotone targets. Examples include $\min\{1,(Ad)_i\}$ for a nonnegative matrix with zero diagonal, and increasing concave transformations, vanishing at zero and with values in $[0,1]$, of nonnegative linear peer aggregates. We allow any finite state and signal spaces, including a single type. For every admissible law, $B_R$ is continuous and maps the compact convex cube into itself. Brouwer gives a nonempty compact equilibrium set.

\subsection*{The quantity to bound}

For nonempty compact sets $S,T$ of profiles define $\Delta(S,T)=\sup_{x\in S}\inf_{y\in T}d_X(x,y)$. Write $D^E(e)$ for the supremum of $\Delta(X(Q),X(P))$ over admissible $Q$, and $F(e)$ its supremum over the class. The reverse excess interchanges the sets. Hausdorff distance takes the larger excess. For vectors, products, inequalities and scalar transformations are coordinatewise unless marked as matrix products.

\begin{theorem}[Exact error bound]\label{thm:exact}
Set
\begin{equation}\label{eq:root}
b_i=b_i(e_i)=\frac{\kappa_ie_i}{1-e_i+\kappa_ie_i},\qquad G_b(z)=b+(\one-b)H(z),\qquad r=\lim_{m\to\infty}G_b^m(0).
\end{equation}
The limit is the least fixed point of $G_b$. Every equilibrium under either law has a match under the other with $d_i\le r_i$ simultaneously. The exact class supremum of each excess and of Hausdorff distance is $\|r\|$. Each is attained. The result holds for an arbitrary vector $e$, including zeros and ones.
\end{theorem}

\paragraph{Why the factor $1-b_i$ matters.} Only the mass the laws have in common can transmit changes in peers' actions on top of the direct effect of disagreement. Adding the two effects without this factor can make a bound too large.

\subsection*{The shape restriction entails no loss}

Start instead with continuous increasing upper bounds $h_i$ in $[0,1]$ vanishing at zero and ignoring own action. Replace each by
\[
H_i(d)=\inf\Bigl\{\sum_{k=1}^m h_i(v^k):v^k\ge0,\ \sum_k v^k=d,\ m<\infty\Bigr\}.
\]
Move along the segment in each coordinate in the proportions $v^k_j/d_j$ (skip zero coordinates). This proves \eqref{eq:modulus} for every decomposition. Trimming pieces gives monotonicity and concatenating gives subadditivity. The difference bound $|H_i(u)-H_i(v)|\le H_i(|u-v|)\le h_i(|u-v|)$ gives continuity. Thus the class is unchanged.

\section{Proof and the role of selection}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
\textbf{Step 1. How probabilities enter the response.} Fix an agent $i$ and a type $t$, write $P,Q$ for the two conditional laws and $d_0=\TV(P,Q)\le e_i$. Let $C=\min(P,Q)$ (pointwise), so $C(\Omega)=1-d_0$, and $c=\int w\,dC\ge(1-d_0)/\kappa_i$. Since $w\le1$, $\E_Pw=c+\rho_P$ and $\E_Qw=c+\rho_Q$ with $\rho_P,\rho_Q\le d_0$. Hence both normalized laws $wP/\E_Pw$ and $wQ/\E_Qw$ dominate the measure $wC/(c+d_0)$, whose mass is
\[
\frac{c}{c+d_0}\ \ge\ \frac{1-d_0}{1-d_0+\kappa_id_0}\ =\ 1-b_i(d_0)\ \ge\ 1-b_i(e_i),
\]
because $b_i$ is increasing. Couple the two normalized laws so that they draw the same state on this common part (mass $\mu\ge1-b_i$) and arbitrarily elsewhere. On the common part \eqref{eq:modulus} bounds the target difference by $H_i(d(x,y))$; elsewhere it is at most one. Thus $|B_{P,it}(x)-B_{Q,it}(y)|\le\mu H_i(d(x,y))+(1-\mu)\le b_i+(1-b_i)H_i(d(x,y))$, and taking the maximum over $t$ gives
\begin{equation}\label{eq:onestep}
d(B_P(x),B_Q(y))\le G_b(d(x,y)).
\end{equation}
The endpoints follow directly, including disjoint support. For a single law the same argument gives $H$ alone.

\smallskip\noindent\textbf{Step 2. Match every equilibrium.} Iteration in \eqref{eq:root} increases and is bounded by $\one$. Continuity gives a fixed point and induction places it below every $v$ with $G_b(v)\le v$. Given $x=B_Q(x)$, the nonempty compact convex box $\{y:d_i(x,y)\le r_i\ \forall i\}$ inside $X$ is invariant under $B_P$ by \eqref{eq:onestep}. Brouwer on that box supplies a match. Interchanging $P,Q$ proves the other direction. The true replies need not be increasing. This argument is why the \emph{least} root is appropriate even in a game with many equilibria.

\smallskip\noindent\textbf{Step 3. Construct the worst economy.} Use one type per agent and one binary state bit per agent. On bit zero take $(g_i,w_i)=(H_i(x),1/\kappa_i)$, and on bit one take $(1,1)$. These targets satisfy \eqref{eq:modulus} since $u\le v+(u-v)^+$ and subadditivity bounds each signed difference. Under independent bits with probabilities $e_i$ the objective reply is $G_b$. Let agent $i$ set just its own bit probability to zero. Its TV cost is $e_i$ and subjective replies equal $H$. Zero is a subjective equilibrium, and every objective equilibrium is at least $r$, including $r$ itself as a possible match. For reverse excess start with the objective all-zero law and let each agent instead raise its own probability to $e_i$. This proves all assertions.
\end{proof}

\subsection*{Selected predictions}

With increasing replies, iteration from the bottom and top gives least and greatest equilibria. A match to the least $P$ equilibrium implies the least $Q$ equilibrium is no higher than that $P$ equilibrium plus $r$. Reverse the roles to get the absolute bound. The same proof works at the top. Step~3 attains the least-to-least bound, and replacing $g(x)$ by $\one-g(\one-x)$ attains the greatest-to-greatest bound.

For unrestricted pairs the exact bound is instead $\|R\|$ with $R=\lim_mG_b^m(\one)$. Every pair has $d\le G_b(d)$, hence $d\le R$. Compare zero with $R$ in Step~3. At zero error this can measure disagreement between two correct equilibria. It is not evidence of sensitivity of a fixed selection rule.

\section{When small errors stay small}\label{sec:uniform}

Consider any family of the full classes $(H,\kappa)$ above, with possibly unbounded finite $n$. Use a common raw cap $e$ and the maximum metric. Write $F_{\mathrm{fam}}$ for the supremum across that family. Define the primitive gap
\[
M(a)=\inf_{H,\,v\in[0,1]^n:\ \|v\|_\infty\ge a}\ \max_i\{v_i-H_i(v)\},
\]
where the infimum runs over the peer-response bounds $H$ of the family (of any dimension $n$); the stake ratios $\kappa$ do not enter it.

\begin{theorem}[Uniform test]\label{thm:uniform}
$F_{\mathrm{fam}}(e)\to0$ as $e\downarrow0$ if and only if $\sup_{(H,\kappa),i}\kappa_i<\infty$ and $M(a)>0$ for every $0<a\le1$. This is true for either excess, Hausdorff distance, and either extremal selection on the increasing subclass. For a single $H$, the gap condition is equivalent to zero being its only fixed point.
\end{theorem}

\begin{proof}
At a least root $0\le r-H(r)\le b\le e\kappa$. Positive gaps therefore suffice. Unbounded $\kappa$ gives $\sup\|r\|_\infty=1$ at every $e>0$ since $r\ge b$. For necessity of the gaps, a common effective cap $t$ has no larger effect than the common raw cap $t$. Denote its least root by $r_H(t)$.

Fix $a>0$. Choose $t>0$ so that $u=r_H(t)$ has maximum norm below $a/2$ for every class. Then $H(u)\le u-m\one$ for $m=t(1-a/2)>0$. Choose $s>0$ so that $w=r_H(s)$ has maximum norm below $m/2$ uniformly. We have $w\ge s\one$ and $H(w)\le w$.

For $\|v\|_\infty\ge a$, let $k$ be the ceiling of $\max_i(v_i-u_i)^+/w_i$, with $j$ a maximizing index. Then $k\ge1$ and $u_j+kw_j<v_j+w_j$. Split $v$ into $v\wedge u$ and $k$ copies of $(v-u)^+/k$. Each copy is at most $w$, with all partial sums in the cube. Thus
\[
H_j(v)\le H_j(u)+kH_j(w)\le u_j-m+kw_j<v_j-m/2.
\]
This proves a common positive gap without a dimension factor. For fixed $H$, compactness gives the test by observing that a nonzero $v\le H(v)$ iterates upward to a nonzero fixed point.

When the test holds, any two equilibria of one law have $d\le H(d)$, hence coincide. The same argument applies to $G_b$ because differences are bounded by $H$. All selection conventions then agree. If the test fails, monotonicity gives a positive limiting supremum $L$ as $e\downarrow0$. At $e_k=1/k$, select a class giving at least $L/2$ and apply Section~\ref{sec:proof}. This constructs the required failure sequence. A fixed class with a nonzero fixed point of $H$ needs only the fixed all-zero economy for the reverse failure.
\end{proof}

Necessity relies on the class containing the attaining economies. An individual game can obey a loose bound $H$ and still be well conditioned. For changing population weights, Section~\ref{sec:rates} gives an equivalent reformulation of uniform robustness. The sufficiency half of Theorem~\ref{thm:uniform} is also a consequence of the uniform small-gain theorem of Mironchenko, Kawan and Gl\"uck (2021, Proposition~7.1), and for a single $H$ the condition that no nonzero $v$ satisfies $v\le H(v)$ is a small-gain condition of the type used by Dashkovskiy, R\"uffer and Wirth (2007); the necessity half rests on the attaining economies of Section~\ref{sec:proof}.

\section{A fixed economy and a moving sequence}\label{sec:fixed}

\subsection*{What holds at a fixed objective model}

In every fixed game above, $D^E(e)\to0$ as $\|e\|_\infty\to0$. Otherwise compactness gives a subsequence of perturbed equilibria converging to a point a positive distance from $X(P)$. By \eqref{eq:onestep} at identical profiles their objective fixed-point residuals vanish. Continuity puts the limit in $X(P)$, a contradiction. The argument works for continuous welfare images as well.

There is an exact fixed-economy characterization. At a proposed profile $x$, minimize and maximize each $B_{Q,it}(x)$ over its conditional TV ball. The image is a compact interval by continuity and connectedness. Testing whether $x_{it}$ lies in it amounts to two linear programs on the sign of $\E_Qw(g_i(x)-x_{it})$. Since the conditional choices are independent, all tests passing is equivalent to implementability. Maximizing distance to $X(P)$ over those profiles gives $D^E(e)$, with attainment by compactness of the graph; this outer maximization is a nonconvex global problem. This procedure cannot interchange the inner and outer choices for the reverse excess.

The reverse excess tends to zero precisely when each correct equilibrium persists in every neighborhood under all sufficiently small admissible perturbations. Necessity is immediate. Sufficiency uses a finite cover of $X(P)$ by balls of half the desired radius and the minimum tolerance of their centers. At an interior regular equilibrium with smooth targets the local branch obeys
\[
\dot x=(I-D_xB_P)^{-1}\dot B,\qquad \dot B_{it}=\frac{\sum_\omega\dot P_{it}(\omega)w_{it}(\omega)(g_{it}(x,\omega)-x_{it})}{\E_{P_{it}}w_{it}}.
\]
This follows by differentiating the fixed-point equation and applying the implicit function theorem, using extensions to an open neighborhood. If all fixed points are interior and regular, isolation plus compactness makes them finite. Their branches and the forward result give local Hausdorff continuity.

\subsection*{Two agents and the same probability error}

Use the Step~3 construction with $w=1$ and $H_i(x)=\gamma x_j$, $j\ne i$. At $\gamma=1$, the all-zero objective law has the whole diagonal as equilibria. Raising both probabilities to $e>0$ leaves only $(1,1)$. Forward excess is zero, reverse excess is one, and the least selection jumps. Swapping the two laws creates a diagonal at distance up to one from the unique objective point. This forward experiment changes the economy with $e$.

For $\gamma<1$ both equilibria are unique. With the all-zero objective law their displacement is $e/(1-\gamma+\gamma e)$. At $\gamma=1/2$ the inverse Jacobian has maximum row sum $2$ and displacement tends to zero. At $\gamma_k=1-e_k$ it has row sum $1/e_k$ and displacement $1/(2-e_k)\to1/2$. Each perturbed solution lies on a continuous equilibrium branch. To make both interior take the probabilities $e_k^2$ and $e_k^2+e_k$ for $e_k\le1/2$. The formula at each probability gives the same two limits and the objective inverse row sum is $1/[1-\gamma_k(1-e_k^2)]$.

\section{Optimal rates and the cost of an error}\label{sec:rates}

The sharp bound also answers the inverse question: how small can the probability errors be if a given equilibrium movement is to be possible? This formulation permits different costs of error across agents.

\subsection*{A formula for every power and every budget}

Suppose each member has no nonzero $v\le H(v)$. For a proposed displacement $v$, define
\[
c_i(v)=\begin{cases}0, & v_i\le H_i(v),\\[1ex] \dfrac{v_i-H_i(v)}{\kappa_i(1-v_i)+v_i-H_i(v)}, & v_i>H_i(v).\end{cases}
\]
Rearrangement gives $v\le G_b(v)$ exactly when $c(v)\le e$. In that case upward iteration converges to the unique root $r\ge v$ (the root is unique by the argument in the proof of Theorem~\ref{thm:uniform}). Conversely $c(r)\le e$. Consequently for any downward closed budget set $\mathcal B$ the exact worst distance is $\sup_{v:c(v)\in\mathcal B}\|v\|$. For example a mean error budget uses $\sum_i\pi_ic_i(v)$, while a common cap uses $c_*(v)=\max_ic_i(v)$. Over any family and $0<e\le1$ the best constant for exponent $\alpha>0$ is
\begin{equation}\label{eq:constant}
C_\alpha=\sup_{(H,\kappa),\,v\ne0}\frac{\|v\|}{c_*(v)^\alpha}.
\end{equation}
No equilibrium computation enters \eqref{eq:constant}. The largest possible exponent in the sense of a supremum is $\liminf_{c_*\downarrow0}\log\|v\|/\log c_*$ over these primitives. Indeed each smaller exponent bounds the ratio near zero and each larger one fails along a sequence. Equation~\eqref{eq:constant} tests attainment at the endpoint. For arbitrary multiplicity use $\inf_{G_b(u)\le u}\|u\|=\|r\|$ instead. For any varying weighted metric, uniform robustness is equivalent to the existence, for each $a>0$, of a common positive cap and such a supersolution of norm below $a$ in every class; this is a reformulation of the definition, not a test on the primitives like Theorem~\ref{thm:uniform}.

\subsection*{Clipped linear networks}

For $H(v)=\min(\one,Av)$, $A\ge0$ with zero diagonal, robustness at fixed $A$ is equivalent to spectral radius $\rho(A)<1$. Below one, $(I-A)^{-1}=\sum_{j\ge0}A^j\ge0$ rules out nonzero postfixed vectors. At or above one, scale a nonnegative Perron vector into the cube to obtain one. Below one, writing $D=\mathrm{diag}(\one-b)$,
\[
r\le(I-DA)^{-1}b,\quad\text{with equality whenever } A(I-DA)^{-1}b\le\one\ \text{(no clipping binds)};
\]
and $r\le e(I-A)^{-1}\kappa$ for a common cap $e$.
The last inequality always holds below the threshold by $r\le e\kappa+Ar$. As $e\downarrow0$, clipping disappears and $r/e\to(I-A)^{-1}\kappa$. The best exponent is one, with global constant $\|(I-A)^{-1}\kappa\|$. Take its supremum for a family of subcritical networks. For $A=\beta W$ and row-stochastic $W$, common $\kappa$ gives $\kappa/(1-\beta)$. Here $\beta$ can be the discount on a future peer target.

Even $\rho(A)=0$ in every economy does not suffice across dimensions. On a chain $H_1=0$, $H_i(v)=v_{i-1}$ with $\kappa=1$, $r_i=1-(1-e)^i$. Choosing $n=\lceil1/e\rceil$ gives a last-node limit $1-\exp(-1)$ and mean limit $\exp(-1)$ by summing the geometric series.

\section{Nonlinear rates and unequal influence}\label{sec:nonlinear}

\subsection*{Power laws, slower rates and jumps}

For $n\ge2$ take $H_i(v)=h(\max_{j\ne i}v_j)$ with common $\kappa$. The root is constant by iteration from zero. Denote its value by $z$. For increasing subadditive $h$ with $h(0)=0$, it is the first solution of $z=b+(1-b)h(z)$.

\begin{corollary}[Common peer response]\label{cor:row}
Let $n\ge2$, $H_i(v)=h(\max_{j\ne i}v_j)$ with $h:[0,1]\to[0,1]$ continuous, nondecreasing and subadditive, $h(0)=0$, a common stake ratio $\kappa$ and a common cap $e$. The exact class supremum of each excess and of Hausdorff distance is the least solution $z$ of $z=b+(1-b)h(z)$ in $[0,1]$, $b=\kappa e/(1-e+\kappa e)$, and it is attained. With $\kappa=1$ and $h(s)=\gamma s$, $z=e/(1-\gamma+\gamma e)$ for $0\le\gamma<1$, and $z=1$ for $\gamma=1$ and every $e>0$.
\end{corollary}

\begin{proof}
$H$ is continuous, nondecreasing, zero at zero, ignores own coordinates and is subadditive: with $a=\max_{j\ne i}u_j$ and $c=\max_{j\ne i}v_j$, $h(\max_{j\ne i}(u_j+v_j))\le h(\min\{1,a+c\})\le h(a)+h(c)$, where for $a+c>1$ the last step uses $h(1)\le h(a)+h(1-a)\le h(a)+h(c)$. On constant vectors all $H_i$ agree, so the iterates of $G_b$ from zero are constant vectors $z_m\one$ with $z_{m+1}=b+(1-b)h(z_m)$, and $r=z\one$ with $z$ the least scalar root. Since $\|\one\|=1$, $\|r\|=z$, and Theorem~\ref{thm:exact} gives the rest. With $\kappa=1$, $b=e$ and $h(s)=\gamma s$ the equation $z=e+(1-e)\gamma z$ has the single root $e/(1-\gamma+\gamma e)$ when $\gamma(1-e)<1$, and the single root $1$ when $\gamma=1$ and $e>0$.
\end{proof}

\paragraph{Power.} Let $h(s)=s-cs^p$, $p>1$, $0<c\le1/p$. It is increasing and concave. The identity $cz^p=b(1-h(z))$ proves $z\le(\kappa e/c)^{1/p}$ on $[0,1]$, and $z/e^{1/p}\to(\kappa/c)^{1/p}$. Both exponent and global constant are optimal. As $p$ increases there is no common positive exponent across all individually robust examples.

\paragraph{Logarithmic.} Set $h(0)=0$ and $h(s)=s-\exp(-1/s)$ for $s>0$. It is increasing because $\exp(-1/s)/s^2\le4\exp(-2)<1$. The ratio $\exp(-1/s)/s$ increases on $(0,1]$, so the subtracted function is superadditive there. Thus $h$ is admissible. The gap is strictly positive at every $s>0$, yet $\exp(-1/z)=b(1-h(z))$ gives $z\sim1/\log(1/e)$. A uniform guarantee can hold without any power rate.

\paragraph{Multiple roots.} At $h(s)=s$, $z=1$ for any $e>0$. More subtly let $h(s)=0.9s+0.4\,\dist(s,0.4\mathbb Z)$. Distance to this additive group is subadditive and $1$-Lipschitz, so $h$ is increasing and subadditive. Its first and last positive fixed points are $0.32$ and $0.64$ by linear interpolation on successive intervals of length $0.2$ (there is a third positive fixed point, $8/15$, between them). For small positive errors the first root approaches $0.32$ because $h(s)\ge s$ up to that point and $h(s)<s$ immediately to its right. Replacing the limit by the greatest unforced root would overstate the jump.

\subsection*{A minority with disproportionate influence}

Let $H_i(v)=v_j$ on a directed cycle, with predecessor $j$. One positive error anywhere forces all entries of $r$ to one by going around the cycle, for every $\kappa$. The maximum raw error can tend to zero and the mean is smaller by a factor $n$. In a star with $H_1=0$, $H_i(v)=\gamma v_1$ for $i>1$ and unit weights ($\kappa=1$), an error $e$ at the center has mean effect $e[1+(n-1)\gamma]/n$, versus $e/n$ at one leaf. For general $\kappa$ replace $e$ by $b(e)=\kappa e/(1-e+\kappa e)$; the ratio $1+(n-1)\gamma$ is unchanged. Here the center matters for weighting even under uniform stability. For a subcritical linear network and aggregate weights $\lambda$, the local marginal effects are the entries of $\lambda^\top(I-A)^{-1}\mathrm{diag}(\kappa)$. If a budget weights costs by $\pi_i>0$, the largest effect per unit cost is the largest entry divided by its own $\pi_i$, by linear optimization. The nonlinear budget formula in Section~\ref{sec:rates} handles finite errors.

\subsection*{When errors cancel}

Here is a separate random experiment with one type and unit stakes. Let the binary signs $S_i$ have objective means zero. Take $g_i=1/2+\sum_jA_{ij}(x_j-1/2)+a_iS_i$, where $A$ is nonnegative with zero diagonal, maximum row sum below one and $0<a_i\le(1-\sum_jA_{ij})/2$. The true signs are independent and fair. Across economies, agent $i$ shifts the probability of its positive sign by $e_iZ_i$, $e_i\le1/2$, leaving other marginals independent and unchanged. With probability $\theta$ use one common fair sign for all $Z_i$, otherwise use independent fair signs. This draw is independent of payoff signs.

For $m^\top=\lambda^\top(I-A)^{-1}\mathrm{diag}(2a_ie_i)$, the aggregate shift is $m^\top Z$. Its variance is $(1-\theta)\sum_im_i^2+\theta(\sum_im_i)^2$ by expanding cross products. Perfect alignment attains the largest absolute shift. Diffuse weights average out independent errors, while a central agent can keep $\sum_im_i^2$ large. The same joint law can be redrawn each period for independent repetitions of the static economy. These conditional shifts are chosen separately for each agent; Section~\ref{n4:sec} (subsection ``A fixed prior and correlated errors'') constructs correlated errors from one shared statistical model.

\section{How critical sectors compound errors}\label{sec:critical}

A useful refinement of the power calculation allows different sectors to be close to instability for different reasons. Let $A$ be a fixed nonnegative matrix with zero diagonal. Set $H_i(v)=\phi_i((Av)_i)$ with continuous increasing subadditive $\phi_i:[0,\infty)\to[0,1]$, $\phi_i(0)=0$ and $0<\phi_i(s)<s$ for $s>0$. Assume
\[
\phi_i(s)=s-c_is^{p_i}+o(s^{p_i}),\qquad c_i>0,\quad p_i>1.
\]
The power example in Section~\ref{sec:nonlinear} can be extended constantly after one. Partition the graph $j\to i$ when $A_{ij}>0$ into strongly connected components, ordered from upstream to downstream. Assume every diagonal block $B=A_{SS}$ has spectral radius at most one. Allow $e_i(t)\sim u_it^{a_i}$ with $u_i,a_i>0$.

\begin{theorem}[Network exponents]\label{thm:network}
Each block satisfies $r_S(t)\sim t^{\alpha_S}z_S$ coordinatewise, with $z_S>0$. Recursively take $q$ to be the minimum of the $a_i$ in $S$ and of $\alpha_D$ over direct predecessor blocks $D$. Put
\[
f=(\kappa_iu_i\,\one_{\{a_i=q\}})_{i\in S}+\sum_{D:\alpha_D=q,\ D\to S}A_{SD}z_D.
\]
If $\rho(B)<1$, then $\alpha_S=q$, $z_S=(I-B)^{-1}f$. At $\rho(B)=1$, take positive right and left Perron vectors $v,w$ of $B$, $\|v\|_\infty=1$. With $p=\min_{i\in S}p_i$,
\[
\alpha_S=q/p,\qquad z_S=v\left(\frac{w^\top f}{\sum_{i\in S:p_i=p}w_ic_iv_i^p}\right)^{1/p}.
\]
\end{theorem}

\begin{proof}
(i) $H$ is admissible: it is monotone and subadditive because each $\phi_i$ is increasing and subadditive and $A\ge0$, and it ignores own coordinates because $A$ has zero diagonal.

(ii) No nonzero $v$ satisfies $v\le H(v)$. In such a $v$ take the first block $S$ (in upstream order) where $v$ is nonzero; then $(Av)_S=Bv_S$ and $y=v_S$ satisfies $0\ne y\le\phi(By)\le By$. If $\rho(B)<1$, then $(I-B)y\le0$ and $(I-B)^{-1}\ge0$ give $y\le0$, a contradiction. If $\rho(B)=1$, then $B$ is irreducible with at least two nodes (a single node has $B=0$), $y\ne0$ gives $(By)_i>0$ for some $i$, and $w^\top y\le w^\top\phi(By)<w^\top By=w^\top y$, a contradiction. Hence $G_b$ has a single fixed point and $r(t)\to0$ as $t\to0$, since a limit point would be a nonzero fixed point of $H$.

(iii) Induction over the blocks in upstream order. Suppose the estimates hold, with $z_D>0$, for all predecessor blocks. Write $y=r_S$, $l=\sum_{D\to S}A_{SD}r_D$, $\sigma=By+l$ and $\delta_i(\sigma_i)=\sigma_i-\phi_i(\sigma_i)$. The fixed-point equation $y=b_S+(1-b_S)\phi(\sigma)$ reads
\[
(I-B)y=b_S+l-\delta(\sigma)-b_S\phi(\sigma),\qquad b_S+l=t^q(f+o(1)),
\]
the second relation by $b_i\sim\kappa_iu_it^{a_i}$ and the inductive hypothesis. Here $f\ge0$ is nonzero: either some $a_i=q$, which gives the entry $\kappa_iu_i>0$, or some direct predecessor has $\alpha_D=q$, and then $A_{SD}z_D\ne0$ because $z_D>0$ and $D\to S$.

Subcritical case. Since $(I-B)^{-1}\ge0$ and the subtracted terms are nonnegative, $y\le(I-B)^{-1}(b_S+l)=O(t^q)$. Then $\delta(\sigma)=O(t^{q\min_ip_i})=o(t^q)$ and $b_S\phi(\sigma)\le b_S\sigma=o(t^q)$, so $y=t^q((I-B)^{-1}f+o(1))$, and $(I-B)^{-1}f>0$: an irreducible $B$ has a strictly positive inverse $(I-B)^{-1}$, and a single node has $B=0$ and $f>0$.

Critical case. Multiply by $w^\top$: since $b_S\phi(\sigma)=O(t^q)\,o(1)$,
\[
w^\top\delta(\sigma)=t^q(w^\top f+o(1)).
\]
If $\|y\|_\infty/t^q$ stayed bounded along a subsequence, then $\|\sigma\|=O(t^q)$ and $\delta(\sigma)=o(\|\sigma\|)=o(t^q)$, contradicting $w^\top f>0$; so $\|y\|_\infty/t^q\to\infty$. Divide the equation by $\|y\|_\infty$: every term on the right is $o(\|y\|_\infty)$, so every limiting direction $\hat y$ satisfies $(I-B)\hat y=0$, $\hat y\ge0$, $\|\hat y\|_\infty=1$, that is $\hat y=v$, and $\sigma/\|y\|_\infty\to Bv=v$. Then $w^\top\delta(\sigma)=\|y\|_\infty^p\bigl(\sum_{i\in S:p_i=p}w_ic_iv_i^p+o(1)\bigr)$, and equating this with $t^q(w^\top f+o(1))$ gives $\|y\|_\infty\sim t^{q/p}\bigl(w^\top f/\sum_{i\in S:p_i=p}w_ic_iv_i^p\bigr)^{1/p}$, hence the formula. In both cases $z_S>0$, which the next block needs.
\end{proof}

Thus two successive critical quadratic blocks turn common order-$t$ errors into order $t^{1/4}$. For a fixed norm the smallest exponent prevails, with leading constant the norm of the vector keeping only those blocks. Equation~\eqref{eq:constant} gives the exact global constant for common caps.

The inverse $(I-B)^{-1}$ in a subcritical block is familiar from the centrality calculation of Ballester, Calv\'o-Armengol and Zenou (2006). At a critical block that inverse is singular, and the first nonlinear term of the response then determines how the error from upstream affects the block.

\section{Evolving beliefs and long horizons}\label{sec:paths}

\label{n6:cohort}Consider successive cohorts of decision makers. Each cohort chooses its current action to maximize its present utility and has no further stake in the profile it creates. Future rewards and information therefore add no term to its objective that depends on its action: its continuation value is constant in its action, so its optimal choice is the one-period best reply to the actions it faces. This cohort adjustment is the benchmark of the comparison below. Section~\ref{n7:sec7} treats a long-lived decision maker whose current choice changes its own continuation value.

Let new decision makers optimize against last period's actions, $x_{t+1}=B_{Q_t}(x_t)$, and compare with $y_{t+1}=B_{P_t}(y_t)$, starting together. Each date has the same response modulus. For this result require the two conditional laws \emph{at the histories being compared} to be within $e_t$ and the two target functions and weights to be the same. Exogenous states with matched histories suffice. A bound just at identical histories does not control different histories without a further argument.

\begin{theorem}[Exact path bound]\label{thm:path}
Let $b_t$ be \eqref{eq:root} applied to $e_t$. Then
\begin{equation}\label{eq:path}
d(x_t,y_t)\le r_t,\qquad r_0=0,\qquad r_{t+1}=b_t+(\one-b_t)H(r_t).
\end{equation}
Every date can be attained at once. For any nonnegative calendar weights $\omega_t$ with sum one and any increasing continuous loss $\ell$ on the displacement cube the exact worst value is $\sum_t\omega_t\ell(r_t)$.
\end{theorem}

\begin{proof}
Apply \eqref{eq:onestep} at each date to the two laws in force and induct. The all-zero law, zero starting point and subjective fresh-bit probabilities $e_{it}$ from Section~\ref{sec:proof} realize the entire sequence. Compactness bounds the loss, so the infinite series converges absolutely. This is a result about given error constraints, without any Bayesian updating assertion.
\end{proof}

For constant scalar $e$, $D_t(e)=\|r_t\|$ increases to $\|r(e)\|$. At fixed $t$ continuity implies $D_t(e)\to0$. Thus the time-first limit is $\inf_{e>0}\|r(e)\|$, and the error-first limit is zero. They agree exactly in the robust case at fixed $H$. The two-agent copying example has $D_t(e)=1-(1-e)^t$, giving one versus zero. With $\omega_t=(1-\beta)\beta^t$, $0\le\beta<1$, and linear loss $D_t$, the discounted cost here is $\beta e/(1-\beta+\beta e)$. For $H_i=\gamma v_j$ the same sum equals $\beta e/[1-\beta\gamma(1-e)]$ for unit stakes and common errors.

\subsection*{Vanishing and fluctuating errors}

Under Theorem~\ref{thm:uniform}, a fixed $H$ on each path suffices for \emph{uniform forgetting} across the family. Use $u,w,m,s$ from its proof and $K=\lceil1/s\rceil$. Every old difference is at most $u+Kw$. If $d\le u+kw$ with $k\ge1$, the splitting argument there gives, for effective caps at most $m/2$ (that is, raw caps at most $m/(2\sup\kappa)$, which is positive under Theorem~\ref{thm:uniform}),
\[
d'\le H(d)+(m/2)\one\le u+kw-(m/2)\one\le u+(k-1)w.
\]
Once $d\le u$ it stays there under the same caps. Hence the last $K$ small-error periods suffice, regardless of earlier observations. In particular vanishing errors erase initial differences. Conversely, if $H(v)\ge v\ne0$, the zero-bit game started at $v$ and zero need never get closer. Even one arbitrarily small common pulse can persist since $H(v/k)\ge H(v)/k$ for every integer $k\ge1$.

For arbitrary oscillating caps one must use $\liminf$ and $\limsup$ of \eqref{eq:path}. They are separately sharp by joint attainment. With $H=0$ and alternating zero and positive caps they differ.

\section{When learning creates instability}\label{sec:learning}

Now specialize to one type, unit stakes and binary payoff risks with true probabilities $p_i$. Each agent adjusts optimally to the last profile, using a current probability $q_i$. The objective comparison stays at $x^*=B_p(x^*)$. Begin at $x^*$ with $|q_0-p|\le\delta$. The data are reported shares $s_i(x)\in[0,1]$ with $s_i(x^*)=p_i$ and $|s_i(x)-s_i(x^*)|\le J_i(|x-x^*|)$ for a continuous increasing $J:[0,1]^n\to[0,1]^n$ vanishing at zero. Agents treat those shares as representative. This is a specific adaptive learning rule for a potentially selected sample,
\[
q_i^+=(1-a_i)q_i+a_is_i(x),\qquad 0<a_i\le1.
\]
Write $r,m$ for bounds on action deviations and probability errors. Starting at $(0,\delta)$ their exact simultaneous recursion is
\begin{equation}\label{eq:learning}
r^+=m+(\one-m)H(r),\qquad m^+=(\one-a)m+aJ(r).
\end{equation}
The first inequality follows from \eqref{eq:onestep}, the second from the triangle inequality. Equality holds throughout for $p=x^*=0$, targets $H_i$ and one, $q_0=\delta$, and $s=J$. The shares are deterministic, for example exact population frequencies. This does not describe updating from single Bernoulli draws.

\begin{theorem}[Feedback threshold]\label{thm:feedback}
Let $H(r)=Ar$, $J(r)=Cr$ with nonnegative matrices of row sums at most one, all rows of both nonzero, $A$ with zero diagonal, $K=A+C$ irreducible, and at least one $a_i<1$. If $\rho(K)\le1$, every path in \eqref{eq:learning} tends to zero. If $\rho(K)>1$, every nonzero seed tends to the same positive pair $(R,CR)$, with
\begin{equation}\label{eq:feedback}
R=KR-(AR)(CR).
\end{equation}
\end{theorem}

\begin{proof}
The update preserves order. At a fixed point $m=Cr$ and $r=f(r)=Kr-(Ar)(Cr)$. Since $f_i(r)=0$ exactly when $(Kr)_i=0$, a nonzero fixed point is positive. A positive left Perron vector applied to \eqref{eq:feedback} requires $\rho(K)>1$. Without such a root iteration from the top descends to zero and bounds all paths.

Above one, a small positive multiple $u$ of a right Perron vector satisfies $f(u)>u$. Start at $(u,Cu)$ and iterate upward. A positive fixed point is unique because $f(\tau r)>\tau f(r)$ for $r>0$, $0<\tau<1$. For two distinct positive roots order them so that the minimum ratio is below one. Monotonicity then contradicts equality in a minimizing coordinate.

Positive support follows the directed graph of $\left(\begin{smallmatrix}A & I\\ \mathrm{diag}(a)C & I-\mathrm{diag}(a)\end{smallmatrix}\right)$. It is strongly connected because each $C$ edge can be traversed through a belief node and every such node has an incoming edge. A self-loop allows paths to every node to have a common length. Thus every nonzero seed eventually dominates a sufficiently small $(u,Cu)$. Squeezing between its ascending iterates and those descending from the top proves convergence.
\end{proof}

\section{What changes at the threshold}\label{sec:threshold}

\subsection*{Learning can undo or magnify the same error}

For two symmetric agents let each peer have coefficient $\gamma$ in targets and $\eta$ in reports. For $\gamma+\eta>1$, \eqref{eq:feedback} gives
\[
R_i=\frac{\gamma+\eta-1}{\gamma\eta},\qquad (CR)_i=\eta R_i.
\]
Even if the strategic part alone is a strict contraction, $\gamma=3/4$, $\eta=1/2$, $a_i=1/2$ give a limiting action error of $2/3$ and belief error of $1/3$ for every positive seed, including just one mistaken agent. At each fixed date the path is continuous in that seed. For $D_t(\delta)=\|r_t\|_\infty$ with common initial cap $\delta$,
\[
\lim_{\delta\downarrow0}\lim_{t\to\infty}D_t(\delta)=2/3,\qquad \lim_{t\to\infty}\lim_{\delta\downarrow0}D_t(\delta)=0.
\]
Theorem~\ref{thm:feedback} establishes the inner limits. Reducing $\eta$ to $1/4$ eliminates all errors in the limit, including at equality $\gamma+\eta=1$. If all gains equal one, convergence can fail. Take $A$ equal to $3/4$ times the two-agent exchange matrix and $C=I/2$, which still gives irreducible $K$. From $r=(2/3,0)$, $m=(0,1/3)$, the next step exchanges the two agents and the following step returns exactly. At the first node the lower and upper limits are zero and $2/3$. This is a test of convergence from general initial conditions. The proof of Theorem~\ref{thm:feedback} needs only a strongly connected support graph with some power strictly positive.

\subsection*{Small repeated contamination}

Under the hypotheses of Theorem~\ref{thm:feedback}, replace $s$ in the update by $b+(\one-b)s$ for a fixed contamination vector $b=\varepsilon u$, $u\ge0$, $u\ne0$, $\varepsilon>0$ small. The bound on the reporting error becomes $b+(\one-b)Cr$, attained at $p=0$. Starting with both errors zero, the two-component recursion increases and converges by boundedness. Its limiting action error solves
\[
r=b+(\one-b)f(r),\qquad f(r)=Kr-(Ar)(Cr).
\]
For left and right positive Perron vectors $w,v$ at criticality, the three sharp limits as $\varepsilon\downarrow0$ are
\[
\begin{array}{ll}
\rho(K)<1 & r/\varepsilon\longrightarrow(I-K)^{-1}u,\\[0.4ex]
\rho(K)=1 & r/\sqrt\varepsilon\longrightarrow v\sqrt{(w^\top u)/(w^\top((Av)(Cv)))},\\[0.4ex]
\rho(K)>1 & r\longrightarrow R.
\end{array}
\]
Indeed at or below one all subsequential limits solve the unforced equation and hence vanish. Below one, $r\le\varepsilon(I-K)^{-1}u$ and substitution gives the result. At one, $w^\top((Ar)(Cr))=\varepsilon\,w^\top[u(\one-f(r))]\sim\varepsilon w^\top u$ implies $\|r\|_\infty$ is at least a positive constant times $\sqrt\varepsilon$. Dividing the equation by $\|r\|_\infty$ identifies the Perron direction, and the balance fixes its scale. Above one, after the first positive belief seed the paths dominate unforced paths from that seed. Their limits are at least $R$, so every accumulation point equals $R$.

\section{Bayesian tests and self-confirmation}\label{sec:bayes}

\subsection*{An experiment with endogenous information}

Consider persistent binary states $\theta_i=0$ under the objective law, unit stakes, one type and $x_0=0=B_P(0)$. Agent $i$ has prior $q_{i0}\le\delta_i$ on $\theta_i=1$. Its target depends only on the profile and its own bit. After actions for date $t+1$ are chosen, a public test reveals bit $i$ with probability $h_i(x_t)$, independent of the bit. Otherwise the signal is null. The tests use independent uniform draws $U_{i,t+1}$. Test technologies are known, actions use the previous public profile and posteriors, payoffs are unobserved, and there are no other signals. Use independent subjective bit priors, with other bits given their true law. Strategies and test probabilities depend only on public histories. Hence on actual histories a null test has equal likelihood under the two own-bit states, and a revelation resets that posterior to zero. Use $\delta_i<1$ so that truth has positive prior mass. Assume $h_i$ is coordinatewise nonincreasing, and define the random bound, driven by the same independent uniforms,
\begin{equation}\label{eq:bayes}
\begin{aligned}
R_0&=0,\quad M_0=\delta,\\
R_{t+1}&=M_t+(\one-M_t)H(R_t),\\
M_{i,t+1}&=M_{it}\,\one_{\{U_{i,t+1}>h_i(R_t)\}}.
\end{aligned}
\end{equation}

\begin{proposition}[Exact bound under endogenous tests]\label{prop:tests}
In this experiment $x_t\le R_t$ for every $t$ on every path, so for any integrable increasing path loss the expected loss of the actions is at most that of $(R_t)$. The bound is exact: the zero-bit and one-bit targets $H_i$ and one with prior $\delta_i$ attain it.
\end{proposition}

\begin{proof}
Indeed $x_t\le R_t$ implies $h_i(x_t)\ge h_i(R_t)$, so survivors of actual tests form a subset of survivors in \eqref{eq:bayes}. Inequality \eqref{eq:onestep} gives the action step, and the zero-bit and one-bit targets $H_i$ and one with prior $\delta_i$ attain both steps.
\end{proof}

This proves an exact expected bound under endogenous Bayesian observation. The cap is on the initial prior, with the comparison following objective histories. For a zero-probability revelation of one one can set both conditional beliefs to one.

\subsection*{A closed-form persistence test}

For a single common bit and test in the symmetric version, let $z_k$ denote the deterministic no-test path. The probability of no revelation through $t$ tests equals $\prod_{k<t}(1-h(z_k))$. Its limit is positive exactly when no factor vanishes and $\sum_kh(z_k)<\infty$, by the logarithm test for infinite products. On this event the prior persists. At a limiting action with $h=0$, the predicted signal law is correct there despite wrong predictions under experiments elsewhere. This is self-confirmation with the specified feedback.

For $H_i(x)=\min(2x_j,1)$, first play is $\delta>0$ and all later actions are at least the capped doubling of the previous action. Every path reaches one even with eventual exact learning. Both zero and one are correct equilibria. With $\delta=1/8$, $h(x)=(1-x)/2$, the no-test path is $0,1/8,11/32,93/128,1$, so permanent nonrevelation has probability $85527/524288$. A constant positive test probability reveals truth almost surely. With $H_i=\gamma x_j$, $\gamma<1$, actions after the revelation converge geometrically to zero.

The test here depends on the previous profile and is less likely after larger actions. In Section~\ref{n7:sec7}, by contrast, a long-lived investor can buy a greater chance of learning through today's action, so that a deviation changes the value of its own future decisions.

\section{The welfare that can be lost}\label{sec:welfare}

The size of a change in actions does not by itself determine who gains or loses. Keep the welfare criterion and the evaluation law $P$ fixed when changing private beliefs. A $[0,1]$-valued criterion $W_P(x)$ that is $L_W$-Lipschitz in $d_X$ has welfare-image excesses, Hausdorff distance and shifts in best or worst values at most $\min(1,L_W\|r\|)$. Apply Section~\ref{sec:proof} to a matched pair and then to its values. This is sharp over such criteria. In the one-type construction take $W_P(x)=\min(1,L_W\lambda^\top x)$ with a nonnegative dual unit vector attaining $\lambda^\top r=\|r\|$ (take absolute values of a norming functional). To attain the maximum-value comparison use $1-W_P$. For an output index $\lambda^\top x$ with convex weights the exact bound is simply $\lambda^\top r$.

\subsection*{The agents' own losses}

Take a single type and first let $w_i=1$. Compare matched $x\in X(Q)$ and $y\in X(P)$. For a given agent write $A=g_i(x,\omega)$, $B=g_i(y,\omega)$, $s=H_i(r)$, $e=e_i$, so $|A-B|\le s$. Completing the square gives
\begin{equation}\label{eq:lossdecomp}
\Delta_i=\E_P[(x_i-A)^2-(y_i-B)^2]=(\E_{Q_i}A-\E_PA)^2+\Var_PA-\Var_PB.
\end{equation}
Private regret holding peers fixed is at most $e^2$. When the target variance is constant across profiles this is also the sharp objective loss bound. A zero target under $P$ with contamination by a unit target attains it. Strategic interactions can change the variance term.

\begin{theorem}[Sharp loss for a downstream agent]\label{thm:loss}
Define $p_b=\min(1/2,1-b)$, $C_s=1-(1-2s)_+^2$ and
\[
L(b,s)=b^2+C_sp_b(1-p_b).
\]
Then $|\Delta_i|\le L(e,s)$. It is attainable for an agent who responds to peers attaining the displacement and has no influence back on them, as specified in Section~\ref{sec:aggregate}.
\end{theorem}

\begin{proof}
Take independent copies $(A',B')$. The variance increase is at most $\frac12\E f(|A-A'|)$ for $f(t)=t^2-(t-2s)_+^2$. This function is increasing and convex. The chord bound in each of $A,A'$ replaces them by independent binary variables with mean $\mu=\E_PA$, giving at most $C_s\mu(1-\mu)$. Put $p=\min(\mu,1-\mu)$. The squared bias is at most $\min(e,1-p)^2$. Their sum is maximized at $p_e$, since it increases up to that point and decreases thereafter. Interchanging $A,B$ bounds a loss decrease by $C_s/4\le L(e,s)$. This proves the absolute bound.
\end{proof}

For any nonnegative welfare weights summing to one, the weighted sum of these bounds is valid for a match in either direction. Coupling across agents can prevent simultaneous attainment at fixed network size.

\section{Exact aggregate welfare and unequal stakes}\label{sec:aggregate}

\subsection*{A closed form including multiplicity}

Take arbitrary finite $n\ge2$, common $e,\kappa$, single types, and $H_i(v)=h(\max_{j\ne i}v_j)$ as in Section~\ref{sec:nonlinear}. Welfare is the negative of average objective weighted loss. Let $z$ be the least scalar root and $s=h(z)$.

\begin{theorem}[Exact aggregate welfare loss]\label{thm:aggregate}
The exact supremum over $n$ of \emph{each} excess between welfare images, and of their Hausdorff distance, is
\begin{equation}\label{eq:aggregate}
\boxed{\max_{q\in\{q_0,1\}}q\,L(e/q,s),\qquad q_0=e+(1-e)/\kappa.}
\end{equation}
It is a supremum over the network size, approached as the number of agents grows. When $h(v)<v$ for every $v>0$, no nonzero $v$ satisfies $v\le H(v)$, so by Section~\ref{sec:uniform} every game in this class has a unique equilibrium under each law; the attaining economies in the proof are such games, and \eqref{eq:aggregate} is then also the exact largest welfare deterioration among games with unique equilibria.
\end{theorem}

For $\kappa=1$, $e\le1/2$, the formula is $e^2+t(1-t)$, $t=\min(s,1/2)$. For example at $e=0.01$, $\gamma=0.99$ and $h(x)=\gamma x$ it is $10^{-4}+9900/39601\approx0.250094$, while private regret alone is at most $0.0001$.

\begin{proof}
For one agent write $d=\TV(P,Q_i)$ and $c$ for the mass of their common part after multiplying by $w_i$ without normalizing. Put $q=c+d$. We have $\E_Pw_i\le q$ and the normalized weighted laws have TV at most $d/q$. Apply \eqref{eq:lossdecomp} with the tilted laws and multiply by $\E_Pw_i$. This yields $qL(d/q,s)$, for $d+(1-d)/\kappa\le q\le1$. As a function of $q$ the bound equals
\[
\begin{cases}C_sd+(1-C_s)d^2/q, & q\le2d,\\ d^2/q+C_sq/4, & q\ge2d.\end{cases}
\]
These convex pieces have matching derivatives. Thus endpoints suffice. At either endpoint $q$ and $d/q$ are nondecreasing in $d$, as is $L(b,s)$ in $b$. This proves \eqref{eq:aggregate} as an upper bound at $d=e$.

For reverse excess, take two mutually linked source agents from Section~\ref{sec:proof}, with objective equilibrium zero and all subjective equilibria at least $z$ in both source coordinates. Add any number of identical followers responding only to source~1. Write $\beta=e/q$, $p=p_\beta$, $t=\min(s,1/2)$. Give a follower two exclusive atoms of mass $e$, one under each law, of weight one and bits zero and one respectively. The shared mass $1-e$ has weight $(q-e)/(1-e)$, with a bit-one fraction $p/(1-\beta)$ so the normalized $P$ bit has mean $p$ and the normalized $Q$ bit has mean $p+\beta$. For $e=1$ omit the shared mass. Use independent state coordinates and change only the agent's own marginal.

For bit $\theta$ and source action $v$, set the target to $\theta+(1-2\theta)[t-\min(t,h(v))]$. At zero it is the compressed bit $t+(1-2t)\theta$ and at $v\ge z$ it equals the bit. This realizes \eqref{eq:lossdecomp} with the required weighted change. For forward excess swap only the source probabilities and replace the square bracket by $\min(t,h(v))$. Every comparison with the designated zero-source equilibrium has this same follower change. Source contributions vanish as the follower count grows. This proves matching suprema, including cases with multiple equilibria.
\end{proof}

\subsection*{The worst case without a common stability margin}

For unit stakes, let the class include all $\gamma<1$ with $h(v)=\gamma v$. Every game in each such class has a unique equilibrium. Yet at any fixed $e>0$, $\gamma z$ can be made at least $1/2$. Thus the exact supremum of average welfare loss, allowing arbitrary finite populations, is $1/4+e^2$ for $0<e\le1/2$ and $e$ for $1/2<e\le1$. At zero error the loss is zero. This jump requires a sequence of economies. The adverse welfare comparison keeps the evaluation law unchanged within each economy.

\section{Fixed networks and a finite optimization}\label{sec:program}

For heterogeneous one-type games there is also an exact answer for intrinsic welfare on a given network under uniqueness. It can be evaluated as a finite optimization even with unequal stakes and cycles. Choose fixed weights $\lambda_i\ge0$, $\sum_i\lambda_i=1$. Let $x,y$ vary over the cube. For each $i$, use three probability laws $\mu_i,\nu_i,\xi_i$ on triples
\[
(a,b,w)\in[0,1]^2\times[1/\kappa_i,1],\qquad |a-b|\le H_i(|x-y|).
\]
Write $P_i=(1-e_i)\mu_i+e_i\nu_i$ and $Q_i=(1-e_i)\mu_i+e_i\xi_i$. Impose
\begin{equation}\label{eq:program-eq}
\E_{Q_i}w(a-x_i)=0,\qquad \E_{P_i}w(b-y_i)=0.
\end{equation}
Maximize either sign of
\begin{equation}\label{eq:program-obj}
\sum_i\lambda_i\E_{P_i}w\left[(x_i-a)^2-(y_i-b)^2\right].
\end{equation}

\begin{proposition}[Exact finite program]\label{prop:program}
It suffices to use four atoms for $\mu_i$, three for $\nu_i$ and two for $\xi_i$, per agent. The maximum is attained and equals the supremum, over all one-type games with the given $H$, $\kappa$ and $e$ and over all pairs $x\in X(Q)$, $y\in X(P)$, of the weighted objective loss change. When $H$ has only the zero fixed point it is therefore exact for the selected and set comparisons too.
\end{proposition}

\begin{proof}
From any pair, project the state into $(g_i(x),g_i(y),w_i)$. The common part has mass at least $1-e_i$. Retain exactly that amount and split the residuals to obtain the displayed representation. Equations~\eqref{eq:program-eq} are optimality. The shared law needs only the three moments in \eqref{eq:program-eq}--\eqref{eq:program-obj}, the $P$-residual needs two, and the $Q$-residual needs one. Carath\'eodory's convex hull theorem gives the asserted support sizes, with zero-weight components arbitrary. The probability simplexes and atom coordinates have compact domains and all constraints are closed.

Conversely use a product objective law on these triples, changing only the agent's own marginal under its subjective law. For that state, define
\[
g_i(z)=\min\{1,\ a+H_i(|z-x|),\ b+H_i(|z-y|)\}.
\]
The support restriction gives its values $a,b$ at $x,y$. The difference inequality in Section~\ref{sec:frontier}, the coordinate triangle inequality and preservation of a common modulus by a minimum give \eqref{eq:modulus}. Each target ignores own action. The equations ensure both profiles are equilibria, and the objective realizes \eqref{eq:program-obj}.
\end{proof}

\paragraph{Scope.} This is a global optimization over real numbers. It need not be convex. With multiple equilibria its unrestricted pairs can give a larger answer than nearest-set matching. Theorem~\ref{thm:aggregate} handles that distinction for the common row class with varying population.

\section{Regret from retaining the old policy}\label{sec:regret}

For a finite menu of at least two policies, let $V_R(j)$ be policy $j$'s value with private law $R$, always evaluated under $P$. Use a unique outcome, the same extremal selection in increasing games, or the best or worst welfare value over equilibria. For $j_P\in\arg\max_jV_P(j)$ define
\[
\mathcal R=\max_jV_Q(j)-V_Q(j_P).
\]
If welfare lies in $[0,1]$ and is $L_W$-Lipschitz, the common bound is $\min(1,2L_W\|r\|)$ by inserting the two baseline values. Policy-specific bounds add for the two distinct policies, so the two largest matter. A baseline advantage strictly above the sum precludes reversal.

For the common bound use two policies that induce the same game and differ only in their welfare criterion, with identical play, $y=0$ and $x=r$ under the least selection of Section~\ref{sec:proof}. The fixed criteria are $\clip(1/2+\eta-L_W\lambda^\top x)$ and $\clip(1/2+L_W\lambda^\top x)$ with clipping to $[0,1]$ and $\lambda$ from Section~\ref{sec:welfare}. The first wins strictly at baseline for $\eta>0$. Letting $\eta\downarrow0$ gives the bound as a supremum. In the unique class the example is independent of selection. At $\eta=0$ choose the first at the tie.

\subsection*{A sharper formula for the agents' own welfare}

Use the varying-size class of Section~\ref{sec:aggregate}, now with $\kappa=1$ and $h(v)<v$ for $v>0$. Policies may change targets subject to the same modulus, with the same $P,Q$ across policies. Take average quadratic loss, $s=h(z)$, $a=(1-2s)_+$, $U_*=p_e(1-p_e)$.

\begin{theorem}[Exact policy loss]\label{thm:policy}
The supremum of regret, including the choice among tied baseline optima, is
\begin{equation}\label{eq:policy}
e^2+U_*-\Bigl(a\sqrt{U_*}-s\Bigr)_+^2.
\end{equation}
For $e\le1/2$ this is $e^2+1/4-(1/2-2s)_+^2$.
\end{theorem}

\begin{proof}
\emph{Upper bound.} Let $A$ be the baseline policy, $B$ the new optimizer. Under $A$, let $V$ be the average perturbed-target variance under $P$ and $U$ the average of $\mu_i(1-\mu_i)$ for perturbed-target means $\mu_i$ under $P$. Then $V\le U$. Since $A$ is a baseline optimum, the baseline loss at $B$ is at least that at $A$, which by the proof of Theorem~\ref{thm:loss} is at least $(V-C_sU)_+$. Each target moves pointwise by at most $s$. The standard deviation is distance in $L^2(P)$ to constants, so it changes by at most $s$. Applying the Euclidean triangle inequality to the vector of standard deviations shows perturbed loss at $B$ is at least $(\sqrt{(V-C_sU)_+}-s)_+^2$.

The mean squared bias at $A$ is at most $\min(e^2,g(U))$, since $g(u)=1/2+\sqrt{1-4u}/2-u$ is concave and $g(\mu(1-\mu))=\max(\mu,1-\mu)^2$. Subtract the preceding bound from $V$ plus this bias cap. The result increases weakly in $V$ because $v\mapsto(\sqrt{v_+}-s)_+^2$ is increasing and $1$-Lipschitz. Set $V=U$. The remaining upper bound is
\[
\min(e^2,g(U))+U-(a\sqrt U-s)_+^2.
\]
On $[0,U_*]$ the minimum is $e^2$ and the last two terms together are nondecreasing. If $U_*<1/4$, on $[U_*,1/4]$ the sum $g(U)+U$ is nonincreasing, while the subtracted term increases. Hence $U_*$ is optimal.

\emph{Attainment.} Keep the same two sources under both policies, moving from zero to $z$. Policy $A$ uses the followers in Section~\ref{sec:aggregate} with an objective bit of mean $p_e$ and a subjective increase $e$. Their baseline loss is $a^2U_*$ and perturbed loss is $e^2+U_*$. Introduce independent fair signs $\sigma$ whose probabilities are unchanged by the same subjective laws. Policy $B$ uses target
\[
\tfrac12+\sigma\bigl[m-\min(m,h(v))\bigr],\qquad m=a\sqrt{U_*},
\]
where $v$ is the action of the first source. Its baseline loss is $m^2$ and perturbed loss is $(m-s)_+^2$. These are admissible targets and the source losses cancel between policies. Choose $A$ at the baseline tie. Taking the follower share to one proves \eqref{eq:policy}. For positive regret one can increase $m$ slightly when $m<1/2$ for strict baseline choice. If $m=1/2$ then $s=0$, $e\le1/2$ and shrinking the spread of the $A$ bit slightly makes the baseline choice strict with arbitrarily close regret.
\end{proof}

The regulator here evaluates a policy chosen under correct private beliefs after those beliefs change. In the robust policy problems of Hansen and Sargent (2001) and Woodford (2010) the policymaker instead chooses a rule in anticipation of model uncertainty. The menu calculation isolates the cost of keeping the old choice.

\subsection*{Output, inflation, financial distress and transmission}

The following implications use stated measurement equations without empirical calibration. Let normalized output be $Y=\lambda^\top x$ with $\lambda\ge0$ and inflation $\pi=\pi_0+c^\top x$ with fixed coefficients. Under a common objective distribution of public shocks and a measurable matched pair in each shock (finite shocks suffice),
\[
|\Delta Y|\le\lambda^\top r,\qquad |\Delta\pi|\le|c|^\top r.
\]
Each standard deviation changes by at most the corresponding bound by the same distance-to-constants argument. If inflation lies in a fixed interval of width $\bar B$, its variance shift is at most $\bar B|c|^\top r$ since each standard deviation is at most $\bar B/2$. For changes in the difference between two policies' outputs, add their displacement bounds. The sign survives when the baseline transmission exceeds this sum in magnitude.

For distress $1_{\{Y\le k\}}$, a change of classification requires $|Y_P-k|\le d=\lambda^\top r$. Hence the absolute probability shift is at most $P(|Y_P-k|\le d)$. A density bounded by $M$ there gives $\min(1,2Md)$. A unit atom at the threshold permits a unit jump from an arbitrarily small upward move, even with unique best replies. Smooth welfare bounds alone cannot control such a threshold.

Equations~\eqref{eq:aggregate} and~\eqref{eq:policy} answer different questions. Even when the regulator values exactly the agents' objective utilities, the policy loss depends on how much the best alternative improves as the original choice worsens.

\section{Actions that change transition risks}\label{sec:transition}

A belief cap at a common history need not hold across two different histories. Here is a separate exact calculation for that issue. Suppose a policy is selected once from a finite menu with at least two choices. Conditional on policy $j$, a finite public state evolves under the same physical law given private actions in both regimes. The initial state and reward function in $[0,1]$ are fixed. Rewards depend on the public history and policy, so they agree while those histories agree. Assume private actions under the two belief regimes induce next-state laws with TV gap at most $\eta_{jt}\in[0,1]$ at every common history. For instance a transition kernel with TV Lipschitz constant $L_{jt}$ in actions gives $\eta_{jt}=\min(1,L_{jt}\|r_{jt}\|)$ under the contemporaneous equilibrium comparison. Let $\omega_t\ge0$, $\sum_{t\ge0}\omega_t=1$, and set
\[
D_j=\sum_{t\ge0}\omega_t\Bigl[1-\prod_{k<t}(1-\eta_{jk})\Bigr].
\]

\begin{proposition}[Two-policy bound]\label{prop:twopolicy}
The value change per policy is at most $D_j$. For a class restricted only by these transition caps (the agents' belief errors are not otherwise restricted in this class) the exact worst regret is $\min(1,D_{(1)}+D_{(2)})$, the sum of the two largest bounds capped at one.
\end{proposition}

\begin{proof}
Whenever histories agree, maximally couple the next states. By induction the probability of still agreeing at $t$ is at least the product. This proves the first assertion. Insert baseline values as in Section~\ref{sec:regret}.

For the two largest bounds call the policies $A,B$. Start unabsorbed, with reward zero under $A$ and $v=\min(1,D_A/(1-D_B))$ under $B$ (take one if $D_B=1$). Absorb after date $t$ with probability $\eta_{jt}$ when still unabsorbed. Under correct beliefs the absorbing reward is one for $A$ and zero for $B$. With subjective beliefs reverse these rewards by reaching the opposite absorbing states. This is implementable with a single fixed physical kernel. Use a private optimizing action $x$ equal to zero or $\eta_{jt}$ by the binary-target game $H=0$. The objective probability of jumping to the second destination is $\min(x,\eta_{jt})$, with the rest of the absorption probability assigned to the first. Absorbed states are permanent and other policies can always pay zero.

Baseline values are $(D_A,(1-D_B)v)$ and new values are $(0,D_B+(1-D_B)v)$. The first policy is a baseline optimizer, and regret is $D_B+\min(1-D_B,D_A)$, as claimed, allowing baseline ties. The physical law conditional on actions and the reward attached to each state were held fixed.
\end{proof}

For a constant $\eta$ and geometric weights $(1-\beta)\beta^t$, $D=\beta\eta/(1-\beta+\beta\eta)$. The fixed-policy overlap argument behind this formula is that of Lobel and Parr (2024, Section~3.2 and Theorem~1); with no reward error, a constant transition error and values multiplied by $1-\beta$ their tight bound is exactly this $D$ (Section~\ref{sec:earlier}).
When $\eta$ is itself derived from a strategic bound, joint sharpness requires feasibility of both constructions. Without it the composition gives only an upper bound.

\subsection*{A worked example of the dynamic welfare bound}

Small one-step errors in a transition law can compound into a large welfare loss. Take one decision maker with states and actions $s,a\in[0,1]$, discount factor $\beta=0.999$, utility $u(s,a)=1.5s-0.5s^2-0.0001a^2$, and next state in $\{0,1\}$. The true probability of the next state $1$ is $0.001+0.997s+0.001a$. The subjective model is a single law that omits the term $0.001a$, so at every state the true and the subjective next-state laws differ by at most $0.001$ in total variation. All these probabilities lie in $[0.001,0.999]$, and $u$ is jointly strictly concave, with $|u|\le1$ and $|\partial u/\partial a|\le0.0002$ on $[0,1]^2$. In both Bellman equations the terms that involve the action do not depend on $s$, so $\Delta=V(1)-V(0)=1/(1-0.997\beta)=10^6/3997$. Under the true law the optimal action maximizes $0.001\beta\Delta a-0.0001a^2$ and equals one. Under the subjective model the action does not affect transitions, so the optimal action is zero, and at action zero the subjective law coincides with the true law; the subjective optimum therefore fits the observations it generates. Under the true law the loss from using action zero in place of one, multiplied by $1-\beta$, is the same in every state:
\[
0.001\beta\Delta-0.0001=\frac{9986003}{39970000}>0.2498.
\]
A one-step error of at most $0.001$ thus costs about a quarter of the normalized utility range. Repeated transitions are what matters: for comparison, the constant-error value bound $D=\beta\eta/(1-\beta+\beta\eta)$ of Proposition~\ref{prop:twopolicy} at $\eta=0.001$ and $\beta=0.999$ equals $999/1999$, close to one half (here the reward also depends on the action through the cost $0.0001a^2$, so Proposition~\ref{prop:twopolicy} applies only up to that term), while the one-step error is one thousandth.

\subsection*{Private regret for a fixed pair of priors}\label{n5:sec56}

We bound what one decision maker can lose by optimizing under a wrong prior. Suppose a single decision maker can commit to history-dependent policies, the same menu of policies is feasible under both priors, and the conditional technology given the hidden state and the actions is fixed. Normalize the entire discounted payoff to $[0,1]$. Let the hidden state take finitely many values $i$, with objective prior $P$ and subjective prior $Q$. Private regret is the objective expected payoff of a $P$-optimal policy minus that of the policy chosen under $Q$.

\begin{proposition}[Private regret for a fixed pair of priors]\label{n5:prop-regret}
For arbitrary finite state priors $P,Q$, including priors with full support, the largest private regret over all such menus, with ties allowed, is
\begin{equation}\label{n5:eq17}
\max_{\substack{-1\le f\le1\\Q^\top f\le0}} P^\top f=\min_{\nu\ge0}\sum_i|P_i-\nu Q_i| ,
\end{equation}
and it is attained by a menu of two policies.
\end{proposition}

\begin{proof}
Let $f_i$ be the difference between the conditional payoffs, given state $i$, of a $P$-optimal and a $Q$-optimal policy. Then $-1\le f_i\le1$, optimality under $Q$ gives $Q^\top f\le0$, and the regret is $P^\top f$. This proves that the left side of \eqref{n5:eq17} bounds the regret. The left side is a finite linear program with one inequality constraint and a box, and it is feasible ($f=0$); finite linear programming duality prices that one inequality with a multiplier $\nu\ge0$ and maximizes over the box, which gives $\min_{\nu\ge0}\max_{-1\le f\le1}(P-\nu Q)^\top f=\min_{\nu\ge0}\sum_i|P_i-\nu Q_i|$. For attainment, take an optimal $f$ and two commitments paying $(1+f_i)/2$ and $(1-f_i)/2$ in state $i$; both payoffs lie in $[0,1]$. Since $Q^\top f\le0$, the second is optimal under $Q$; choose it at a subjective tie. The optimal value is nonnegative because $f=0$ is feasible, so the first is optimal under $P$, and the regret is $P^\top f$.
\end{proof}

Taking $\nu=1$ and $\nu=0$ in \eqref{n5:eq17} shows that private regret is at most $\min(1,2\TV(P,Q))$. When $P$ is a point mass and $Q$ puts probability $1-e>0$ on the same state, the bound improves to $\min(1,e/(1-e))$: the right side of \eqref{n5:eq17} is then $|1-\nu(1-e)|+\nu e$, whose minimum over $\nu\ge0$ is $e/(1-e)$ for $e<1/2$ and one otherwise. Both constants are sharp over unrestricted menus. For the first, take a binary state, $Q=(1/2,1/2)$, $P=(1/2+e,1/2-e)$ and the two opposite guesses, with the guess of the second state chosen at the subjective tie; the regret is $2e=2\TV(P,Q)$. For a cap $e\ge1/2$ take $P=(1,0)$, which gives regret one. The second constant follows by setting $f=-1$ off the true state in \eqref{n5:eq17}. Kara and Y\"uksel (2019, Theorem~3.2) bound the loss of a controller who designs its policy under an incorrect prior by twice the variation distance between the assumed and the true prior, times the largest one-period cost, divided by one minus the discount factor, where their variation norm is twice the supremum over events; for one-period costs in $[0,1]$ and values multiplied by $1-\beta$ this is four times the total variation distance used here, while the constant two above is sharp for the menus considered.

\textbf{Three different comparisons:} The quadratic calculation in Section~\ref{sec:welfare} holds peer actions fixed and uses unit stakes. Its $e^2$ bound reflects a smooth loss around a unique optimal response. The present menu permits two very different actions to tie, and the private loss can then be linear in $e$. The regulator in Section~\ref{sec:regret} faces yet another problem, because a policy changes the incentives and behavior of many agents.

\textbf{Why a private bound can coexist with permanent damage:} The investment problem of Section~\ref{n7:sec7} has a common conditional technology under two initial priors. Its investor values the project's return, while other agents pay to clean up the stock it creates. A bound on private discounted regret leaves the long-run cost to those agents unrestricted.

\section{Preferences and constraints}\label{n3:sec}

\subsection*{Beyond quadratic preferences}\label{n3:sec3.1}

The quadratic benchmark makes the optimal choice a weighted mean. We now replace that identity with bounds on marginal utility, keeping finite types, finite states and the same distance between strategy profiles. Type $t$ of agent $i$ chooses $a\in[\ell_i,u_i]\subset[0,1]$, of width $s_i=u_i-\ell_i$, possibly zero. The vector $z$ is a strategy profile. Only realized peer actions enter a state utility. Write $v_i=\max_t|z_{it}-z'_{it}|$, as $d_i$ in Section~\ref{sec:model}. Allow arbitrary conditional TV errors at most $e_i$, independently by type. The class includes one-type economies with product state spaces.

\paragraph{Primitive restrictions.} The own derivative of the payoff is $(2/K)w_{it}(\omega)m_{it}(a,z,\omega)$, where $1/\kappa_i\le w_{it}\le1$ is independent of choices. The continuous marginal $m$ is differentiable in own action on the ambient unit interval and obeys
\begin{equation}\label{n3:eq5}
m(0)\ge0\ge m(1),\qquad 1\le L_i'(a)\le-\partial_a m(a,z,\omega)\le U_i'(a)\le K .
\end{equation}
Here $L_i,U_i$ (the lower and upper curvature functions) are continuously differentiable and convex, with $L_i(0)=U_i(0)=0$. Fix $K<\infty$ across the family. Normalize the maximum of each state utility on the ambient interval to zero for each peer profile. Integration about its maximizer gives values in $[-1,0]$. In particular
\[
-U_i(a)\le m(a,z,\omega)\le U_i(1)-U_i(a).
\]
These bounds also hold for $wm$. Thus the statewise marginal span at a given action is at most $2U_i(1)/K$ on the utility scale. The endpoint signs bound the location of the statewise optimum even if the feasible interval is narrower.

At fixed state and action assume $|m_i(a,z)-m_i(a,z')|\le J_i(v)$. The maps $J_i$ are continuous, nonnegative, nondecreasing, subadditive on sums in the width box, vanish at zero and ignore own coordinates. We may cap $J_i$ at $U_i(1)$. The state curvature itself may vary with action, state and peers within \eqref{n3:eq5}. This is a restriction on marginal utility, before optimization. The class of this section consists of all economies, with any finite type and state spaces, that satisfy these restrictions.

\paragraph{Optimization.} For each conditional law $R$, maximize expected utility over the interval. The positive lower curvature and weight imply strict concavity, and compactness and continuity give a continuous, single-valued best reply $B_R$. The equilibrium condition $z=B_R(z)$ has a nonempty compact solution set by Brouwer's theorem. At a realized equilibrium the expected marginal vanishes in the interior, is nonpositive at the lower endpoint and nonnegative at the upper endpoint. A singleton interval needs no sign test.

\paragraph{Scope:} scalar actions let us compare marginal utilities even when either endpoint binds. A general multidimensional portfolio needs a treatment of how the curvature matrix interacts with the feasible boundary; the results of this section do not cover it.

\subsection*{An exact bound for constrained choices}\label{n3:sec3.2}

Suppress row indices in scalar formulas. Define $b=\kappa e/(1-e+\kappa e)$, as in \eqref{eq:root}, and the curvature blend $\Lambda=(1-b)L+bU$. Define the response comparison $D_e$ one coordinate at a time by
\begin{equation}\label{n3:eq6}
D_e(v)=\Lambda^{-1}\bigl(\min\{\Lambda(u),\,\Lambda(\ell)+(1-b)J(v)+bU(1)\}\bigr)-\ell .
\end{equation}
As in Section~\ref{sec:frontier}, a frontier is the supremum over the class of an excess (forward or reverse) or of the Hausdorff distance between the two equilibrium sets.

\begin{theorem}[The curvature bound]\label{n3:thm4}
Let $r=\lim_{k\to\infty}D_e^k(0)$. The limit is the least fixed point of $D_e$, and every equilibrium under either law has a match under the other with $v_i\le r_i$ for all $i$. In the class of this section, both directed frontiers and the Hausdorff frontier equal $\|r\|$. The least selection has the same sharp bound on the subclass with increasing replies (the upper bound for this selection is proved in the subsection ``Selection and rare types'' below).
\end{theorem}

\begin{proof}
\textbf{Upper bound, including the boundary.} The probability comparison in Step~1 of the proof of Theorem~\ref{thm:exact} applies because the stakes are fixed across actions. After multiplying by $w$ and normalizing, the two laws have at least the mass $1-b$ in common; match exactly the mass $1-b$ of them on the same states and pair the rest arbitrarily. What changes here is the comparison of marginal utilities on those two parts.

Suppose two optimal actions are $x>y$ at peer distance $v$. Feasible moves toward each other imply that the tilted expected marginal at $x$ is nonnegative and at $y$ nonpositive. Matched states contribute at most $J(v)-L(x)+L(y)$ to the difference, and unmatched states at most $U(1)-U(x)+U(y)$. The matched mass is kept at exactly $1-b$ because the bound on unmatched states need not exceed the bound on matched ones (for example when $J=U(1)$). Convexity of $L$ and $U$ and $y\ge\ell$ give $L(x)-L(y)\ge L(\ell+x-y)-L(\ell)$, and the same for $U$. Thus
\[
\Lambda(\ell+x-y)-\Lambda(\ell)\le(1-b)J(v)+bU(1),
\]
and with $x-y\le s$ this is $x-y\le D_e(v)$. Reverse the ordering for the opposite sign. Iteration of \eqref{n3:eq6} increases to the least fixed point by continuity and comparison with every supersolution. The other reply map therefore preserves the feasible box of radii $r$ about any given equilibrium, and Brouwer's theorem on that box supplies a match, in both directions. No monotonicity of the actual replies is required.

\smallskip\noindent\textbf{Attaining both directions.} Use an independent three-label coordinate per agent. The objective law has a shared label of mass $1-e$ and the agent's own label of mass $e$. The subjective law moves only that latter mass to a third label. At the two exclusive labels use $w=1$ and marginals $-U(a)$ and $U(1)-U(a)$ respectively. At the common label use $w=1/\kappa$ and
\[
m=g(z)-L(a),\qquad g(z)=\min\{L(1),\,\Lambda(\ell)/(1-b)+J(z-\ell)\}
\]
(omit the common label if $b=1$). Monotonicity and subadditivity imply $|J(v)-J(v')|\le J(|v-v'|)$. These marginals meet \eqref{n3:eq5}. At the lower profile the objective marginal is nonpositive. The subjective reply equals $\ell+D_e(z-\ell)$, including when $g$ is clipped, because clipping makes the raw optimum one. The lower profile is therefore a correct equilibrium, and the subjective reply map is increasing, so its least equilibrium is $\ell+r$ and every subjective equilibrium lies above it. This attains the reverse excess and the least-to-least distance. Swap the roles of the exclusive labels in the two laws for the forward excess.
\end{proof}

The usual sensitivity estimate divides a change of the gradient by a lower curvature bound, as in Chaudhuri, Monteleoni and Sarwate (2011, Lemma~7), and bounding the movement of optimal solutions by inverting a growth function of the objective is the method of quantitative stability in stochastic programming (Rachev and R\"omisch, 2002, Remark~2.5). Here the shared and the reassigned states contribute different curvature increments. A construction that attains both increments must also respect the lower feasible endpoint.

\subsection*{Uniform robustness with borrowing limits}\label{n3:sec3.3}

Let $H=D_0$, a capped inverse increment of $L$ applied to $J$. It is subadditive because the inverse increment is concave, increasing and zero at zero, and composition with the nondecreasing subadditive $J$ keeps this. Take a family of the classes of Section~\ref{n3:sec} with the same $K$, allowing growing finite populations and shrinking widths. In this subsection use the maximum norm and a common raw cap $e$.

\begin{theorem}[Uniform robustness on intervals]\label{n3:thm5}
The supremum over the family of either directed frontier tends to zero as $e\downarrow0$ if and only if both tests below pass (empty infima are $+\infty$ and empty suprema zero):
\begin{equation}\label{n3:eq7}
\begin{aligned}
&\inf_{\text{classes},\ 0\le v\le s,\ \|v\|_\infty\ge\alpha}\ \max_i\bigl(v_i-H_i(v)\bigr)>0\quad\text{for every }0<\alpha\le1,\\
&\lim_{k\to\infty}\ \sup_{\text{classes},\ i:\ \kappa_i\ge k}s_i=0 .
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
Write $\tau=e/(1-e)$, so that $b/(1-b)=\tau\kappa$. Before clipping, the equation for a response increment $d$ is \eqref{n3:eq6} divided by $1-b$:
\begin{equation}\label{n3:eq8}
L(\ell+d)-L(\ell)=J(v)+\tau\kappa\,[U(1)-U(\ell+d)+U(\ell)].
\end{equation}
By convexity and $U'\ge1$ the bracket lies between $U(1-d)\ge1-d$ and $U(1)\le K$. Since $H_i=D_0$ solves \eqref{n3:eq8} with $\tau=0$, at an unclipped root $L_i(\ell_i+r_i)-L_i(\ell_i+H_i(r))\le\tau\kappa_iK$, and $L_i'\ge1$ gives $r_i-H_i(r)\le\tau\kappa_iK$. When $r_i=s_i$ the inequality $\Lambda(u)-\Lambda(\ell)\le(1-b)J(r)+bU(1)$, divided by $1-b$, gives the same bound. Hence
\[
0\le r_i-H_i(r)\le\min(s_i,\tau\kappa_iK).
\]

\emph{Sufficiency.} Fix $\alpha>0$ and let $\mu(\alpha)>0$ be the infimum in the first test of \eqref{n3:eq7}. By the second test choose $k$ with $s_i<\mu(\alpha)$ whenever $\kappa_i\ge k$, and then $\tau$ with $\tau kK<\mu(\alpha)$. If some class had $\|r\|_\infty\ge\alpha$, some row would have $r_i-H_i(r)\ge\mu(\alpha)$, while the display bounds this by $s_i<\mu(\alpha)$ when $\kappa_i\ge k$ and by $\tau\kappa_iK<\mu(\alpha)$ otherwise. Hence $\|r\|_\infty<\alpha$ in every class at all smaller caps, and Theorem~\ref{n3:thm4} turns this into the frontiers.

\emph{Necessity of the second test.} If it fails, there are arbitrarily large stake ratios with widths bounded below. When $\tau\kappa_i\ge1$ we have $b_i\ge1/2$, and \eqref{n3:eq6} at $v=0$ with $\Lambda_i'\le K$ and $U_i(1)\ge1$ gives $Kr_i\ge b_iU_i(1)\ge1/2$ unless $r_i=s_i$; so $r_i\ge\min(s_i,1/(2K))$ at every positive cap.

\emph{Necessity of the first test.} Suppose the least roots are uniformly small (by Theorem~\ref{n3:thm4} this is what uniform convergence of the frontiers means). Fix $\alpha$ and take positive odds $\tau$ giving roots $p$ with $\|p\|_\infty<\alpha/2$ in every class. For $p_i<s_i$, \eqref{n3:eq8}, $\kappa_i\ge1$, the lower bound on the bracket and $L_i'\le K$ give $H_i(p)\le p_i-\nu$ with $\nu=\tau(1-\alpha/2)/K$. Choose smaller positive odds giving roots $p'$ uniformly below $\nu/2$ in maximum norm. On all positive widths $p'_i>0$, and $H(p')\le p'$. For any $v$ in the first test choose $j$ maximizing $(v_i-p_i)^+/p'_i$ over the rows with positive width. The maximum is positive, so $p_j<v_j\le s_j$. With $N$ its ceiling, split $v$ into $v\wedge p$ and $N$ equal pieces of the remainder, each bounded by $p'$. Then
\[
H_j(v)\le H_j(p)+NH_j(p')\le p_j-\nu+Np'_j<v_j-\nu/2 .
\]
This proves the uniform gap, including rows that can be clipped elsewhere.
\end{proof}

If either test fails, monotonicity in the cap and Theorem~\ref{n3:thm4} give economies at $e_k=1/k$ with displacement above half the positive limiting supremum. For a fixed set of primitives, compactness reduces the first test to the absence of a nonzero $v\le H(v)$. This also implies uniqueness of equilibrium in each game: two equilibria of the same law satisfy $d\le D_0(d)=H(d)$, hence coincide.

For a fixed game the forward excess still vanishes: apply \eqref{n3:eq6} at $v=0$ in the compactness argument of Section~\ref{sec:fixed}. The copying example there remains admissible, so the reverse excess can still jump.

The proof follows that of Theorem~\ref{thm:uniform}, and its sufficiency half is of the uniform small-gain type of Mironchenko, Kawan and Gl\"uck (2021, Proposition~7.1). The second test replaces the bound on stake ratios in Theorem~\ref{thm:uniform}: large stakes are allowed where the feasible intervals are narrow.

\subsection*{How curvature affects saving}\label{n3:sec3.4}

\paragraph{Where quadratic preferences are enough.} For $L(a)=U(a)=a$, $J=H$, $\ell=0$ and $u=1$, condition \eqref{n3:eq5} forces $m=g-a$. This recovers the benchmark of Section~\ref{sec:model} exactly, at unit curvature normalization, and \eqref{n3:eq6} reduces to the map $b+(1-b)H$ of \eqref{eq:root}. The two-agent copying example of Section~\ref{sec:fixed} therefore lies in this class with the same displacement $e/(1-\gamma+\gamma e)$; along $\gamma_k=1-e_k$ it tends to $1/2$, not to zero.

If $L(a)=a$ and $U(a)=Ka$, the sharp unconstrained comparison is $\widehat b+(1-\widehat b)J$ with $\widehat b=\kappa Ke/(1-e+\kappa Ke)$, capped at one. The extremal economies of Theorem~\ref{n3:thm4} are quadratic here even though the upper bound permits varying curvature. Fixing $L=U=a+a^2$ instead forces a cubic utility up to linear and constant terms. With $J=0$, $\kappa=1$ and $e=1/4$, the largest move is $(\sqrt3-1)/2$, against $1/2$ in the broader class with $K=3$. The derivative at a single action would miss this restriction.

\paragraph{A borrowing limit separates locally identical savers.} Let signed saving be $x=a-1/2$, current consumption $c_0=1-x$ and later consumption $c_1=2+\theta x$, with gross return $\theta\in\{1,2\}$. Up to fixed scaling and action-independent constants the objective is $C_\phi(c_0)+(2/3)c_1$, where
\[
C_\phi(c)=c-\tfrac12(c-1)^2-\tfrac{\phi}{4}(c-1)^4,\qquad \phi\in\{0,4\}.
\]
Current marginal utility is nonnegative on the relevant interval. Curvature is $1+3\phi x^2\in[1,4]$ and the marginal span across returns is $2/3$. In the variable $a=x+1/2$ the example belongs to the class of Section~\ref{n3:sec} with $K=4$, $L(a)=a$, $U(a)=4a$ and $w=1$, after multiplying the utility by $1/2$; this is the fixed scaling. For $q=Q(\theta=2)$ the interior condition is $x+\phi x^3=(2/3)(q-1/2)$. At the true $q=1/2$ both savers have $x=0$, curvature one before the common scaling, and slope $dx/dq=2/3$. After the same news lowers $q$ to $19/125$, desired borrowing is $0.232$ for the first saver ($\phi=0$) and $0.200$ for the second ($\phi=4$). A borrowing limit of $0.22$ binds only for the first.

\begin{center}
\begin{tabular}{lcc}
\toprule
Saving rule & $\phi=0$ & $\phi=4$\\\midrule
Only $|x|\le 1/2$ & $-29/125$ & $-1/5$\\
Also $x\ge-11/50$ & $-11/50$ (binds) & $-1/5$\\
\bottomrule
\end{tabular}
\end{center}

For a separate risk comparison use $\phi=0$, current consumption $c_0=Y-x$ with wealth $Y$ near one, and terminal utility $c-\rho(c-2)^2/2$ with $0\le\rho\le1/2$. Its absolute risk aversion $\rho/[1-\rho(c-2)]$ rises with $\rho$. The solution, clipped to the feasible savings interval, is
\[
x=\frac{Y-1+(2/3)(q-1/2)}{1+(2/3)\rho(1+3q)}.
\]
Higher risk aversion dampens the move from zero at $Y=1$. Wealth can change which limit binds. No universal comparative static follows for other payoff specifications.

Pratt (1964, Theorem~1, p.~128) shows that ranking absolute risk aversion at every wealth level orders risk premia across gambles; equal curvature at one optimum, as in the borrowing example, is a weaker condition. Carroll and Kimball (manuscript of 2005, Theorem~3; published as Carroll, Holm and Kimball, 2021) show that, under their timing and risk assumptions, an added liquidity constraint weakly strengthens the saving response to added risk; here a probability error leaves the feasible set fixed.

\subsection*{Selection and rare types}\label{n3:sec3.5}

\paragraph{Proof of the selection bound in Theorem~\ref{n3:thm4}.} If the actual replies are increasing, iterating from the interval endpoints gives least and greatest equilibria. A match to the least equilibrium under either law bounds the other least equilibrium from above by the first plus $r$. Reversing the roles gives the absolute bound. The top case reverses the inequalities. Reflection of actions would reverse the curvature profiles, so it cannot by itself prove sharpness at the top; the next result does.

\begin{proposition}[Sharpness with unique equilibria]\label{n3:prop6}
When arbitrarily many finite types are allowed, $\|r\|$ is also the sharp supremum on the subclass of increasing games with unique equilibria under both laws. In particular the greatest-to-greatest bound is sharp.
\end{proposition}

\begin{proof}
Fix a finite depth $M$. Each agent has types $0,\ldots,M$. Type zero chooses $\ell_i$ by a marginal $-L_i(a)$. Give the all-zero profile mass one before normalization. For each $(i,k)$ with $k\ge1$ give mass $\eta^k$ to the profile with $i$ at $k$ and all others at $k-1$, for $\eta>0$. These are distinct profiles. Normalize the joint law.

In its designated profile, type $(i,k)$ faces only peer types one layer below it. Give it the three-label experiment of the proof of Theorem~\ref{n3:thm4} conditional on that profile. On every other profile containing that type use weight one and marginal $-L_i(a)$, independent of the peers (any weight in $[1/\kappa_i,1]$ works). The subjective change preserves each type's profile probabilities and changes only the label distribution in its designated profile. Its raw TV is $c_ke_i$, where $c_M=1$ and $c_k=1/(1+(n-1)\eta)$ for $1\le k<M$; this follows by summing the masses of the profiles in which the type is a lower peer. The reference law is a single coherent joint distribution. The subjective changes use the independent conditional budgets of the subsection ``Beyond quadratic preferences'' above.

Both systems are triangular in the type index, since the replies of layer $k$ depend only on layer $k-1$. Each therefore has exactly one equilibrium. The objective profile is everywhere at its lower limit. For fixed $M$, as $\eta\downarrow0$ the highest subjective layer approaches $\ell+D_e^M(0)$ by continuity and induction. Letting $M\to\infty$ proves the claimed supremum, since $D_e^M(0)$ increases to $r$. For $n=1$ there is no strategic effect and the direct experiment suffices.
\end{proof}

This construction uses the maximum over types within each agent as the distance, and the supremum is approached, not attained. The rare types in high layers can have large equilibrium displacements while carrying very little weight in ex ante welfare. Fixing the type law, as in Section~\ref{n4:sec}, removes this freedom to create rare types.

\paragraph{Other selections and local derivatives.} For an unrestricted pair of equilibria, iterating \eqref{n3:eq6} from $s$ bounds the difference by its greatest root. Such a pair may already differ at $e=0$. A discontinuous choice between equilibria cannot establish creation or loss of equilibria. Under the gap test of Theorem~\ref{n3:thm5}, uniqueness removes this ambiguity. At an interior regular equilibrium with smooth marginals, the implicit function theorem still gives a local branch with $\dot z=(I-D_zB_P)^{-1}\dot B$, where now
\[
\dot B_{it}=\frac{\sum_\omega\dot P_{it}(\omega)\,w_{it}(\omega)\,m_{it}(z_{it},z,\omega)}{\E_{P_{it}}[w_{it}(-\partial_a m_{it})]};
\]
with $m=g-a$ this is the formula of Section~\ref{sec:fixed}. The borrowing example shows why such a local derivative cannot identify \eqref{n3:eq6}.
\section{Coherent beliefs}\label{n4:sec}

\subsection*{Which posterior beliefs can coexist?}\label{n4:sec4.1}

The earlier constructions let each type change its beliefs independently. We now ask which changes a single statistical model can generate. Fix a finite objective joint law with full support, $P(\theta,t)=\pi_\theta L(t\mid\theta)$, where $\theta$ is the hidden state, $t=(t_1,\ldots,t_n)$ is the signal profile and $L$ is the likelihood. Full support means positive probability at every feasible state. We say \emph{Cartesian support} when every combination of signals and hidden states is possible. A cell $k=(i,t_i)$ contains all compatible $\omega=(\theta,t)$. Write $P_k,Q_k$ for the full conditional rows. Distances constrain each $\TV(P_k,Q_k)\le e_k$. For ex ante budgets use instead $\sum_{t_i}P(t_i)\TV(P_k,Q_k)\le\bar e_i$, with the objective weights fixed. These are different feasible sets: a rare cell can exhaust its conditional budget while having little effect ex ante.

\paragraph{One linear feasibility test.} Use the same objective law, games and metric in the following comparisons. Free rows are independent probabilities on their cells. A shared subjective model is represented by one joint table $\Pi$. Require $\Pi\ge0$, $\sum\Pi=1$ and $\Pi(k)>0$ for every named cell. Use a specified floor $\Pi(\omega)\ge\varphi>0$ when stated. The objective minimum is fixed and strictly positive. Under a common subjective prior with the true experiment, require $\Pi(\theta,t)=\hat\pi_\theta L(t\mid\theta)$ with $\hat\pi$ in the probability simplex. Under a shared misspecified likelihood with fixed hidden-state prior, require $\sum_t\Pi(\theta,t)=\pi_\theta$. Additional linear restrictions on likelihood entries may be appended. Both classes are subsets of the free rows. Neither shared class need contain the other.

\begin{proposition}[Joint feasibility]\label{n4:prop7}
A proposed table of rows $q_k$ is simultaneously feasible exactly when the relevant system above has a solution satisfying
\begin{equation}\label{n4:eq9}
\Pi(\omega)=q_k(\omega)\sum_{\omega'\in k}\Pi(\omega')\qquad(\omega\in k,\ \text{all }k).
\end{equation}
For proposed hidden-state posteriors, sum the left side over the corresponding states in $k$ and use the proposed marginal on the right.
\end{proposition}

\begin{proof}
Necessity is Bayes' formula. Conversely, normalize within cells. In the likelihood model divide the joint table by $\pi_\theta$ to recover one stochastic experiment. For strict cell positivity without a floor, maximize a common lower bound on the finitely many cell masses and require a positive optimum.
\end{proof}

With unspecified rows the uniform TV cap can be written as
\[
\sum_{\omega\in k}|\Pi(\omega)-P_k(\omega)\Pi(k)|\le 2e_k\Pi(k),
\]
which is linear with auxiliary absolute-value variables. The ex ante constraint can require ratios when $\Pi(k)$ varies. Bayes averaging always uses the signal probabilities of the generating table. Conditional independence under an altered likelihood would add nonlinear constraints; it is not imposed in the shared-likelihood example of the subsection ``Two agents with overlapping signals'' below.

Proposition~\ref{n4:prop7} is Bayes' rule together with linear feasibility. Checking whether given posteriors admit a common prior is a linear problem; Samet (1998) and Feinberg (2000) study common priors in this form, and Rodrigues-Neto (2012, Section~3) reduces the consistency of positive posterior rows with a common prior to conditions on a basis of cycles. For distributions of posteriors, Kamenica and Gentzkow (2011, Proposition~1) show that with one receiver and a freely chosen signal any finite distribution of posteriors averaging to the prior is feasible, and Arieli, Babichenko, Sandomirskiy and Tamuz (2021, Theorems~2--3 and Lemma~3) test whether some experiment can generate proposed joint posterior distributions for a binary state. Here the experiment or the hidden-state prior is fixed, and overlapping signals impose further joint restrictions.

\subsection*{How a shared model changes the bound}\label{n4:sec4.2}

Use the quadratic preferences of Section~\ref{sec:model} at fixed $P$ and $L$ and fixed signal spaces. State targets can use all of $\omega$ and only the actual peer actions. Weights lie in $[1/\kappa_i,1]$. For each feasible table and weight system, normalize $wP_k$ and $wQ_k$ separately to $p_k$ and $q_k$, and write $\delta_k=\TV(p_k,q_k)$. For type distances $v$ define
\begin{equation}\label{n4:eq10}
h_{k\omega}(v)=H_i\bigl((v_{j,t_j(\omega)})_j\bigr),\qquad T_k(v)=\delta_k+\sum_{\omega\in k}\min(p_{k\omega},q_{k\omega})\,h_{k\omega}(v).
\end{equation}
For an information class $\mathcal C$ (free rows, a common prior or a shared likelihood, with the restrictions of the subsection above), let $F_{\mathcal C}$ denote the supremum of the specified equilibrium distance over admissible games and beliefs in that class. Define $r=\lim_mT^m(0)$ and $R_{\mathcal C}=\sup_{Q\in\mathcal C,\,w}\|r\|$, using the same norm on type distances, for example the maximum. The distance between two profiles is the same norm applied to their type-by-type differences; for the maximum norm this is the metric of Section~\ref{sec:model}. $H$ satisfies the continuity, monotonicity, own-coordinate omission and subadditivity restrictions of Section~\ref{sec:frontier}. In this section actions lie in the unit interval.

\begin{theorem}[Equilibrium displacement under coherent beliefs]\label{n4:thm8}
For either directed frontier and for Hausdorff distance, in any of the information classes,
\[
R_{\mathcal C}/2\ \le\ F_{\mathcal C}\ \le\ R_{\mathcal C}.
\]
Equality with the upper bound holds if \emph{either} $H_i(v)\le\|v\|_\infty$ for all $i,v$, \emph{or} $H_i(\alpha v)\ge\alpha H_i(v)$ for $0\le\alpha\le1$. The second condition includes concave responses with slopes above one. The same sharp bound applies to least and greatest selections on increasing games in these two cases.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{n4:thm8}: the two estimates]
Match the tilted conditional masses \emph{state by state}. Their shared mass at $\omega$ transmits at most $h_{k\omega}(v)$ and the excess mass transmits at most one. This proves \eqref{n4:eq10} as a reply bound. The invariant-box argument of Step~2 of the proof of Theorem~\ref{thm:exact}, applied to type coordinates, gives the upper estimate.

For the reverse excess set $I_{k\omega}=\one_{\{q_{k\omega}>p_{k\omega}\}}$ and $y_k=\frac12\sum_\omega p_{k\omega}I_{k\omega}$. Use the state targets
\[
g_{k\omega}(z)=\tfrac12I_{k\omega}+\min\{\tfrac12,\,h_{k\omega}((z-y)_+)\}.
\]
They satisfy the modulus by subadditivity and are increasing. Then $y$ is a $p$ equilibrium. Every $q$ equilibrium is at least $y+\delta/2$. Inductively each is at least $y+T^m(0)/2$, since $\min\{\frac12,H(v/2)\}\ge H(v)/2$ and $q\ge\min(p,q)$. Take the limit. For the forward excess switch which law anchors the constructed target, keeping the same objective prior and subjective table. This proves the lower estimate.
\end{proof}

\paragraph{Why full support matters.} The binary construction of Step~3 of the proof of Theorem~\ref{thm:exact} can move probability to a state that never occurs under the objective law. Under full support each state also influences the correct reply. To recover the upper bound, the targets must let the two replies differ while keeping the correct equilibrium fixed. The next construction does this at one feasible table at a time.

\subsection*{Constructing games that attain the bound}\label{n4:sec4.3}

\begin{proof}[Proof of the equality cases of Theorem~\ref{n4:thm8}]
For $0<\lambda<1$ replace $H$ by $\lambda H$, and use $h$, $T$, $r$ for the resulting quantities. At fixed rows use the same $I$ as in the proof of the two estimates above. Let
\[
\bar g_{k\omega}=(1-h_{k\omega}(r))I_{k\omega},\qquad y_k=\sum_\omega p_{k\omega}\bar g_{k\omega},
\]
\begin{equation}\label{n4:eq11}
g_{k\omega}(z)=\bar g_{k\omega}+\min\{h_{k\omega}(r),\,h_{k\omega}((z-y)_+)\}.
\end{equation}
Each target is admissible. The point $y$ is a $p$ equilibrium, and $y+r$ is a $q$ equilibrium by \eqref{n4:eq10}. Indeed, with $c_k=\sum_\omega(q_{k\omega}-p_{k\omega})_+(1-h_{k\omega}(r))$ one has
\[
r_k=c_k+\sum_\omega q_{k\omega}h_{k\omega}(r),\qquad c_k\ge(1-\lambda)\delta_k .
\]
This also proves $y+r\le\one$. If $H$ is nonexpansive in the stated sense, \eqref{n4:eq11} is a strict contraction after averaging under either law, and both equilibria are unique.

For the second shape condition, all $q$ equilibria dominate $y$, and their increments are fixed points of
\[
G_k(v)=c_k+\sum_\omega q_{k\omega}\min\bigl(h_{k\omega}(r),h_{k\omega}(v)\bigr).
\]
Let $v$ be the least root, so $v\le r$. For rows with $\delta_k>0$ put $\alpha=\min v_k/r_k$ over those rows. If none exist, $r=0$. Otherwise $0<\alpha\le1$, since $v_k\ge c_k\ge(1-\lambda)\delta_k>0$ on those rows. Set $z=\min(r,v/\alpha)$. On the positive-error rows $z_k=r_k$, hence $T_k(z)\le z_k$. On any other row $p=q$ and $v_k=\sum_\omega q_{k\omega}h_{k\omega}(v)$. Since $\alpha z\le v$, the shape restriction gives $T_k(z)\le v_k/\alpha$, and also $T_k(z)\le r_k$. Thus $z$ is a supersolution. Leastness yields $z=r$ and $v\ge\alpha r$. In a minimizing positive-error row,
\[
v_k\ge\alpha r_k+(1-\alpha)c_k .
\]
It follows that $\alpha=1$. Every opposite equilibrium therefore lies at least $r$ above the designated anchor. Reanchor at $Q$ for the forward excess. The lower endpoints of the two equilibrium sets are $y$ and $y+r$. Reflect all targets and actions for the upper selection. The matching argument gives the corresponding upper bounds.

As $\lambda\uparrow1$, the least roots increase and stay below the original least root. Continuity makes their limit a fixed point of the original map, hence the least root. This gives a sequence using one jointly feasible model throughout, including zero-error rows and multiplicity.
\end{proof}

The statistical step and the equilibrium step are distinct: the subsection ``Which posterior beliefs can coexist?'' imposes the stated restrictions on the statistical model before \eqref{n4:eq11} converts its posterior shifts into an equilibrium displacement. Kajii and Morris (1998, Proposition~5) show that when two priors are close in their sense, equilibria of one game have approximate equilibria of the other with approximately the same payoffs; Theorem~\ref{n4:thm8} instead bounds the distance between the exact equilibrium sets within an information class.

\subsection*{Which errors can the network transmit?}\label{n4:sec4.4}

Use the maximum norm from here on. By Theorem~\ref{n4:thm8}, uniform robustness of a family for general $H$ is equivalent to the following test: for every $a>0$ some common positive cap must allow \emph{every} feasible table and weighting to admit $0\le v\le a\one$ with $T(v)\le v$. Sufficiency follows from the least root. Necessity uses the lower bound $F_{\mathcal C}\ge R_{\mathcal C}/2$ at tolerance $a/2$.

\paragraph{Linear peer effects with missing directions.} Let $H_i(v)=\sum_jA_{ij}v_j$, with $A\ge0$, zero diagonal and row sums at most one. In \eqref{n4:eq10} write $T(v)=\delta+Mv$. Define a second matrix $M_0$ by replacing overlap masses with correct masses,
\[
(M_0)_{k,(j,t)}=A_{ij}\sum_{\omega\in k:\ t_j(\omega)=t}p_{k\omega},\qquad M_{k,(j,t)}=A_{ij}\sum_{\omega\in k:\ t_j(\omega)=t}\min(p_{k\omega},q_{k\omega}).
\]
Linear $H$ with row sums at most one meets both shape conditions of Theorem~\ref{n4:thm8}, so the exact maximum-norm frontier is the supremum of $\|\sum_{m\ge0}M^m\delta\|_\infty$. These partial sums increase and are bounded by one, even when $I-M$ is singular, since they are the iterates $T^m(0)$. Allow arbitrary finite networks and define
\[
V(e)=\sup_{\text{feasible}}\Bigl\|\sum_{m\ge0}M_0^m\delta\Bigr\|_\infty .
\]

\begin{theorem}[A test based on expected visits]\label{n4:thm9}
With $\infty/(1+\infty)=1$, the exact frontier $F_{\mathcal C}(e)$ of the linear class satisfies
\[
\frac{V(e)}{1+V(e)}\ \le\ F_{\mathcal C}(e)\ \le\ \min(1,V(e)).
\]
Hence $V(e)\to0$ is necessary and sufficient for uniform robustness.
\end{theorem}

\begin{proof}
Since $M\le M_0$ entrywise, termwise comparison gives $r=\sum_mM^m\delta\le\sum_mM_0^m\delta$, and $r\le\one$; this proves the upper bound. Row $k$ of the nonnegative difference $M_0-M$ sums to $(\sum_jA_{ij})\sum_\omega\bigl(p_{k\omega}-\min(p_{k\omega},q_{k\omega})\bigr)=(\sum_jA_{ij})\delta_k\le\delta_k$. Consequently
\[
r=\delta+Mr\ge\delta+M_0r-\|r\|_\infty\delta=(1-\|r\|_\infty)\delta+M_0r .
\]
Iterating $N$ times gives $r\ge(1-\|r\|_\infty)\sum_{m<N}M_0^m\delta$. Taking the maximum norm, $\|r\|_\infty\ge V_N/(1+V_N)$, where $V_N=\|\sum_{m<N}M_0^m\delta\|_\infty$. Let $N\to\infty$ and take suprema; the map $x\mapsto x/(1+x)$ is increasing.
\end{proof}

For linear $H$ the matrix $M_0$, which weights each peer type by the network coefficient times the correct conditional probability of that type, has the form of the interaction structure of Golub and Morris (2020), a Markov matrix on agents' signals that combines the network and beliefs; here it may lose mass where the row sums of $A$ are below one, and Theorem~\ref{n4:thm9} measures the error transmitted through it by expected visits.

For a fixed finite network with positive support and bounded stakes, call a row variable if its posterior can change at arbitrarily small caps. Robustness fails exactly when such a row lies in a closed communicating class of $M_0$ with no loss of row mass. The sign pattern of $M_0$ and its row sums do not depend on the weights, and every positive entry is at least $A_{ij}\min_\omega P_k(\omega)/\kappa_i$. If a variable row lies in such a class, the correct chain started there visits it infinitely often in expectation, so $V(e)$ is infinite at every $e>0$ and the frontier is one by the proof of Theorem~\ref{n4:thm9}. Otherwise every row in a closed class without loss of row mass has zero error at small caps. From every other row the chain leaves that set of rows, to leakage or to such a class, within a fixed number of steps with probability bounded below uniformly in the weights, because the support is fixed, the weight intervals are compact and $P$ is positive. Geometric blocking then gives a uniformly finite expected number of visits. Since $\delta_k\le b_i\le\kappa_ie$ (Step~1 of the proof of Theorem~\ref{thm:exact}), $V(e)=O(e)$ and the criterion follows.

Now impose Cartesian support. Suppose a nonconstant common joint perturbation is feasible at every small cap independently of the network, and the dimension and the experiment are fixed. Failure of the linear gap gives, by compactness, a limiting substochastic matrix $A$ with a nonzero $v\le Av$. The rows where $v$ is largest contain a closed stochastic class. It reaches all types of at least two agents, since under Cartesian support each edge reaches every type of the peer. If all those conditional rows were unchanged, $\Pi(\omega)/P(\omega)$ for the perturbed joint table would be a function of each of two separate signals, and Cartesian support forces it to be constant. Thus some recurrent row changes. With unit stakes every finite partial sum of visits is continuous in $A$, so the supremum of visits is infinite along the approximating sequence. The uniform gap of Section~\ref{sec:uniform} is therefore necessary in this setting.

\subsection*{Two limits of the common-mass argument}\label{n4:sec4.5}

\paragraph{Why the original gap can be unnecessary.} Let $\theta$ and a signal $s$ observed by agents 1 and 2 be independent fair bits. Agent 3 sees nothing. The state space is the four pairs $(\theta,s)$, with full support on those pairs; signals that disagree across the two informed agents are impossible. Allow only a shared change of the probability of $s=1$ to $1/2+d$, independent of $\theta$, with $|d|\le e\le1/4$. All four masses are at least $1/8$. Use unit stakes, $H_1(v)=v_2$, $H_2(v)=v_1$ and $H_3=0$. The conditional rows of agents 1 and 2 are unchanged, while the row of agent 3 has TV $|d|$. The exact frontier is $e$, even though the copying block violates the gap of Section~\ref{sec:uniform}: an error in that block is impossible under this likelihood restriction.

\paragraph{The overlap upper bound can be strict.} Take two agents, no signals, a fair bit, unit stakes, $e=2/5$ and a common subjective probability in $[1/10,9/10]$. Let each peer modulus be
\[
h(s)=0.9s+0.5\,\dist(s,0.4\mathbb Z).
\]
It is increasing, subadditive and $1.4$-Lipschitz. At the cap the overlap map is a contraction of factor $0.84$ with root one. Yet either directed excess is at most $0.999$. Suppose an equilibrium $y$ had distance greater than $0.999$ from the opposite set, and compare it with any opposite equilibrium $x$. One coordinate gap exceeds $0.999$. By \eqref{n4:eq10} the other must exceed $0.998$, since $h(0.998)=0.9972$. Each $y_i$ is thus within $0.002$ of an endpoint. Every state target at $y$ is within $0.02$ of that endpoint, because every atom weighs at least $0.1$ under either law. The opposite reply at $y$ differs from $y$ by at most $0.02$. Its box of radius $0.4$ is invariant, since $0.02+h(0.4)=0.38$. Brouwer's theorem contradicts the proposed distance. The example also works for free rows with the same cap.

\paragraph{Exact limiting program for arbitrary subadditive moduli.} Fix a direction and optimize jointly over permissible rows, weights, an anchored equilibrium $y$ of the first law, and target values at a dyadic mesh of each state's peer cube plus its realized anchor. Impose the pairwise modulus inequalities on these values. Extend each target by
\[
g(z)=\min\Bigl\{1,\ \min_{\zeta\ \text{sampled}}\bigl[g(\zeta)+H_i(|z-\zeta|)\bigr]\Bigr\}.
\]
Maximize the distance from $y$ to the nearest fixed point of the other law for these extensions. This is a finite-variable optimization, with a universal quantifier over candidate matches. Its suprema increase to the exact directed frontier, as shown in the next subsection. It requires no moving reference prior.

\paragraph{Even under Cartesian support.} For a second example, take two uninformed agents with unit stakes, a fixed fair bit and peer coefficient $1-u$ for $0<u\le1/2$. Require a common subjective prior within $u^2$ of the true prior, in addition to the common error cap $e$. All atoms are at least $1/4$. Every member permits changes, yet $V(e)=\sup_u\min(e,u^2)/u=\sqrt e$ for $e\le1/4$. Thus the family is uniformly robust while the strategic gap vanishes. Here the restriction on the model explicitly varies with the network.

\subsection*{Computing the bound for general responses}\label{n4:sec4.6}

\paragraph{Why the successive programs converge.} By monotonicity and subadditivity each term in the minimum has the required modulus, as does their minimum. The pairwise inequalities reproduce the assigned values and the anchor. Refining the mesh preserves earlier extensions by assigning their old values to new nodes. Every program therefore produces admissible economies, and its supremum cannot decrease.

Conversely, sample any admissible economy and any first-law equilibrium $y$ on successively finer grids, retaining $y$ at every level. Each extension differs from the true target by at most $2H_i(2^{-m}\one)$ on a grid of width $2^{-m}$, using a nearest sample and the two modulus inequalities. Thus the opposite best replies converge uniformly. By compactness every limiting subsequence of nearest opposite equilibria is an equilibrium of the original opposite law. The lower limit of their distances from $y$ is at least the original nearest distance. This yields the reverse bound on the limiting supremum. Interchange the laws and take the larger answer. Choosing approximate optimizers constructs a sequence. The argument gives no general finite stopping rule. For semialgebraic data, each individual strict threshold test can be expressed in the first-order theory of real closed fields.

\paragraph{When does the unrestricted frontier survive?} For the two shapes of Theorem~\ref{n4:thm8}, the exact test is whether feasible tables and weights can make the norm of the least root approach the free supremum. At a strict common contraction, roots are continuous by the contraction estimate, and the table and weight sets are compact under closed floors. Then survival is equivalent to a free maximizing table and weights satisfying the coherent constraints; otherwise the maximum is strictly smaller. The same conclusion holds under uniqueness of every comparison root, by the subsequence argument. In the general mesh formulation compare the two increasing limits. Equality need not mean attainment.

\paragraph{Combining coherence with nonquadratic utility.} Take the subclass of Section~\ref{n3:sec} with marginals $m=g_{k\omega}(z)-f_i(a)$, so that both curvature functions of \eqref{n3:eq5} equal $f_i$, where $f_i$ is convex with $1\le f_i'\le K$ and $f_i(0)=0$, and $0\le g\le f_i(1)$. Assume that the map $H=D_0$ of Section~\ref{n3:sec} (defined before Theorem~\ref{n3:thm5}) has no nonzero $v$ with $v\le H(v)$; then all equilibria are unique. Optimize over the \emph{same} feasible tables and weights, two profiles $x,y$ and state values $g^x_{k\omega},g^y_{k\omega}$ satisfying
\[
0\le g^x_{k\omega},g^y_{k\omega}\le f_i(1),\qquad |g^x_{k\omega}-g^y_{k\omega}|\le J_i\bigl((|x_{j,t_j}-y_{j,t_j}|)_j\bigr).
\]
Require $f_i(x_k)$ to equal $\sum_\omega q_{k\omega}g^x_{k\omega}$ clipped to $[f_i(\ell_i),f_i(u_i)]$, and similarly $f_i(y_k)$ from $p$ and $g^y$. The maximum of $\|x-y\|$ is the exact frontier for compact feasibility sets. Necessity follows by evaluation. For sufficiency use the preceding minimum extension with just the two anchors, modulus $J$ and cap $f_i(1)$. The optimality equations then hold, and uniqueness fixes the match. This also works with zero-width intervals. It gives an exact finite program when the weighted-mean action formula is unavailable.

\subsection*{Two agents with overlapping signals}\label{n4:sec4.7}

Let $\theta=\pm1$ be fair. Conditional on $\theta$, two independent signals equal it with probabilities $3/4$ and $2/3$. In the order $1+,1-,2+,2-$ the correct probabilities of $\theta=+1$ are $(3/4,1/4,2/3,1/3)$. Use unit stakes, $H_i(v)=v_j/2$, and cap each full conditional TV at $1/6$. The objective joint minimum is $1/24$. The two common-model examples below allow a joint floor of $1/36$. In the examples, all free conditional rows can be required to have atoms of at least $1/100$ on compatible states.

\paragraph{A common prior, with likelihood fixed.} One common prior multiplies every posterior odds by the same positive number $\tau$; the implied prior is $\tau/(1+\tau)$. At the two positive signals, proposed posteriors $(6/7,4/5)$ both require $\tau=2$, hence prior $2/3$. Replacing $4/5$ by $1/2$ requires $\tau=1/2$ for agent 2. The two shifts cannot occur together under any one prior.

Because the peer signal conditional on $\theta$ is unchanged, the full conditional TV equals the absolute posterior shift. Intersecting the four odds intervals gives $1/2\le\tau\le2$. The endpoints are symmetric. For $\tau\ge1$ the overlap operator increases with $\tau$, since it is one minus the sum of overlap masses times $1-h$, and those masses decrease weakly. The same holds moving downward from one. At $\tau=2$ the posterior vector is $(6/7,2/5,4/5,1/2)$, the errors are $\delta=(3/28,3/20,2/15,1/6)$, and the off-diagonal blocks of $M$ are
\[
\begin{pmatrix}23/84&29/168\\11/60&29/120\end{pmatrix},\qquad\begin{pmatrix}11/40&19/120\\3/16&11/48\end{pmatrix}.
\]
Thus $(I-M)^{-1}\delta=(2361,2797,2542,2896)/10874$, so the sharp common-prior frontier is $1448/5437\simeq0.2663$. Since $H$ is already a strict contraction, \eqref{n4:eq11} with $\lambda=1$ attains it.

\paragraph{One shared likelihood can do more.} In the cell order $(++,+-,-+,--)$ add $(-1,-1,1,1)/12$ to the likelihood given $\theta=+1$ and its negative to the likelihood given $\theta=-1$. Initially these rows are $(6,3,2,1)/12$ and $(1,2,3,6)/12$. The new rows sum to one and remain positive. Both the hidden prior and the unconditional probabilities of signal pairs are unchanged. Each full conditional changes by $1/12$ in absolute value on four atoms, so every TV cap binds. The overlap row sums are $(1-1/6)/2$ and the least root is constant, $2/7$. This meets the free bound and respects a single shared model. The comparison uses the same class and the same objective experiment throughout.

For a \emph{single fixed game} let $g_i=\one_{\{\theta=+1\}}/2+x_j/2$ and solve the four linear conditional best replies. The aligned priors $2/3,2/3$ move the profile by $5563/33176$. The opposed priors $2/3,1/3$ move it by $320/4147$, and they are feasible only in the free-prior comparison at fixed likelihood. For each prior, row $k$ has intercept $Q_k(\theta=+1)/2$ and coefficient $Q_k(t_j)/2$ on each peer type. These movements describe one game and are smaller than the class bounds.

\subsection*{A fixed prior and correlated errors}\label{n4:sec4.8}

\paragraph{What is lost by fixing the objective law?} Take two linked agents with no signals, a fair bit, cap $e=3/10$, $\kappa=2$ and peer sensitivity $1/2$. With a freely chosen objective law, Theorem~\ref{thm:exact} gives $b=6/13$ and frontier $12/19$. At a fixed fair objective law the most favorable upward change is to $Q(1)=4/5$. For the weight ratio $\sigma=w_1/w_0\in[1/2,2]$, the tilted TV is
\[
\frac{3\sigma}{(1+\sigma)(1+4\sigma)}\le\frac13,
\]
since $(1+\sigma)(1+4\sigma)-9\sigma=(2\sigma-1)^2$. Equality holds at $\sigma=1/2$. A downward change is symmetric, and the same favorable direction and weights work for both agents. Theorem~\ref{n4:thm8} gives the exact displacement $(1/3)/(1-(2/3)/2)=1/2$. A common prior attains the free-row bound at this fixed $P$. In the example of overlapping signals above, by contrast, fixing $P$ leaves the free bound unchanged and imposing a common prior reduces it.

\paragraph{A feasible covariance family.} The random shifts of the subsection ``When errors cancel'' of Section~\ref{sec:nonlinear} were specified separately for each agent. Here one joint likelihood generates both. Let $\theta,s_1,s_2$ now be independent fair signs under $P$. Across models draw $Z_i=\pm1$ with joint probabilities $(1+\rho Z_1Z_2)/4$, $-1\le\rho\le1$. For $0<d<1/4$ set
\[
Q_Z(\theta,s_1,s_2)=\tfrac18\bigl[1+2d\theta(Z_1s_1+Z_2s_2)\bigr].
\]
This one likelihood change preserves the hidden prior and the distribution of signal pairs. Each atom is at least $(1-4d)/8$, $\E_ZQ_Z=P$, and each full row has TV $d$, by summing its four entries. For the two positive signals define the signed errors as the posterior probabilities of $\theta=+1$ minus $1/2$. They equal $dZ_i$ and have covariance $d^2\left(\begin{smallmatrix}1&\rho\\\rho&1\end{smallmatrix}\right)$. The negative-signal errors have opposite signs, so each model's signal-weighted average error is zero.

For the fixed game $g_i=(1-\gamma)(1+s_i\theta)/2+\gamma x_j$, $0<\gamma<1$, each type of agent $i$ has displacement $(1-\gamma)dZ_i+\gamma\Delta_j$ in signed terms, where $\Delta_j$ is the peer's common displacement. The signal marginal is unchanged and the unique solution is $\Delta_i=d(Z_i+\gamma Z_j)/(1+\gamma)$. With $d_-=d(1-\gamma)/(1+\gamma)$, the maximum absolute displacement $D$ obeys
\[
P_Z(D=d)=(1+\rho)/2,\qquad P_Z(D=d_-)=(1-\rho)/2 .
\]
The mean is the corresponding weighted average. The worst supported draw is $d$ unless $\rho=-1$, when it is $d_-$. The smallest $1-\alpha$ upper bound for $0<\alpha<1$ is $d_-$ if $(1+\rho)/2\le\alpha$, otherwise $d$. The absolute change in the population mean is $d$ or zero. The probability over models is distinct from each model's probabilities of signals.
\section{Investment that buys information}\label{n7:sec7}

This section and the next study one long-lived investor whose investment buys a chance of a conclusive public test. The only misspecification is the investor's initial prior. Learning eventually corrects that prior, but the physical stock built before learning can remain.

\subsection*{Timing, payoffs and market clearing}\label{n7:sec71}

The cohort comparison of Section~\ref{sec:paths} applies when current choices do not affect a decision maker's continuation value. Here a long-lived investor chooses investment $a\in[0,1]$ before a public test. Installed capital is $k$ and an external physical stock is $S$. Initially $k=S=0$. The persistent quality is $\theta\in\{0,1\}$ with objective value zero. The investor starts with $q=Q(\theta=1)\in[0,e]$, $e<1$. (The subsection ``Testing when both states are possible'' below replaces the degenerate objective distribution by a fixed prior with full support.) The observable state is $(k,S,q)$, including any revelation. The transition is
\[
k'=a,\qquad S'=\min(1,\gamma S+a),\qquad \gamma\ge0 .
\]
In this section and the next, $\gamma$ is the persistence of the stock; it has no relation to the peer-response weight $\gamma$ of the earlier sections.

After investment an independent uniform draw triggers a conclusive public test with probability $h(a)$. A success reports $\theta$, so $q'=\theta$. A null has the same probability in both states and leaves $q'=q$. Test probabilities are known; the only misspecification is the initial prior. Before revelation, at a common history the total variation between the subjective and the objective law of the latent state is $q$, and that of the signal for an action $a$ is $qh(a)$. There is no fresh misspecification. At a revelation of probability zero, specify the corresponding informed continuation.

The investor values a delayed noncash benefit $\theta k$ and pays $a^2/2$ today. One interpretation is a project whose benefits accrue to an unobserved beneficiary. Neither the private payoff realization nor any other observation of wealth reports quality. Prices reveal only public actions and stocks. A compulsory buyer requires $S$ units of remediation. Competitive supply solves $\max_{0\le y\le1}\varpi y-y^2/2$, so clearing gives $\varpi=y=S$ for $\varpi\in[0,1]$. The buyer and the suppliers are separate from the investor; their strategies enter the price and welfare equations. The investor initially bears none of the remediation cost. Section~\ref{n8:sec8} changes who pays.

An equivalent private problem has the investor order $a$ from a competitive input sector with cost $y^2/4$, anticipating its supply $y=2p_I$ at $p_I\in[0,1/2]$. Clearing gives $p_I=a/2$ and the payment $a^2/2$. This makes the supplier response explicit. We use the direct installation cost for resource accounting below. Under the input variant the real cost is $a^2/4$ after transfers cancel. The filter comparison of the subsection ``Welfare and the decision to prevent damage'' is unchanged.

\subsection*{The Bellman equation}

Let $0<\beta<1$. In payoff units before a common positive affine normalization,
\[
V(k,S,q)=qk+\max_{0\le a\le1}\bigl\{-a^2/2+\beta\,\E_q[V(a,S',q')\mid a]\bigr\}.
\]
Payoffs for both quality specifications lie in $[-3/2,1]$, so $(u-1)/(5/2)$ puts them in $[-1,0]$. For continuous $h$ and the displayed updates, the Bellman operator is a contraction with factor $\beta$ on bounded continuous values, and the discounted terminal value vanishes uniformly. A deviation changes both capital and the distribution of the posterior. With no future payoffs the investor would choose zero, whatever the prior.

\subsection*{The optimal investment rule}\label{n7:sec72}

Write $V=qk+C(q)$, independent of $S$ because the investor does not bear the external cost; Bellman iteration preserves this form. When informed, the investments are $0$ and $\beta$, so $C(0)=0$ and $C(1)=\beta^2/[2(1-\beta)]$. Define the value of full information $\Delta=qC(1)-C(q)$ and $N(a,q)=a^2-2\beta qa+\beta^2q$. Conditioning on the test gives
\begin{equation}\label{n7:eq22}
\Delta=\min_a\{N(a,q)/2+\beta(1-h(a))\Delta\}=\min_a\frac{N(a,q)}{2(1-\beta+\beta h(a))}.
\end{equation}
Indeed each action gives an upper bound on $\Delta$ after rearranging, and a minimizing action gives equality. Relative to an informed investor, each period before revelation costs $N(a,q)/2$ in expectation, and $\sum_{t\ge0}\beta^t(1-h(a))^t=1/(1-\beta+\beta h(a))$; so the same ratio is the discounted loss relative to an informed investor accumulated until the first revelation.

\begin{theorem}[Optimal investment before revelation]\label{n7:thm16}
Take $h(a)=\ell+\eta a^p$ with $0<p\le2$, $\ell,\eta\ge0$ and $\ell+\eta\le1$. The optimal investment $A(q)$ is unique, continuous and strictly increasing from $0$ to $\beta$ as $q$ rises from $0$ to $1$. It equals $\beta q$ for passive tests ($\eta=0$) and is strictly above $\beta q$ for $\eta>0$ and $0<q<1$.
\end{theorem}

\begin{proof}
Put $d=1-\beta+\beta\ell$ and $K=\beta\eta$. For $a>0$ the derivative of the ratio in \eqref{n7:eq22} has the sign of
\[
G=(a-\beta q)(d+Ka^p)-Kpa^{p-1}N(a,q)/2 .
\]
For $p\le1$, $G'=d+Ka^p-Kp(p-1)a^{p-2}N/2>0$ since $N\ge0$. For $1<p\le2$ multiply $G$ by $a^{1-p}$ to get
\[
da^{2-p}-d\beta qa^{1-p}+K(1-p/2)a^2+K\beta q(p-1)a-Kp\beta^2q/2 ,
\]
which is strictly increasing in $a$ for $q>0$. At $a=\beta q$ the sign is nonpositive, and strictly negative with active tests for interior $q$. At $a=\beta$, $G=\beta(1-q)[d+K(1-p/2)\beta^p]$. On $(0,\beta]$ the coefficient of $-q$ in $G$ is $\beta[d+Ka^{p-1}((1-p)a+p\beta/2)]>0$; this orders the unique roots in $q$. At the endpoints $N$ vanishes only at the informed choices. Compactness and uniqueness give continuity.
\end{proof}

For $\eta>0$, balancing powers in $G=0$ gives the following small-error response, with $d$ and $K$ as in the proof:
\[
A(q)\sim
\begin{cases}
(Kp\beta^2q/(2d))^{1/(2-p)}, &0<p<1,\\
(\beta+K\beta^2/(2d))q, &p=1,\\
\beta q,&1<p\le2 .
\end{cases}
\]
These are asymptotic equivalences as $q\downarrow0$. For $p<1$ the convergence is slow, so the display should not be read as an approximation at moderate $q$. A steep improvement of information near zero can raise the initial incentive to invest and nevertheless limit the long-run stock. The unique optimum and the clearing prices rule out equilibrium selection as the explanation for the effects below.

Distorting a productive action to buy information is the familiar active-learning motive (Grossman, Kihlstrom and Mirman, 1977, and Easley and Kiefer, 1988, are known to us only through other works); Moscarini and Smith (2001, Lemma~2) treat a decision maker who chooses a costly intensity of information and when to stop before an irreversible decision. Here productive investment itself buys the chance of revelation, and Theorem~\ref{n7:thm16} orders the optimum against the level $\beta q$ that is optimal when investment does not affect the test. In the exponential bandits of Keller, Rady and Cripps (2005), the absence of news lowers the belief that the risky project is good. Here the chance of a test is independent of quality conditional on investment, so a null test leaves the belief unchanged and the investor repeats the same action. That feature makes an exact waiting-time calculation possible.

\subsection*{Exact bounds at a finite observation date}\label{n7:sec73}

Compare the laws of actual outcomes under the same objective evaluation law. The price distance at date $T$ is the first Wasserstein distance on $[0,1]$ with cost $|\varpi-\varpi'|$. For finite paths one can use the maximum over dates of the maximum absolute discrepancy in $(a,k,S,\varpi,q)$, or a normalized weighted sum of those coordinate distances. The optimal policy induces a unique path law for each prior, so both directed excesses and the Hausdorff distance between the singleton sets of equilibrium laws coincide. With objective quality zero, correct play gives the zero path, and transport to a point costs exactly the expected distance to that point.

\begin{theorem}[The exact price bound at date $T$]\label{n7:thm17}
Under the assumptions of Theorem~\ref{n7:thm16}, put $B=A(e)$. For each candidate $a\in[0,B]$, let $\tau\ge1$ count investments through the first revealing test, with $\tau=\infty$ at zero hazard. Define $m=\min(T,\tau)$, $c_\gamma(m)=\sum_{j=0}^{m-1}\gamma^j$ and
\[
s_T(m,a)=\min\{1,\gamma^{T-m}\min(1,a\,c_\gamma(m))\},\qquad 0^0=1.
\]
For $T\ge1$ the exact maximum price displacement over priors $q\in[0,e]$ is
\begin{equation}\label{n7:eq23}
\max_{0\le a\le B}\left\{\sum_{j=1}^{T-1}h(a)(1-h(a))^{j-1}s_T(j,a)+(1-h(a))^{T-1}s_T(T,a)\right\}.
\end{equation}
The same formula evaluates any continuous finite path loss by using the appropriate path for each possible revelation date, distinguishing revelation at $T$ from survival if the last posterior is measured.
\end{theorem}

\begin{proof}
Until revelation the optimal action is constant, and after revelation of zero it is zero. Induction through the installation and decay phases gives $s_T$. If $\gamma<1$ and the stock saturates during investment, it remains saturated until investment stops, because then $a\ge1-\gamma$. For $\gamma\ge1$ saturation is absorbing. The probabilities are geometric by independent testing. Theorem~\ref{n7:thm16} realizes each $a\in[0,B]$ by exactly one prior in $[0,e]$, since $A$ is continuous and increasing with $A(0)=0$, and continuity on a compact interval gives a maximum. Full-path calculations use that same prior at every date.
\end{proof}

The expected action displacement at date $t$ is $a(1-\ell-\eta a^p)^t$. With $\eta>0$, differentiation shows that it is unimodal in $a$, with maximizer over $[0,B]$
\[
\min\left\{B,\left[\frac{1-\ell}{\eta(1+pt)}\right]^{1/p}\right\}.
\]
Under passive testing use $B$. This date-specific optimum need not maximize any other observation.

\subsection*{A finite planning horizon}\label{n7:sec74}

Now let the investor make $j$ more choices, followed by the terminal payoff $\theta k$. Starting at $\Delta_0=0$, compute
\[
\Delta_j=\min_a\{N/2+\beta(1-h(a))\Delta_{j-1}\}.
\]
For $q>0$ the derivative of the objective is $g_j(a)=a-\beta q-\beta\eta pa^{p-1}\Delta_{j-1}$. It is strictly increasing for $p\le1$ and convex for $1<p\le2$, because $a^{p-1}$ is then concave. Since $g_j(0+)<0$, it changes sign once, and its root $A_j$ is the unique minimizer. The map $\Delta\mapsto\min_a\{N/2+\beta(1-h(a))\Delta\}$ is monotone, so $0=\Delta_0\le\Delta_1\le\cdots\le\Delta$. The stationary action $A$ minimizes $N/2+\beta(1-h(a))\Delta$ and is therefore the root of the same expression with $\Delta$ in place of $\Delta_{j-1}$. Hence $g_j(\beta q)\le0\le g_j(A)$, which gives $\beta q\le A_j\le A$. As $\Delta_{j-1}$ increases, $g_j$ decreases, so $A_j$ is nondecreasing in $j$, and $\Delta_j\to\Delta$ gives $A_j\uparrow A$. At $q=0$ take zero.

The exact terminal frontier uses these actions in reverse order until revelation. With $T$ choices put $a_i=A_{T-i}(q)$ for $i=0,\ldots,T-1$. In \eqref{n7:eq23} replace the geometric weights for $j<T$ by $h(a_{j-1})\prod_{i=0}^{j-2}(1-h(a_i))$ and the last mass by $\prod_{i=0}^{T-2}(1-h(a_i))$. Compute the stock along each path using the first $j$ investments and zero thereafter, and maximize over a single $q\in[0,e]$. These are equalities for every finite horizon.

As the number of choices grows, the finite-horizon actions converge to the stationary rule, and at $\gamma=1$ the exact terminal frontier converges to the stationary supremum over priors of the expected permanent stock. To see this, note that the gap recursion increases to the stationary gap uniformly by contraction. The unique roots converge by continuity, including at zero by squeezing. At fixed $q>0$ with positive test hazard, the probability of surviving the tests of the first $T'$ choices is at most $(1-h(\beta q))^{T'}$, since $A_j\ge\beta q$ and $h$ is nondecreasing. At $\gamma=1$ this permits first truncating the test date and then passing to long planning horizons. To check the maximum, take a subsequence of maximizing priors $q_T$ converging to $q_*$. For $q_*>0$ the same tail bound is uniform nearby. For $q_*=0$, let $b_T=A(q_T)$ and $L_T=\inf_{0<a\le b_T}h(a)/a$. Exceeding the stock $z\in(0,1)$ requires surviving earlier investments totaling at least $(z-b_T)_+$. Its probability is at most $\exp[-L_T(z-b_T)_+]$, or zero if no investment occurs. As in the proof of Theorem~\ref{n7:thm19} below, this limiting upper bound on the moments cannot exceed the stationary supremum. The reverse inequality follows by fixing any positive prior before taking the limit. Without tests both horizon problems use $\beta q$.

\subsection*{Uniform stability across technologies}

Consider a family of economies of this section and call it uniformly price robust if the supremum, over its members and over observation dates $T\ge1$, of the exact maximum price displacement~\eqref{n7:eq23} of the stationary optimizer tends to zero as $e\downarrow0$.

\begin{theorem}[Uniform stability across technologies]\label{n7:thm18}
Let the power technologies of Theorem~\ref{n7:thm16} and the persistence $\gamma\ge0$ vary across the members of a family, with discount factors $0<\beta_-\le\beta\le\beta_+<1$. The family is uniformly price robust exactly when no member has $\gamma>1$ and
\begin{equation}\label{n7:eq24}
\lim_{b\downarrow0}\sup_{\text{members},\,0<a\le b}\min\left(1,\frac{a}{\max(1-\gamma,h(a))}\right)=0,
\end{equation}
where division by zero gives infinity.
\end{theorem}

\begin{proof}
For $\gamma\le1$ write $u=\max(1-\gamma,h(a))$. The stock is at most both $a/(1-\gamma)$ and $a\tau$ where these are finite. Thus $\sup_T\E S_T\le\min(1,a/u)$. At $T=\lfloor1/(2u)\rfloor+1$, survival through the first $T-1$ tests and $\gamma^{T-1}$ are each at least $1/2$, and the resulting expectation is at least $\min(1,a/u)/8$. At $u=0$ saturation is certain. Also $A(e)\ge\beta_-e$ and $A(e)\le\beta_+[e+\sqrt{e/(1-\beta_+)}]$, by comparing \eqref{n7:eq22} at $A(e)$ and at $\beta e$ and using $N\ge(a-\beta e)^2$. These inclusions of feasible action intervals prove both directions. For $\gamma>1$ a single positive investment eventually saturates the stock, even if quality is revealed to be zero immediately.
\end{proof}

\subsection*{The long-run price of waiting}\label{n7:sec75}

Let $D_T(e)$ denote the exact maximum price displacement~\eqref{n7:eq23} at date $T$. At each fixed $T$, $S_T\le A(e)c_\gamma(T)$, so $\lim_{T\to\infty}\lim_{e\downarrow0}D_T(e)=0$. The other order of limits requires a separate argument.

For $\gamma<1$ and a nondecreasing $h$ with $h(a)>0$ for all positive $a$ (every power technology of Theorem~\ref{n7:thm16} is nondecreasing), the maximum expected stock tends to zero as $T\to\infty$ at fixed $e$. Fix a small threshold $u>0$ (not the quantity $u$ of the proof of Theorem~\ref{n7:thm18}). For $a\le u$ use the bound $u/(1-\gamma)$. For $a>u$ use the probability $(1-h(u))^{\lfloor T/2\rfloor}$ of surviving the early tests as an upper bound, plus $\gamma^{\lfloor T/2\rfloor}$ for the remaining stock after an early revelation. Send $T$ to infinity before $u$ tends to zero. With no tests the maximum tends to $\min(1,A(e)/(1-\gamma))$. For $\gamma>1$ the limit is one for every $e>0$. Each member with $\gamma<1$ is robust on its own, but not uniformly: taking $\gamma_k=1-1/k$, $e_k=1/k$ and no testing gives the limiting stock $\beta$ in each economy.

\begin{theorem}[The price left after learning]\label{n7:thm19}
Let $\gamma=1$, and let $h$ be a technology of Theorem~\ref{n7:thm16} or, more generally, a continuous test probability for which the attainable actions at cap $e$ form an interval $[0,A(e)]$ with $A(e)>0$ for $e>0$ and $A(e)\to0$ as $e\downarrow0$. Let $\lambda=\liminf_{a\downarrow0}h(a)/a\in[0,\infty]$. For $i=1,2$, the limit, taking the date $T$ to infinity first and then sending the error $e$ to zero, of the worst $i$th moment of the price at date $T$ is
\begin{equation}\label{n7:eq25}
i\int_0^1 z^{i-1}\exp(-\lambda z)\,dz,
\end{equation}
with value zero at $\lambda=\infty$. Because the stock never falls when $\gamma=1$, the worst moments tend to zero uniformly over dates exactly when $h(a)/a\to\infty$ as $a\downarrow0$.
\end{theorem}

\begin{proof}
At a constant action $a$ the stock increases to $\min(1,a\tau)$, and taking the supremum over horizons commutes with taking the supremum over initial priors. For $a>0$, the probability of exceeding $z\in(0,1)$ is $(1-h(a))^{\lfloor z/a\rfloor}$. Along any sequence $a\downarrow0$ with finite limiting ratio $h(a)/a\to\lambda'$ this tends to $\exp(-\lambda'z)$ by the expansion of the logarithm. With an infinite ratio use $\E S_\infty\le a/h(a)$. Integrating the bounded tails gives the moments. The supremum over shrinking action intervals selects the largest subsequential moment, hence the smallest subsequential ratio. This proves the limit without assuming that the ratio converges. The value~\eqref{n7:eq25} is positive for every finite $\lambda$, which gives the last assertion.
\end{proof}

\begin{center}
\begin{tabular}{lll}
\toprule
Testing at $\gamma=1$ & Time-first mean & Eventual learning at $a>0$\\
\midrule
$\ell>0$, or $\eta>0$ and $p<1$ & $0$ & Yes\\
$\ell=0$, $h=\eta a$, $\eta>0$ & $(1-\exp(-\eta))/\eta$ & Yes\\
$\ell=0$, $\eta>0$, $p>1$ & $1$ & Yes\\
$h=0$ & $1$ & No\\
\bottomrule
\end{tabular}
\end{center}

The table applies Theorem~\ref{n7:thm19} to the technologies of Theorem~\ref{n7:thm16}, with $\lambda=\infty,\eta,0,0$ in its four rows. In the third row the posterior error eventually vanishes almost surely for each fixed positive prior, yet the stock built before revelation remains.

\begin{corollary}[The central example]\label{n7:cor-central}
Let $\gamma=1$ and $h(a)=a$. Then
\[
\lim_{e\downarrow0}\lim_{T\to\infty}D_T(e)=1-\exp(-1)\approx0.6321,
\qquad
\lim_{T\to\infty}\lim_{e\downarrow0}D_T(e)=0 .
\]
\end{corollary}

\begin{proof}
The first limit is~\eqref{n7:eq25} with $i=1$ and $\lambda=1$, since $D_T(e)$ is nondecreasing in $T$. The second follows from $S_T\le A(e)T$ and $A(e)\to0$.
\end{proof}

The limit on the left is the worst expected price gap after the investor has had time to learn; the limit on the right describes a small error at each fixed observation date. Theorem~\ref{n7:thm19} and Corollary~\ref{n7:cor-central} concern the expected price (and its second moment), take time to infinity before the error goes to zero, and hold for one investor who pays none of the cleanup cost, with a permanent stock and objective quality zero. Section~\ref{n8:sec8} shows how a share of the cleanup cost changes the result.

\subsection*{How long the investor waits for evidence}\label{n7:sec76}

When the stock is permanent and others pay for cleanup, each null test leads to another investment of the same size. The stock records these choices up to its cap, including the investment made just before the investor learns the truth. Figure~\ref{n7:fig2} shows the expected permanent stock as a function of the constant investment.

\begin{figure}[t]
\centering
\includegraphics[width=0.82\linewidth]{permanent_stock.pdf}
\caption{Expected permanent stock $\E\min(1,a\tau)$ for a constant investment $a$ before revelation, from $a=10^{-5}$ to $a=0.1$ on a logarithmic scale, for the test probabilities $h=a^2$, $h=a$, $h=\sqrt a$ and $h=0.25$. The stock is permanent ($\gamma=1$). For any discount factor $\beta\ge1/10$, each plotted action is optimal at some prior in the corresponding model, since Theorem~\ref{n7:thm16} makes every action in $[0,\beta]$ optimal at some prior; holding the action fixed across curves can therefore require different priors. The dashed line marks $1-\exp(-1)$. At exactly zero investment all four stocks are zero.}\label{n7:fig2}
\end{figure}

Take $a=1/100$. One hundred investments fill the stock. At any positive test probability $h$, the expected permanent stock is
\[
\E\min(1,\tau/100)=\frac{1}{100}\sum_{j=0}^{99}(1-h)^j=\frac{1-(1-h)^{100}}{100h}.
\]
At $h=a$ the expected wait is $100$ investments and the mean final stock is $0.6340$. If $h=a^2$, the expected wait rises to $10{,}000$ investments and the mean stock reaches $0.9951$. At $h=\sqrt a$ the expected wait is ten and the mean stock is about $0.1000$. In every case the test eventually reveals quality with probability one.

In the copying game of Section~\ref{sec:fixed} a small error removes equilibria. In the investment model, both the optimal action and the market price are unique at every state. What persists is the stock installed while the investor was waiting: learning removes the reason for new investment but leaves earlier investments in place. Fajgelbaum, Schaal and Taschereau-Dumouchel (2017, Propositions~1--3) describe another kind of persistence: under their assumptions the equilibrium is unique, under further conditions the economy has uncertainty traps, persistent regimes of high uncertainty and low investment, and an information externality makes the equilibrium constrained inefficient, with the constrained efficient allocation implementable by positive investment subsidies. There the persistence runs through beliefs; here the belief is corrected and the persistence is in the physical stock.

The next experiment compares active and passive tests at the same objective prior and the same cap on the initial error. Section~\ref{n8:sec8} then changes who pays for the stock while keeping the test technology fixed.

\subsection*{Testing when both states are possible}\label{n7:sec77}

Hold the objective prior and the initial error fixed. Use $\theta\in\{-1,+1\}$, $P(\theta=+1)=1/2$, $|q-1/2|\le e<1/2$, $\beta=1/2$, $\gamma=1$ and the same payoff $\theta k-a^2/2$. The informed actions are zero and $1/2$. We compare two experiments that differ only in the test probability. All realized laws use the same true fair state. At common histories before revelation the total variation gap for a given action is at most $h(a)e$.

First take the active test $h(a)=a^2$. In \eqref{n7:eq22} replace $N$ by $a^2-2\beta(2q-1)a+\beta^2q$. The derivative of the ratio has the sign of
\[
(4-q)a-2(2q-1)(1-a^2).
\]
At $q\le1/2$ zero is uniquely optimal. Above $1/2$ the unique positive optimum $A$ solves
\[
q=\frac{4A+2(1-A^2)}{A+4(1-A^2)},\qquad A\sim(8/7)(q-1/2)\quad\text{as }q\downarrow1/2.
\]
The correct policy never tests. Under a positive shift the investor tests with probability $A^2$ until revelation. After it, the good state leads to saturation and the bad state freezes the stock. For $i=1,2$ the limiting $i$th moment of the price is
\[
\tfrac12+\tfrac12\E[\min(1,A\tau)^i]\longrightarrow1\quad\text{as }q\downarrow1/2.
\]
The probability of revelation within $\lceil1/A\rceil$ choices is at most $A^2\lceil1/A\rceil$. Thus taking time to infinity first gives a supremum of one at every positive cap, and no single prior attains it. At a fixed $T$ the expected gap is at most $TA+TA^2$, by separating early tests. For the exact finite formula in \eqref{n7:eq23}, average $\min(1,Aj)$ and $\min(1,Aj+(T-j)/2)$ for each first-test date $j<T$, use $\min(1,AT)$ at $T$, and optimize over $q$ in the same interval. Monotonicity in time justifies the long-horizon supremum.

Now take the passive test $h=1/2$. Couple on the true state and the same revelation date $\tau$. Before revelation the action gap is $\delta=(q-1/2)_+$, and afterwards the actions agree. The ordered coupling gives the mean difference exactly as the one-dimensional Wasserstein distance, at most $\E\min(1,\delta\tau)\le2e$ at every date. Eventually both saturate in the high state. In the low state the gap is $\min(1,\delta\tau)$. Thus the long-run mean gap is at most $e$, and the difference of second moments is at most $3e^2$ since $\E\tau^2=6$.

A belief that testing would disprove can also survive. Return to objective quality zero and take $h(a)=\eta(a-a_0)_+$ with $0<a_0<1$ and $0<\eta\le1$. For $0<q<\min\{a_0/(2\beta),(1-\beta)a_0^2/(4\beta^2)\}$ the gap at $\beta q$ is below $a_0^2/8$, and every $a\ge a_0$ costs at least that much by \eqref{n7:eq22}. Thus the unique optimum $\beta q$ never tests. Beliefs remain wrong while all observed predictions are correct. This is incomplete learning in the present model, and the self-confirming behavior of Fudenberg and Levine (1993). The assumption that the return is not observed is essential.

\subsection*{Welfare and the decision to prevent damage}\label{n7:sec78}

As in Section~\ref{sec:regret}, compare the policy chosen under correct private beliefs with the best policy after beliefs change. Let an irreversible public filter, chosen at date zero, prevent the external stock from accumulating at real flow cost $c/2$, $0<c<1$. It leaves private capital, tests and incentives unchanged. When the filter is off, the social loss in the case of zero quality is $(a_t^2+S_t^2)/2$; when it is on, replace $S_t^2$ by $c$. Remediation payments cancel against receipts. Both comparisons use the same physical process conditional on choices and the same objective law of quality. In the example with two possible qualities, the noncash return, if counted, is the same for the two filter policies at each given private prior and cancels from regret.

For nonnegative calendar weights $\omega_t$ summing to one, set $Z(a)=\sum_{t\ge0}\omega_t\E_PS_t^2$ without the filter, using~\eqref{n7:eq23} with the squared stock. At objective quality zero the correct policy leaves the filter off. At error cap $e$ the sharp welfare loss from continuing without filtration and the sharp regret from retaining this policy are, respectively,
\begin{equation}\label{n7:eq26}
\max_{0\le a\le A(e)}\tfrac12\Bigl[Z(a)+a^2\sum_{t\ge0}\omega_t(1-h(a))^t\Bigr],\qquad
\tfrac12\Bigl[\max_{0\le a\le A(e)}Z(a)-c\Bigr]_+ .
\end{equation}
The first is relative to the correct equilibrium. The second subtracts the loss of the best policy under the changed behavior. Uniform summability and continuity give maxima, each achieved by the corresponding initial prior. For fixed summable weights both vanish as $e\downarrow0$, by truncating the series; this includes any fixed geometric discount factor below one.

With positive testing at positive investment, the ongoing private cost disappears. At $\gamma=1$ the limiting second moment, taking time to infinity first, is $2[1-(1+\lambda)\exp(-\lambda)]/\lambda^2$ for $0<\lambda<\infty$, by~\eqref{n7:eq25}. Its limits are one and zero at $\lambda=0$ and $\lambda=\infty$. The uniform disappearance of the private cost follows by separating $a\le u$ from $a>u$ and then sending $u$ to zero.

In the experiment with a prior of full support, let $z_R=\E_P[(S_\infty^R)^2]$ under private belief $R$ without the filter. If the correct choice is off, regret is $(z_Q-c)_+/2$; if it is on, regret is $(c-z_Q)_+/2$. Take off at a tie. Under active testing $z_P=0$, and the supremum of regret is $(1-c)/2$ for every positive cap. Under passive testing $z_P=1/2$ and $z_Q\in[1/2,1/2+3e^2]$; for $c<1/2$ regret is zero, and otherwise it is at most $3e^2/2$. Here policy regret is evaluated in the long-run flow criterion, which differs from a fixed discounted sum.

A bound on the decision maker's own discounted cost can hold even when a separate group pays for a persistent externality. Kara and Y\"uksel (2019, Theorem~3.2) bound the loss in a controller's own discounted cost from designing its policy under an incorrect prior, in partially observed stochastic control. Simchowitz et al.\ (2021, Proposition~3.4 and Theorem~3.2(a)) bound, for their $n$-Monte Carlo algorithms, the total variation between the trajectory laws under a correct and a misspecified prior by $2n$ times the horizon times the prior error, and the resulting gap in expected reward by a bound proportional to $n$ times the squared horizon times the prior error. Such bounds concern the decision maker's own cost or trajectory. The same economic distinction separates the private menu calculation of Section~\ref{n5:sec56} from the public cost measured here.

\subsection*{Which prior causes the most damage}\label{n7:sec79}

Suppose $\gamma=1$ and $h(a)=\eta a$ with $0<\eta\le1$. Write $n=\lfloor1/a\rfloor$ for $a>0$. Summing the geometric tail gives the permanent mean price
\[
M(a)=\frac1\eta-\left(\frac{1-\eta}{\eta}+na\right)(1-\eta a)^n .
\]
Its derivative on each open interval between reciprocals of integers is $n\eta(1-\eta a)^{n-1}[(n+1)a-1]\ge0$, and the formulas agree at the positive interval boundaries. For $T\le n$ the mean at date $T$ is $[1-(1-\eta a)^T]/\eta$, also increasing in $a$, and for $T>n$ it equals $M(a)$. Thus the largest permissible prior maximizes the mean price at every horizon. The second moment behaves differently.

\begin{theorem}[The maximum second moment]\label{n7:thm20}
Let $\gamma=1$ and $h(a)=a$, and put $B=A(e)>0$. Over priors $q\in[0,e]$, the largest permanent mean squared price is
\[
\max\left\{f(B),f\!\left(1/(\lfloor1/B\rfloor+1)\right)\right\},\qquad
f(a)=2-a-[1+(2n-1)a+n^2a^2](1-a)^n,
\]
with $n=\lfloor1/a\rfloor$ at each argument. At $e=0$ it is zero.
\end{theorem}

\begin{proof}
Integrating the tail probabilities of $\min(1,a\tau)$ against $2z\,dz$ gives
\[
f(a)=\sum_{j=0}^{n-1}(2j+1)a^2(1-a)^j+(1-n^2a^2)(1-a)^n .
\]
Sum and differentiate twice inside one interval. The second derivative is
\[
n(n-1)(1-a)^{n-1}+n^2(n+2)a(1-a)^{n-2}[2-(n+1)a]\ge0.
\]
Hence only the cap and the reciprocal endpoints can maximize. At $t=1/n\le1/2$ put $u=-\log(1-t)$ and $v=u/t$. The endpoint value is $2-t-(4-t)\exp(-v)$. Now $v'=(\exp(u)-1-u)/t^2\ge v^2/2$ and $1\le v\le\log4$. The derivative of the endpoint value in $t$ is at least $-1+\exp(-v)(1+7v^2/4)>0$. Indeed $1+7v^2/4-\exp(v)$ is positive at one and increasing on this interval, since $\exp(v)/v\le4/\log4<7/2$. So the largest available reciprocal suffices.
\end{proof}

\textbf{A smaller error causes more damage:} For $\beta=1/2$ and $e=1/4$ the largest action is $(\sqrt{21}-4)/4$, and its squared-price expectation is below $0.54545$. The smaller prior $12/49$ gives $a=1/7$ and $f=3147787/5764801>0.54603$. With $c=1/20$ the exact maximum long-run policy regret is $(3147787/5764801-1/20)/2\approx0.248018$. A search restricted to the end point of the error budget would miss it.
\section{Sharing future costs}\label{n8:sec8}

\subsection*{When the investor pays for remediation}\label{n8:sec81}

Preventing damage with a filter leaves private incentives unchanged; charging the investor changes them. Return to the model of Section~\ref{n7:sec7} with $\theta\in\{0,1\}$, objective quality zero, a permanent stock ($\gamma=1$) and a known test technology $h$. Let the investor now pay a fixed share $\mu\in[0,1]$ of the real remediation cost $S^2/2$ at each date. The total resource cost at a given stock stays the same. The investor anticipates future clearing prices and remediation bills. Write $V=qk+C_\mu(S,q)$ and keep the payoff scale fixed. With $S'=\min(1,S+a)$ and $I(S)=qC_\mu(S,1)+(1-q)C_\mu(S,0)$, the Bellman equation becomes
\[
C_\mu(S,q)=-\frac{\mu S^2}{2}+\max_{0\le a\le1}\Bigl\{-\frac{a^2}{2}+\beta qa+\beta\bigl[h(a)I(S')+(1-h(a))C_\mu(S',q)\bigr]\Bigr\}.
\]
As in Section~\ref{n7:sec7}, the price displacement at date $T$ is the expected stock $\E_PS_T$ on the actual paths from $S=0$. Call a family of shares uniformly price robust if the supremum, over the shares of the family, the dates $T$ and the priors $q\le e$, of the price displacement tends to zero as $e\downarrow0$.

\begin{theorem}[A positive cost share]\label{n8:thm21}
Fix $\beta\in(0,1)$.
\begin{enumerate}
\item[(a)] Let $h(a)=\eta a^p$ with $0\le\eta\le1$ and $1\le p\le2$. A nonempty family of shares is uniformly price robust exactly when $\inf\mu>0$.
\item[(b)] More generally, let $h$ be continuous with $0\le h(a)-h(0)\le La$ for all $a$, and put $B=\beta[1+L\beta^2/(2(1-\beta))]$. For any fixed $\mu>0$ and every cap $e\le\min\{1/(4B),\beta\mu/(2B)\}$, every optimal policy satisfies, on the actual paths from $S=0$ and for every prior $q\le e$,
\[
\sup_tS_t\le Be/(\beta\mu).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Part (b). The Bellman operator is a contraction, so the value is unique, and iteration preserves that $C_\mu(\cdot,q)$ is nonincreasing in $S$. Comparing the same action at two stocks, for $S'\ge S$ the next stocks are ordered in the same way, so
\[
C_\mu(S',q)-C_\mu(S,q)\le-\mu(S'^2-S^2)/2 ,
\]
and the same holds for $I$, a mixture of $C_\mu(\cdot,1)$ and $C_\mu(\cdot,0)$. Write $\mathrm{Adv}(S)=I(S)-C_\mu(S,q)$ for the advantage of perfect information. It is nonnegative, because the value is a supremum of functions linear in the belief. It is at most $q\beta^2/[2(1-\beta)]$: never investing gives the low-state value $C_\mu(S,0)\le C_\mu(S,q)$, and even a fully informed high type gains at most $\beta^2/2$ per date from productive investment above that value, since a rising stock cannot save remediation costs; so $\mathrm{Adv}(S)\le q[C_\mu(S,1)-C_\mu(S,0)]\le q\beta^2/[2(1-\beta)]$.

Compare an optimal action $a$ with zero at a state $(S,q)$, with $S'=\min(1,S+a)$. The Bellman objective of $a$ minus that of $0$ equals
\[
-\frac{a^2}{2}+\beta qa+\beta\,(h(a)-h(0))\,\mathrm{Adv}(S')+\beta h(0)\,[I(S')-I(S)]+\beta(1-h(0))\,[C_\mu(S',q)-C_\mu(S,q)] .
\]
Both brackets are at most $-\mu(S'^2-S^2)/2$, and $0\le h(a)-h(0)\le La$. Optimality of $a$ therefore gives
\[
0\le-a^2/2+Bqa-\beta\mu(S'^2-S^2)/2 .
\]

On actual paths the posterior is the initial prior $q\le e$ before revelation and zero after it. Since $S'\ge S$, the last inequality gives $a\le2Bq\le2Be$. Suppose $S\le Be/(\beta\mu)$. The cap gives $2Be\le1/2$ and $Be/(\beta\mu)\le1/2$, so $S+a\le1$ and there is no clipping. For $a>0$, division by $a$ gives $\beta\mu S+(1+\beta\mu)a/2\le Bq$, hence $\beta\mu S'\le Bq\le Be$, since $\beta\mu\le1$. For $a=0$ the old stock persists. Induction from $S_0=0$ proves the bound, including after revelation, where $q=0$ forces $a=0$. The benchmark price is zero, and all optimal selections obey the estimate.

Part (a). For $h(a)=\eta a^p$ with $p\ge1$, $0\le h(a)-h(0)\le\eta a$, so part (b) applies with $L=\eta$ and a constant $B$ that does not depend on $\mu$. If $\inf\mu>0$, every share of the family gives $\sup_tS_t\le Be/(\beta\inf\mu)$ for all small $e$, which proves uniform price robustness. Suppose now $\inf\mu=0$. As $\mu\downarrow0$ the values satisfy $|C_\mu-C_0|\le\mu/[2(1-\beta)]$ uniformly, because the remediation bill is at most $\mu/2$ per date. At zero share the objective at $(S,q)$ does not depend on $S$, and it has the unique maximizer $A(q)$ of Theorem~\ref{n7:thm16}. The objectives converge uniformly, so by compactness all optimal actions converge uniformly to that rule. Couple the tests by the same uniform draws. Since draws exactly on a threshold have probability zero, the expected stock at any fixed date converges to its value at zero share. At zero share Theorem~\ref{n7:thm19} applies with $\lambda=\eta$ for $p=1$ and $\lambda=0$ for $p>1$ or $\eta=0$, so the time-first limit~\eqref{n7:eq25} of the worst expected stock is a positive number $L_0$, and for every cap $e>0$ the supremum over dates and priors $q\le e$ is at least $L_0$. For each positive cap choose a date and a prior that give at least $L_0/2$ at zero share. Arbitrarily small shares of the family keep a positive fraction of this gap at that date and prior, so uniform price robustness fails. The argument includes the case in which zero belongs to the family.
\end{proof}

Part (b) is a statement about one investor who pays the share $\mu$ of every future cleanup bill, for errors below the stated cap. Its constant $B$ is not the largest action $A(e)$, which Section~\ref{n7:sec7} also writes $B$.

\subsection*{The exact path without testing}\label{n8:sec82}

\begin{proposition}[Exact path without a test]\label{n8:prop-path}
In Theorem~\ref{n8:thm21}(b) take $h=0$, $\mu>0$ and $e\le\min\{1/(4\beta),\mu/2\}$, which is its cap with $B=\beta$. Let
\[
S_*=\frac{(1-\beta)q}{\mu},\qquad(1-r)(1-\beta r)=\beta\mu r,\qquad0<r<1 .
\]
For every prior $q\le e$ the optimal path is unique and equals
\[
S_t=S_*(1-r^t),\qquad a_t=S_*(1-r)r^t.
\]
Hence the exact worst price displacement at date $T$ is $(1-\beta)e(1-r^T)/\mu$, and the exact permanent displacement is $(1-\beta)e/\mu$.
\end{proposition}

\begin{proof}
The belief remains $q$, and the investor solves a deterministic, discounted saving problem with a real future liability. The root $r$ exists and is unique, since on $[0,1]$ the left side decreases from one to zero and the right side increases from zero. By Theorem~\ref{n8:thm21}(b) every optimal path satisfies $S_t\le e/\mu\le1/2$, so there is no clipping. On unclipped paths, with $S_{t+1}=S_t+a_t$ and $S_0=0$, the objective is, up to a constant,
\[
\sum_{t\ge0}\beta^t\left[\beta qa_t-\frac{a_t^2}{2}-\frac{\mu S_t^2}{2}\right].
\]
The displayed candidate is feasible. Its discounted first-order conditions, after division by $\beta^t$, are
\[
\beta q-a_t-\beta\mu\sum_{j\ge0}\beta^jS_{t+1+j}=0 .
\]
Since $\beta\mu S_*/(1-\beta)=\beta q$, substitution gives precisely the equation for $r$. For any other unclipped feasible path the linear difference terms cancel by these conditions; the double sum converges absolutely since $\sum_t(t+1)\beta^t<\infty$. The payoff shortfall of the alternative is therefore exactly $\sum_{t\ge0}\beta^t[(\tilde a_t-a_t)^2+\mu(\tilde S_t-S_t)^2]/2$. Hence the candidate dominates every other path and is the unique optimum. At $q=0$ the zero path gives the same conclusion directly. The stock at each date is increasing in $q$, so the worst displacement over $q\le e$ is attained at $q=e$.
\end{proof}

The linear order in Theorem~\ref{n8:thm21} therefore cannot be reduced in a class that contains this case. The smallness condition on $e$ matters. For large errors the formula need not hold: at $\beta=1/2$, $\mu=2/3$ and $q=0.9$ the formula gives a permanent stock of $0.675$, while a numerical dynamic program on a grid finds an optimal path that fills the stock to its cap, because investment beyond the cap adds no remediation cost.

With zero share and no testing, every positive prior eventually leads to price one. With a fixed positive share and the same wrong prior, investment decays as the future bill builds, and for errors within the cap of Proposition~\ref{n8:prop-path} the price displacement is proportional to the error even though nobody learns. With active tests the estimate of Theorem~\ref{n8:thm21} holds for every optimal policy. The exact waiting-time formula of Theorem~\ref{n7:thm17} generally ceases to apply, because the optimal action can now change with $S$ even after a null test. The estimate is a statement about actual outcomes from the specified initial state. It does not bound policies at histories that cannot be reached from that state, and it does not claim the same coefficient for the external and the internal cost specifications.

\subsection*{The price response with active learning}\label{n8:sec83}

Fix $\mu>0$, $\gamma=1$ and objective quality zero. Let $h$ be continuous with $h(0)=0$ and $\lambda=\lim_{a\downarrow0}h(a)/a<\infty$. Define $D(S)=C_\mu(S,1)-C_\mu(S,0)$, the gain from a productive project over a worthless one when quality is known.

\begin{theorem}[The small-error coefficient]\label{n8:thm22}
As $q\downarrow0$, for every optimal policy and uniformly over the selections among optimal policies,
\[
\E_PS_\infty=q\,\frac{1-\beta}{\mu}\,[1+\lambda D(0)]+o(q).
\]
The same coefficient multiplies $e$ in the sharp supremum of the price displacement over all priors $q\le e$ and all dates. The objective probability of ever observing a revealing test is $\lambda q(1-\beta)[1+\lambda D(0)]/\mu+o(q)$.
\end{theorem}

\begin{proof}
Follow the history of repeated null tests. The constant $L=\sup_{0<a\le1}h(a)/a$ is finite, by continuity and the finite limit at zero, and $0\le h(a)-h(0)\le La$. By Theorem~\ref{n8:thm21}(b), for small $q$ all stocks on this history are at most $Rq$ with $R=B/(\beta\mu)$. For small $q$ every finite prefix of this history has positive probability, since $h(a)\le La<1$ at the small actions involved, and there is no clipping. Write
\[
W(S)=C_\mu(S,q)-C_\mu(S,0)\ge0,\qquad
C_\mu(S,0)=-\frac{\mu S^2}{2(1-\beta)},\qquad m=\frac{\beta\mu}{1-\beta}.
\]
The lower bound uses the option never to invest. Subtracting the value at zero quality gives a maximand consisting of $\beta(1-h(a))W(S+a)$ and the following stage term for $a>0$:
\begin{equation}\label{n8:eq27}
a\bigl\{\beta q[1+h(a)D(S+a)/a]-mS\bigr\}-(1+m)a^2/2 .
\end{equation}
This term is zero at $a=0$. Put $c=1+\lambda D(0)$,
\[
\varepsilon=\sup_{0<a\le x\le2Rq}|h(a)D(x)/a-\lambda D(0)|,
\]
which tends to zero as $q\downarrow0$, and $\bar S=\beta q(c+\varepsilon)/m$. For small $q$, $\bar S<Rq$, because $(1-\beta)(1+\lambda D(0))<1+L\beta^2/(2(1-\beta))$.

At a reached stock $S\ge\bar S$, the optimal actions at the later reached stocks have strictly negative stage terms whenever they are positive: every reached stock lies in $[\bar S,Rq]$, so the bracket in~\eqref{n8:eq27} is at most $\beta q(c+\varepsilon)-m\bar S=0$, and the stage term is at most $-(1+m)a^2/2$. Iterating the Bellman equality along nulls, the bounded remainder vanishes by discounting. Thus $W(S)=0$, and no positive action follows. Suppose instead that $S<\bar S$ and that an optimal choice $a>b=\bar S-S$ crosses $\bar S$. Its continuation is zero, while the alternative $b$ has a nonnegative continuation. For $U(x)=mbx-(1+m)x^2/2$, optimality implies
\[
b(a-b)+(1+m)(a-b)^2/2=U(b)-U(a)\le2\beta q\varepsilon b .
\]
Hence the limit $s$ of the stock along nulls is at most $\bar S+2\beta q\varepsilon$. Since the actions tend to zero, continuity of the Bellman objective makes zero optimal at $s$, and therefore $W(s)=0$. A small positive deviation in~\eqref{n8:eq27} gives $ms\ge\beta q[1+\lambda D(s)]$. These bounds yield $s=\beta qc/m+o(q)$.

The hazards along nulls sum to $\lambda s+o(q)$, since the actions sum to $s$. The probability of at least one revelation differs from this sum by at most half its square, by the product formula. Revelation freezes the stock, which changes its mean by at most $s$ times that probability. All bounds are independent of the choice among optimal policies. Monotonicity in time and the feasible choice $q=e$ give the asserted supremum.
\end{proof}

Theorem~\ref{n8:thm22} gives the leading term as the error tends to zero, at fixed primitives; it is not a bound at a given error.

\subsection*{Calculating and bounding the price response}\label{n8:sec84}

The coefficient in Theorem~\ref{n8:thm22} depends on an informed decision problem with no unknown beliefs. For $\beta=1/2$, $\mu=2/3$ and $h(a)=a$, the slope $3/4$ without a test rises to
\[
\frac34(1+D(0))\in\left[\frac{6917501}{8388608},\frac{13847293}{16777216}\right]\subset(0.82463,0.82537).
\]
The test gives an extra reason to invest. Even so, the probability of ever receiving a revealing test tends to zero with the initial error. In this example the informed investor fills the stock to its cap, so $D(0)$ exceeds the value $3/32$ of the same problem without the cap.

For a certificate let $n=1024$. Start with $V_0(S)=-\mu S^2/[2(1-\beta)]$ and compute $20$ steps on the grid $\{0,1/n,\ldots,1\}$,
\[
V_{j+1}(S)=-\mu S^2/2+\max_{a\ \mathrm{on\ the\ grid}}\{\beta a-a^2/2+\beta V_j(\min(1,S+a))\}.
\]
This is the value of a feasible informed policy followed by zero investment. No action above $1/2$ can improve the result, since the continuation decreases in the stock. Rounding the first $20$ actions of an informed optimum down to the grid weakly lowers all costs and loses at most $\beta/[n(1-\beta)]$ in discounted output. Continuing with zero sacrifices at most $\beta^{20}\beta^2/[2(1-\beta)]$ more. Thus $D(0)$ lies between $V_{20}(0)=626045/6291456$ and this value plus those two errors. The calculation uses integer numerators with the common denominator $6n^22^j$ at step $j$.

For any continuous test probability and $\mu>0$, a weaker uniform guarantee holds without a slope bound. Let $D_{\max}=\beta^2/[2(1-\beta)]$.

\begin{proposition}[A bound for any continuous test probability]\label{n8:prop-sqrt}
Let $\gamma=1$, objective quality zero, $\mu>0$ and let $h$ be any continuous test probability. For every prior $q$ and every optimal policy,
\[
\sup_T\E_PS_T^2\le\frac{2q(2+D_{\max})}{\mu},\qquad\sup_T\E_PS_T\le\sqrt{\frac{2q(2+D_{\max})}{\mu}} .
\]
\end{proposition}

\begin{proof}
The decomposition of the Bellman objective in the proof of Theorem~\ref{n8:thm21} holds for any $h$. Drop the action cost and use $(h(a)-h(0))_+\le h(a)$, $\mathrm{Adv}\ge0$ and $\mathrm{Adv}\le qD_{\max}$. Optimality of $a$ against zero then gives
\[
\mu(S'^2-S^2)/2\le qa+qD_{\max}h(a).
\]
Sum until the first test, saturation or date $T$, including the action that causes stopping. Total investment is at most two, even allowing the last action to overshoot. The expected sum of the hazards $h(a_t)$ over these dates is the probability of a test by the stopping date, at most one, because each action is fixed before that date's draw. After a test or saturation the stock stays fixed under the true law. Telescoping from $S_0=0$ and taking expectations gives the first bound, and Jensen's inequality the second.
\end{proof}

This bound applies even to tests with a very large return to a first small investment. It is an upper guarantee. The next result identifies a class that attains this order with a fixed test technology.

\subsection*{When small investments buy more information}\label{n8:sec85}

\begin{theorem}[The limiting distribution]\label{n8:thm23}
Fix $0<p<1$, $h(a)=\eta a^p$ with $0<\eta\le1$, $\gamma=1$ and $\mu>0$, and keep objective quality zero. Write $v=p(1-\beta)D(0)/\mu$. Then, as $q\downarrow0$, for every $x>0$,
\[
\Pr_P(S_\infty\ge x\sqrt q)\longrightarrow\exp[-x^2/(2v)],\qquad
\frac{\E_PS_\infty}{\sqrt q}\to\sqrt{\pi v/2},\qquad
\frac{\E_PS_\infty^2}{q}\to2v .
\]
These limits are uniform over optimal selections for the fixed primitives. Thus even for a fixed technology the square-root order of Proposition~\ref{n8:prop-sqrt} can be necessary.
\end{theorem}

These are limits as the error tends to zero at fixed primitives, for one investor with a positive cost share. One of the error terms of the proof, $u(q)/\sqrt q$ below, is bounded by a multiple of $q^{p/(2(2-p))}$, which tends to zero slowly when $p$ is small; for small $p$ the limiting constants describe only very small errors. The constants hold for a fixed $\eta>0$ and need not describe a joint limit as $\eta$ tends to zero.

\begin{proof}
\emph{Part 1: the best investment at a small stock.} Here $D(0)>0$, since one small investment in the known good state gives a linear productive benefit and only quadratic costs. Set $I(S)=C_\mu(S,0)+qD(S)$, as in Section~\ref{n8:sec81}. The deviation to zero gives, at every stock and before revelation,
\[
a^2/2\le\beta q[a+D_{\max}h(a)].
\]
Let $u(q)$ be the largest optimal action. Since $a\le a^p$ for $a\le1$, the same inequality gives $u(q)^{2-p}\le2\beta q(1+D_{\max}\eta)$, so $u(q)=O(q^{1/(2-p)})=o(\sqrt q)$. Dropping the incremental stock cost from the recursion for $W$ of the proof of Theorem~\ref{n8:thm22} gives
\[
(1-\beta)\sup_SW(S)\le\beta q[u(q)+D_{\max}h(u(q))]=o(q).
\]
It follows that $I(S)-C_\mu(S,q)=q[D(0)+o(1)]$ uniformly for $S=O(\sqrt q)$.

For either $F=I$ or $F=C_\mu(\cdot,q)$, for $S=O(\sqrt q)$ and any feasible $0<|\delta|=o(\sqrt q)$,
\begin{equation}\label{n8:eq28}
\frac{F(S+\delta)-F(S)}{\delta}=-\frac{\mu S}{1-\beta}+o(\sqrt q).
\end{equation}
To see this, imitate an optimal plan from one initial stock at the other, keeping its original stock as an internal record. Actions and tests are identical, so only remediation costs change. Use both directions of imitation to bound the value difference. On the low-quality histories the stock at date $t$ has risen by at most $tu(q)$ before learning, and investment ceases after learning. Without clipping, the date-$t$ quotient of the cost difference is $\mu S+O(tu(q)+|\delta|)$. If either stock clips, then $tu(q)+|\delta|\ge1-S$, and the same estimate follows from the unit bound on marginal costs. The high-quality histories have subjective probability $q$ and bounded quotients. Discount and sum. For $I$ the low state simply never invests, and the same proof applies.

No optimum at these small stocks is zero. A small deviation gains a positive multiple of $a^p$ from information at fixed $q>0$, while all other changes are $O(a)$ by the same comparison of plans. The next step uses~\eqref{n8:eq28} without differentiating an optimal policy.

\emph{Part 2: optimality determines the cumulative test probability.} Write $S=x\sqrt q$ with $x$ bounded. Compare the optimal $a>0$ with $ta$ for a fixed $t>0$: first change the test probability at $S+a$, then change the next stock by $(t-1)a$. Divide the change in the Bellman objective by $\beta a\sqrt q$. By~\eqref{n8:eq28} and $a\le u(q)$,
\[
0\ge(t^p-1)\frac{\sqrt q\,h(a)}{a}[D(0)+o(1)]-(t-1)\frac{\mu x}{1-\beta}+o(1).
\]
For $t>1$ this gives an upper bound, and for $t<1$ a lower bound. The bound with $t=2$ keeps the left side bounded, and as $t$ approaches one from either side the two bounding coefficients converge to the same number. Hence
\begin{equation}\label{n8:eq29}
\frac{\sqrt q\,h(a)}{a}=x/v+o(1)
\end{equation}
uniformly for bounded $x$.

Follow a path of null tests until it reaches $x\sqrt q$. For each sufficiently small $q$ it does so in finite time: otherwise the nondecreasing stocks converge to a limit at most the threshold, the actions tend to zero, and compactness makes zero optimal there, a contradiction. On this path write $x_j=S_j/\sqrt q$. Each increment $x_{j+1}-x_j=a_j/\sqrt q$ tends to zero uniformly. Reaching the threshold requires surviving every test strictly before the crossing investment. By~\eqref{n8:eq29} the sum of those hazards tends to
\[
\int_0^xy/v\,dy=x^2/(2v).
\]
Omitting the crossing term has a vanishing effect. Each hazard tends to zero uniformly, so the logarithm of the survival product tends to minus this integral. This proves the limit of the tail.

\emph{Moments.} On reaching the threshold the scaled stock is at most $x+u(q)/\sqrt q$. Starting the summation of the proof of Proposition~\ref{n8:prop-sqrt} there bounds the conditional terminal second moment in scaled units by
\[
(x+u(q)/\sqrt q)^2+2(2+D_{\max})/\mu .
\]
This also covers a revealing test on the crossing date. Multiply by the probability of reaching the threshold. Its limiting exponential tail makes the resulting contribution vanish as $x\to\infty$, so the truncated first and second moments converge to the full ones. Integrating the limiting tail proves the two constants. The uniform bound over selections also gives the sharp leading terms over $q\le e$ and over dates, by taking $q=e$ and then long horizons.
\end{proof}

\label{n8:sec86}\textbf{Interpretation:} More informative small investments encourage experimentation. With a positive cost share the mean permanent price gap still vanishes as the error tends to zero, but its order changes from $e$ (Theorem~\ref{n8:thm22}, test probability $a$) to $\sqrt e$ (Theorem~\ref{n8:thm23}, test probability $\sqrt a$).
\section{Relation to earlier work}\label{sec:earlier}

\subsection*{Equilibria that persist}

Carbonell-Nicolau (2010, Lemma~4 and Theorem~2) shows that the equilibrium correspondence is upper hemicontinuous and that equilibria are generically essential in a class with compact strategies, quasiconcavity and payoff security conditions. The compactness argument and the persistence interpretation of Section~\ref{sec:fixed} belong to that tradition. Generic persistence gives no common error rate for our family.

Kajii and Morris (1997, Proposition~5.3) show that suitable $p$-dominant equilibria survive small incomplete-information elaborations. Oyama and Tercieux (2010, Theorems~3.1 and~4.2) connect robustness to dominance solvability and robust sets to a posteriori equilibria with non-common priors, under their condition that the strict and the weak rationalizable sets coincide. These perturbations change higher-order information and ask for nearby play in an elaboration. Here the signal structure within a comparison is fixed and the conditional budget applies even at rare types. The per-type notion of closeness has a qualitative antecedent: Kajii and Morris (1998) show that two priors are strategically close, in the sense that equilibria of one have approximate equilibria of the other with approximately the same payoffs, if and only if they assign similar ex ante probabilities to all events and, with high ex ante probability, it is approximate common knowledge (common $p$-belief in the sense of Monderer and Samet, 1989) that they assign similar conditional probabilities to all events. Our cap imposes closeness of conditional probabilities at every type; Section~\ref{sec:model} explains why an ex ante average is not enough. Chen, Di Tillio, Faingold and Xiong (2017) characterize the strategic impact of misspecified beliefs, and Weinstein and Yildiz (2007) show that, with rich enough payoff and belief structures, the only predictions robust to small misspecifications of interim beliefs are those that hold for all rationalizable strategies. What we add is a quantitative, attained frontier for whole equilibrium sets in the target class.

Carlsson and van Damme (1993) obtain selection of the risk-dominant equilibrium by iterated dominance in two-by-two global games as private noise vanishes. The information structure changes there. Theorem~\ref{thm:exact} addresses matching under potential multiplicity.

\subsection*{Perturbation and feedback bounds}

Perov's vector contraction estimate, as stated in Rus and \c{S}erban (2014, Theorem~1.2(iv)), bounds the distance to a fixed point by $(I-S)^{-1}$ times a residual when $S^k\to0$. Dashkovskiy, R\"uffer and Wirth (2007) give a nonlinear small-gain theorem for networks of more than two input-to-state stable systems, with a small-gain condition on a nonlinear gain matrix; for a single $H$, our condition that no nonzero $v$ satisfies $v\le H(v)$ is of this type. Mironchenko, Kawan and Gl\"uck (2021, Proposition~7.1 and Remark~7.2) show that a uniform gap from the positive cone is equivalent to monotone bounded invertibility; on $\ell^\infty$ with the maximum norm their uniform small-gain condition is $M(a)>0$ applied to the disjoint union of the family, so the sufficiency half of Theorem~\ref{thm:uniform} follows from their Proposition~7.1. Our converse starts from small \emph{least} forced roots and recovers a uniform gap for every vector, even across changing dimensions; the economic lower construction of Section~\ref{sec:proof} is essential to it.

Parise and Ozdaglar (2019, Theorem~4) bound the movement of every equilibrium of a perturbed network game by a parameter Lipschitz constant divided by a uniform block P constant at the baseline, under their Assumption~3. Their framework allows broader constraints. Our claim is an attained conditional-TV frontier and a two-way test in the specific target class, including critical nonlinear cases.

\subsection*{Strong feedback and correlated errors}

Muth (1961, Section~3, equations (3.18)--(3.19)) already considers cross-firm forecast correlation and altered innovation weights in a lagged market. Lucas (1972) obtains a Phillips-curve relation between prices and real output in an equilibrium model with rational expectations; different information under correct inference is compatible with $e=0$ here.

Bomfim and Diebold (1997) show that strategic complementarity magnifies small departures from rational expectations. Hassan and Mertens (2017, Propositions~1.2 and~1.7 of the version of 2016 in the Federal Reserve Bank of San Francisco working paper series) describe informational externalities and the sensitivity of price informativeness to near-rational investment. Sections~\ref{sec:rates}--\ref{sec:nonlinear} distinguish deterministic heterogeneous caps, the network weights of errors, and a specified joint distribution. The phenomenon of amplification itself is established.

Ballester, Calv\'o-Armengol and Zenou (2006, Theorem~1 and Remarks~2--3) link linear-quadratic equilibrium effort to network centrality below a spectral threshold; the marginal effects $\lambda^\top(I-A)^{-1}\mathrm{diag}(\kappa)$ of Section~\ref{sec:nonlinear} are of this type. Golub and Morris (2020) show that, in coordination games on networks with heterogeneous priors, outcomes depend on higher-order average expectations, determined by an interaction structure that combines the network and the agents' beliefs. Ferguson, Maheshwari, Wu and Sastry (2026, Theorem~1) compute a realized-versus-conjectured cost gap in quadratic network games under a symmetric-part bound. Their conditioning term involves the smallest singular value. Zhu and Han (2026, Proposition~2) bound cost ratios for a mean-field Berk--Nash specification. Here we evaluate both equilibrium profiles under one law and vary conditional probabilities within explicit budgets. Extending this to strategic errors about other agents' models remains open.

\subsection*{Why the policy objective matters}

Hansen and Sargent (2001, Section~III, Propositions~1--2) connect constrained and multiplier robust control in an adversarial drift problem under their optimization conditions. Woodford (2010, Sections~2.1--2.3 of the manuscript of 4 August 2009) uses a relative entropy penalty, a forward-looking Phillips curve and linear commitment to derive robust monetary policy. A penalty on endogenous pessimism and a hard cap on each private conditional are different experiments. Section~\ref{sec:regret} asks what is lost by retaining an old optimum. It does not optimize monetary policy in Woodford's model. Akerlof and Yellen (1985) ask whether small deviations from rationality can make significant differences to economic equilibria; Theorems~\ref{thm:loss}, \ref{thm:aggregate} and~\ref{thm:policy} give sharp constants, in the target class, for the contrast between small private losses and large aggregate effects.

\subsection*{Learning and model error}

Marcet and Sargent (1989, Proposition~1) prove almost sure convergence of least-squares coefficients in self-referential linear systems under their assumptions and recurrence or projection into the joint differential equation's basin. Section~\ref{sec:learning} derives a different, global threshold for reported shares. It gives no consistency result for least squares. Uniqueness arguments of this kind for monotone maps are in Kennan (2001) and Krause (1986); the threshold and the application to reported shares are ours.

Fudenberg and Levine (1993, Definition~1 and Theorem~4) allow incorrect off-path beliefs and relate consistent self-confirming play to Nash outcomes under independent unitary beliefs. Esponda and Pouzo (2016, Theorems~1--2) establish existence of Berk--Nash equilibrium in every game of their framework and link stable optimized behavior in perturbed games to beliefs supported on endogenous KL minimizers. Their Theorem~3 has an erratum and is not used. Esponda and Pouzo (2021) extend the framework to misspecified Markov decision processes, and Fudenberg, Lanzani and Strack (2021) characterize the limit points of endogenous misspecified learning.

Esponda, Pouzo and Yamamoto (2021, Theorem~2, as corrected by Theorem~1 of their correction of 2022) describe finite-window tracking by a differential inclusion with a nearby initial condition. Frick, Iijima and Ishii (2020, Theorem~1) already show extreme long-run mislearning from small type-distribution mistakes in social learning. Our comparison adds an attainable heterogeneous path bound and explicit noncommuting limits under different mechanisms. It does not turn \eqref{eq:learning} into Bayesian updating.

Berk (1966) is a foundational source for misspecified posterior asymptotics; we cite it as such and not for a specific theorem. Kleijn and van der Vaart (2006, Theorem~2.1) give concentration about a KL target under iid sampling, testing entropy and prior mass conditions. Endogenous testing in \eqref{eq:bayes} can turn off information. No general misspecified posterior rate follows.

\subsection*{A monopoly comparison}

Wong (2026) evaluates worst surviving profit after experimentation when consumers use a misspecified model. His Result~1 (p.~28) gives a loss under log-linear misspecification. In his Result~3 (pp.~37--38), with exponent misspecification and low-type share $\lambda$, pooling earns $2-\lambda$ versus $\max\{1,2(1-\lambda)\}$, a gain of $\min\{\lambda,1-\lambda\}$. The seller's profit can change in either direction. These examples do not identify a conditional-TV radius or maximize the objective utility loss measured here.

\subsection*{Dynamic welfare bounds}

Lobel and Parr (2024, Theorem~1) bound the difference between the values of one policy run on two Markov decision processes with rewards in $[0,1]$, when for every state the two next-state laws differ by at most $\epsilon_T$ in the $L^1$ norm and the expected rewards differ by at most $\epsilon_R$ (we write $\beta$ for their discount factor):
\[
|V^\pi_s-\hat V^\pi_s|\le\frac{1}{1-\beta}-\frac{1-\epsilon_R}{1-\beta(1-\epsilon_T/2)},
\]
and they show that this bound is attained. Their proof tracks the overlap of the two state distributions, which keeps at least the fraction $1-\epsilon_T/2$ of its mass in each period. With $\epsilon_R=0$, total variation $\eta=\epsilon_T/2$ and values multiplied by $1-\beta$, their bound is exactly $\beta\eta/(1-\beta+\beta\eta)$, the constant-error case of $D_j$ in Section~\ref{sec:transition}. The first assertion of Proposition~\ref{prop:twopolicy} is therefore their overlap argument, with errors that may change with the date and the policy and with rewards that depend on the public history. Lobel and Parr (2024, Section~3.5) also bound the value loss of a policy that is optimal in the approximate model by the sum of two such value errors. What Proposition~\ref{prop:twopolicy} adds is errors that differ by date and policy, the cap at one, and the attaining example: in the class restricted only by the transition caps, the sum of the two largest $D_j$, capped at one, is attained. The formula $F(e)=e/(1-\gamma+\gamma e)$ of Corollary~\ref{cor:row} has the same denominator structure, with $\gamma$ a strategic weight rather than a discount factor.

\subsection*{A check of a welfare bound under misspecified learning}

Ghosh (2025, Theorem~5) compares the objective welfare $W(s,\theta^*)$ of the optimal policy $g(\cdot,\theta^*)$ under correctly specified learning with the welfare $W(s,\theta_*)$ of the policy $g(\cdot,\theta_*)$ at a Berk--Nash parameter $\theta_*$; both are expected discounted utilities under the true transition law $Q$ (his notation; in this text the objective law is written $P$ and $Q$ denotes subjective conditionals). Utility is bounded, strictly concave and continuously differentiable in the action. In version~2 of the preprint, his equation~(17) states, in the sup norm over states,
\[
\|W(\cdot,\theta^*)-W(\cdot,\theta_*)\|\le\frac{2\beta m_0\,(1-e^{-k^*})+m_1c}{1-\beta},
\]
where $m_0$ and $m_1$ bound the absolute values of utility and of marginal utility in the action (his proof uses $|du/dg|$), $c$ bounds $\|g(\cdot,\theta^*)-g(\cdot,\theta_*)\|$ (his $\gamma$), and $k^*$ is the upper bound on the Kullback--Leibler divergence between \mbox{$Q(\cdot\mid s,g(s,\theta_*))$} and \mbox{$Q(\cdot\mid s,g(s,\theta^*))$}. The proof in the appendix of that version uses the Bretagnolle--Huber inequality, which gives $\sqrt{1-e^{-k}}$ in place of $1-e^{-k}$, and an upper bound on a sequence of divergences $\mathrm{KL}_1,\mathrm{KL}_2,\dots$.

The statement of the theorem can be read with $k^*$ a bound on the one-step divergence at the same state. Under that reading, the loss in the worked example of Section~\ref{sec:transition} lies above the right side of this inequality. The example satisfies the hypotheses of his Theorem~5. The state and action spaces are compact, and the true and the subjective laws are continuous in $(s,a)$. The subjective family is a single law, so the parameter set is compact; the true law is absolutely continuous with respect to it, with a density ratio that is bounded by two and continuous in $(s,a)$, because all the probabilities lie in $[0.001,0.999]$; so the decision problem is regular in the sense of his Definitions~2 and~3. It is misspecified, since the true law depends on the action and the model does not. The distribution that puts mass $2/3$ on $(0,0)$ and $1/3$ on $(1,0)$ is a Berk--Nash equilibrium in the sense of his Definition~5: action zero is optimal under the only model at every state, the condition on beliefs holds trivially with one model, and the marginal on $\{0,1\}$ is invariant under the true law at action zero. The standing conditions of his Section~4 also hold: the true law and the model are stochastically increasing in $(s,a)$, utility is increasing in $s$ and supermodular, and a single model is identified. Utility is bounded, jointly strictly concave and continuously differentiable in the action, with $m_0=1$ and $m_1=0.0002$, the bound on $|\partial u/\partial a|$. The two policies are $g(\cdot,\theta^*)\equiv1$ and $g(\cdot,\theta_*)\equiv0$, so $c=1$, and the loss multiplied by $1-\beta$ is $9986003/39970000>0.2498$ in every state. For two Bernoulli laws, $\log x\le x-1$ gives a Kullback--Leibler divergence of at most $(p-q)^2/[q(1-q)]$, so $k^*=1/999$ is a valid bound in either direction. The right side of his (17), multiplied by $1-\beta$, is then $0.002198\ldots<0.0022$, and $0.063398\ldots<0.06342$ with the square root of the proof. Both are far below the loss.

The author has confirmed to us (private communication, December 2026) that $k^*$ in his Theorem~5 is meant as the supremum over dates of the Kullback--Leibler divergences between the distributions of the state under the two policies, as in his proof, and he agrees that the statement can also be read as a one-step divergence at a fixed state. He also tells us that the square root from the Bretagnolle--Huber step is missing from his display~(17) by a slip in transcription. Under his reading there is no conflict. In the example the divergences between the distributions of the state $t$ periods ahead under the two policies tend to $\tfrac13\ln 2\approx0.231$; the right side of his (17) with this value, multiplied by $1-\beta$, is about $0.41$, or $0.91$ with the square root, both above the loss, and the supremum over dates is at least this limit. The point is therefore one of reading, and the author has settled it; what the example shows is that repeated transitions matter. We read version~2 of the preprint (14 March 2025), in which display~(17) has no square root. The paper has since appeared in the \emph{Journal of Political Economy Microeconomics} (see the reference list); we have not seen that version.

\subsection*{A second subjective model}\label{n58:sec-twomodel}

The comparison does not rest on a subjective family with a single law. Add to the worked example of Section~\ref{sec:transition} a second model in which the probability of the next state $1$ is $0.0005+0.997s$, and give both models positive prior mass. Neither model lets the action affect transitions, so action zero is optimal under every belief over the two models, and the two policies and the loss $9986003/39970000>0.2498$ of the comparison above are unchanged. At action zero the first model coincides with the true law, while the second has strictly positive Kullback--Leibler divergence from it in both recurrent states $0$ and $1$. Weighted by the invariant distribution of the state at action zero, which puts mass $2/3$ on state $0$ and $1/3$ on state $1$, the divergence is therefore zero for the first model and positive for the second, so a belief supported on the minimizers of this divergence puts all its mass on the first model. The probabilities of the second model lie in $[0.0005,0.9975]$, and the density ratio of the true law with respect to it is at most four.

\subsection*{A bound that accounts for repeated transitions}\label{n58:sec-coupling}

The overlap argument behind Proposition~\ref{prop:twopolicy} also bounds the welfare difference between two policies under one law when their next-state laws are close.

\begin{proposition}[A coupling bound for two policies]\label{n58:prop-coupling}
Consider one decision maker with discount factor $\beta\in(0,1)$, a fixed true transition law, and a utility $u(s,a)$ with $|u|\le m_0$ and $|\partial u/\partial a|\le m_1$ on an interval of actions. Let $g$ and $\tilde g$ be two stationary policies with $|g(s)-\tilde g(s)|\le c$ at every state, and write $W_g$ and $W_{\tilde g}$ for their expected discounted utilities under the true law. Let $\delta$ bound the total variation between the next-state laws under $g$ and under $\tilde g$ at every state, and put $c_0=\min(2m_0,m_1c)$. Then
\[
(1-\beta)\|W_g-W_{\tilde g}\|_\infty\le\frac{(1-\beta)c_0+2m_0\beta\delta}{1-\beta+\beta\delta}.
\]
\end{proposition}

\begin{proof}
Start the two state paths at the same state and run them under $g$ and under $\tilde g$. At each date at which the two states agree, couple the next states maximally, so that they agree again with probability at least $1-\delta$; once they differ, let them evolve independently. By induction, as in the proof of Proposition~\ref{prop:twopolicy}, the paths agree through date $t$ with probability $p_t\ge(1-\delta)^t$. While the paths agree, the utilities at date $t$ differ by at most $c_0$, by the bound on $|u|$ and the mean value theorem in the action; afterwards they differ by at most $2m_0$. Since $c_0\le2m_0$,
\[
|W_g(s)-W_{\tilde g}(s)|\le\sum_{t\ge0}\beta^t\bigl[c_0p_t+2m_0(1-p_t)\bigr]\le\frac{2m_0}{1-\beta}-\frac{2m_0-c_0}{1-\beta(1-\delta)} .
\]
Multiplying by $1-\beta$ gives $2m_0-(2m_0-c_0)(1-\beta)/(1-\beta+\beta\delta)$, which equals the right side.
\end{proof}

In the worked example, $\delta=0.001$, $c=1$, $m_0=1$ and $m_1=0.0002$, so $c_0=0.0002$ and the right side is about $0.9996$, above the normalized loss $9986003/39970000$. For a bound $k$ on the one-step Kullback--Leibler divergence in either direction, with natural logarithms, Pinsker's inequality gives $\delta=\min(1,\sqrt{k/2})$ as a valid input. The bound uses the one-step closeness of the two laws only through $\delta$, and it accounts for repeated transitions through the factor $(1-\delta)^t$. Proposition~\ref{n58:prop-coupling} works with a one-step total variation bound $\delta$ at every state, while the bound of Ghosh (2025, Theorem~5) works with $k^*$, a supremum over dates of Kullback--Leibler divergences between distributions of the state; these are different quantities, linked only by the Pinsker step above. Santos (2000) treats the term that comes from the gap between two policies when one of them is optimal, in growth models with a twice continuously differentiable return that is concave in the current and the next endogenous state and strongly concave in the next one, an exogenous shock that the choice does not affect, and interior optimal paths. For a computed policy he bounds the distance to the optimal one by a constant times the largest Euler equation residual, and the loss of value by a constant times its square (his Theorem~3.3, under a condition that keeps the computed and the optimal paths close, and his Theorem~3.5, without it, for small residuals); conversely, a policy close to the optimal one loses value of the order of the square of their distance (his Remark~3.6). Proposition~\ref{n58:prop-coupling} and the bound of Ghosh (2025) do not use the optimality of either policy, so their term from the gap between policies, $c_0$ or $m_1c$, is of first order in that gap. The worked example lies outside his class: the action shifts the law of a random next state, and the optimal action lies at the end of the interval of actions. Repeated transitions are what matters in the example.

\subsection*{Constrained choices, shared models and investment that buys information}

The comparisons for the material of Sections~\ref{n3:sec}--\ref{n8:sec8} are made where the results are stated; we collect them here. The upper bound of Theorem~\ref{n3:thm4} combines the coupling of Theorem~\ref{thm:exact} with the familiar sensitivity estimate that divides a change of marginal utility by a curvature bound (Chaudhuri, Monteleoni and Sarwate, 2011, Lemma~7) and with the inversion of a growth function used in quantitative stability analysis (Rachev and R\"omisch, 2002, Remark~2.5); Pratt (1964) and Carroll, Holm and Kimball (2021) compare local and global attitudes to risk and study liquidity constraints and precautionary saving. Whether given posteriors admit a common prior is a linear problem (Rodrigues-Neto, 2012; see also Samet, 1998, and Feinberg, 2000), and Kamenica and Gentzkow (2011) and Arieli, Babichenko, Sandomirskiy and Tamuz (2021) characterize feasible distributions of posteriors; Kajii and Morris (1998, Proposition~5) obtain approximate equilibria with close payoffs for close priors, and the matrix $M_0$ of Theorem~\ref{n4:thm9} has the form of the interaction structure of Golub and Morris (2020). Distorting a productive action to buy information is the active-learning motive of Grossman, Kihlstrom and Mirman (1977) and Easley and Kiefer (1988), with a chosen intensity of experimentation in Moscarini and Smith (2001) and conclusive news in Keller, Rady and Cripps (2005); a belief that survives because the optimal action stops testing is incomplete learning, and the self-confirming behavior of Fudenberg and Levine (1993). Fajgelbaum, Schaal and Taschereau-Dumouchel (2017) describe persistent regimes of high uncertainty and low investment that run through beliefs, and Kara and Y\"uksel (2019) and Simchowitz et al.\ (2021) bound the cost of a wrong prior for the decision maker's own objective or trajectory. What we add is the exact worst case over the class for constrained scalar choices, the factor-two bracket and the expected-visits test for beliefs from one shared model, and, for investment that buys information, exact bounds on the stock built before learning and on the price it leaves, the time-first limit $1-\exp(-1)$, and the order $e$ or $\sqrt e$ of the remaining gap when the investor bears a share of the cleanup cost. We did not find an earlier statement of these bounds.

\subsection*{The series}

This text is Paper~II of the series ``The Limits of Economic Policy''. Paper~I studies when a reform can pass under a monotone voting rule if voters know their own losses and compensation is limited by what successor governments will credibly pay; where that text bounds what a reform can achieve under private information about losses, the present text takes the information structure as given and bounds the effect of errors in agents' conditional probabilities. Paper~III asks how far the prediction of an untried policy can be pinned down by exact data on the policies that have been tried; its bound is the greatest fixed point of a monotone map, while the bound here is the least fixed point of one. In Papers~I, II and III the bounds hold over a class of economies and are attained within it. The series has eight papers, all work in progress; their repositories, and the DOIs (all versions) where they exist, are:

\smallskip
{\raggedright
\noindent Paper~I: \emph{The Limits of Economic Reform: Political Implementability, Private Information, and Credible Compensation}, \url{https://github.com/tatashbar/limits-of-economic-reform}, \href{https://doi.org/10.5281/zenodo.25374272}{doi:10.5281/zenodo.25374272}.\\
Paper~II (this text): \emph{The Limits of Rational Expectations: Belief Misspecification, Equilibrium Robustness, Learning, and Welfare}, \url{https://github.com/tatashbar/limits-of-rational-expectations}, \href{https://doi.org/10.5281/zenodo.25374124}{doi:10.5281/zenodo.25374124}.\\
Paper~III: \emph{The Limits of Policy Counterfactuals: Partial Identification, Strategic Interaction, and Optimal Experimentation}, \url{https://github.com/tatashbar/limits-of-policy-counterfactuals}, \href{https://doi.org/10.5281/zenodo.25372833}{doi:10.5281/zenodo.25372833}.\\
Paper~IV: \emph{The Limits of Economic Aggregation: Heterogeneous Agents, Policy Switching, and Sharp Approximation Bounds}, \url{https://github.com/tatashbar/limits-of-economic-aggregation}, \href{https://doi.org/10.5281/zenodo.25400047}{doi:10.5281/zenodo.25400047}.\\
Paper~V: \emph{The Predictive Limits of Nash Equilibrium: Learning, Information, and Equilibrium Selection}, \url{https://github.com/tatashbar/predictive-limits-of-nash-equilibrium}, \href{https://doi.org/10.5281/zenodo.25400049}{doi:10.5281/zenodo.25400049}.\\
Paper~VI: \emph{The Limits of Market Stability: General Equilibrium and Optimal Price Adjustment under Information Delays}, \url{https://github.com/tatashbar/limits-of-market-stability}, \href{https://doi.org/10.5281/zenodo.25400051}{doi:10.5281/zenodo.25400051}.\\
Paper~VII: \emph{The Limits of Mechanism Design: Communication Constraints, Payment Caps, and Welfare in Multi-Item Auctions}, \url{https://github.com/tatashbar/limits-of-mechanism-design}, \href{https://doi.org/10.5281/zenodo.25400054}{doi:10.5281/zenodo.25400054}.\\
Paper~VIII: \emph{The Limits of AI and the Value of Human Judgment in Economic Policy}, \url{https://github.com/tatashbar/limits-of-ai-and-the-value-of-human-judgment}, \href{https://doi.org/10.5281/zenodo.25435012}{doi:10.5281/zenodo.25435012}.\par}

\section{What is proved and what remains open}\label{sec:open}

The question in its widest form covers any model of rational expectations. The central results here concern all statewise bounded target games under the specified information and modulus restrictions, their extension to constrained scalar choices, beliefs drawn from one shared statistical model, and one model of investment that buys information. Table~\ref{tab:open} records the scope that is proved and what remains open.

\begin{table}[p]
\centering\footnotesize
\begin{tabular}{p{0.2\linewidth}p{0.36\linewidth}p{0.36\linewidth}}
\toprule
\raggedright Topic and status & \raggedright Result and where proved & \raggedright Limit and next step\tabularnewline
\midrule
\raggedright Equilibrium robustness; proved for the class of Section~\ref{sec:frontier} & \raggedright Theorems~\ref{thm:exact} and~\ref{thm:uniform}, Sections~\ref{sec:frontier}--\ref{sec:fixed}. Both directions, existence, selection and a necessary and sufficient uniform gap test (with bounded stake ratios). & \raggedright Extremizers use rich state spaces. Impose fixed priors with full support and test necessity again.\tabularnewline
\addlinespace
\raggedright Rates and moduli; proved for the class & \raggedright Corollary~\ref{cor:row} and Theorem~\ref{thm:network}, Sections~\ref{sec:rates}--\ref{sec:critical}. Exact modulus and costs, optimal powers, exact leading order at critical blocks, slow rates and jumps. & \raggedright The cost program can be nonconvex. Seek reliable approximations for large networks.\tabularnewline
\addlinespace
\raggedright Heterogeneous and correlated errors; proved for caps & \raggedright Sections~\ref{sec:proof}, \ref{sec:rates}--\ref{sec:nonlinear}. Joint frontier, weighted budgets, zero entries and a specified random experiment (an illustration, not a theorem). & \raggedright Section~\ref{n4:sec} treats errors from one shared model; optimization subject to prescribed covariances remains open.\tabularnewline
\addlinespace
\raggedright Dynamics and learning; proved for the adjustment paths, the adaptive rule \eqref{eq:learning} and the test technology of Section~\ref{sec:bayes} & \raggedright Theorems~\ref{thm:path} and~\ref{thm:feedback}, Proposition~\ref{prop:tests}, Sections~\ref{sec:paths}--\ref{sec:bayes}. Exact paths, global threshold, Bayesian testing and limit failures. & \raggedright General endogenous posterior misspecification remains open. Test noisy, partially revealing experiments.\tabularnewline
\addlinespace
\raggedright Welfare and policy; proved under the stated restrictions & \raggedright Theorems~\ref{thm:loss}, \ref{thm:aggregate} and~\ref{thm:policy}, Propositions~\ref{prop:program}, \ref{prop:twopolicy}, \ref{n5:prop-regret} and~\ref{n58:prop-coupling}, Sections~\ref{sec:welfare}--\ref{sec:transition} and~\ref{sec:earlier}. Theorem~\ref{thm:loss} is attained for a downstream agent; \eqref{eq:aggregate} is a supremum over population size; Theorem~\ref{thm:policy} assumes $\kappa=1$ and a peer response $h$ with $h(v)<v$; Proposition~\ref{n5:prop-regret} concerns one decision maker with the same menu under both priors. & \raggedright Arbitrary heterogeneous multiple-equilibrium welfare matching is open. Test fixed networks with restricted policy instruments.\tabularnewline
\addlinespace
\raggedright Constrained choices; proved for the class of Section~\ref{n3:sec} & \raggedright Theorems~\ref{n3:thm4} and~\ref{n3:thm5}, Proposition~\ref{n3:prop6}. Exact two-way frontier with interval constraints and curvature between two convex bounds; uniform test with borrowing limits; sharpness on games with unique equilibria. & \raggedright Scalar actions only; portfolios are not covered. Proposition~\ref{n3:prop6} is a supremum approached with arbitrarily many rare types, not attained.\tabularnewline
\addlinespace
\raggedright Shared models; proved for the information classes of Section~\ref{n4:sec} & \raggedright Proposition~\ref{n4:prop7}, Theorems~\ref{n4:thm8} and~\ref{n4:thm9}. A linear feasibility test; a factor-two bracket, with equality for two response shapes; an expected-visits test for linear peer effects. & \raggedright For general responses only the bracket and a convergent sequence of finite programs, without a stopping rule and not implemented.\tabularnewline
\addlinespace
\raggedright Investment that buys information; proved for one investor and a conclusive test & \raggedright Theorems~\ref{n7:thm16}--\ref{n7:thm19}, Corollary~\ref{n7:cor-central}, Theorem~\ref{n7:thm20}, Section~\ref{n7:sec7}. Optimal investment, the exact price bound at each date, a uniform stability test, the time-first limits, and the prior that maximizes the squared damage (for the test probability $h(a)=a$). & \raggedright The test probability does not depend on the quality, and the initial prior is the only misspecification. Several investors, noisy tests and unknown technologies remain open.\tabularnewline
\addlinespace
\raggedright Sharing cleanup costs; proved for the model of Section~\ref{n8:sec8} & \raggedright Theorems~\ref{n8:thm21}, \ref{n8:thm22} and~\ref{n8:thm23}, Propositions~\ref{n8:prop-path} and~\ref{n8:prop-sqrt}. A bound of order $e$ below an explicit cap, the exact path without tests, the small-error coefficient, and the square-root order with its limiting law. & \raggedright Theorems~\ref{n8:thm22} and~\ref{n8:thm23} give leading terms as the error tends to zero; no bound at a given error with the same constant.\tabularnewline
\bottomrule
\end{tabular}
\caption{What is proved and what remains open.}\label{tab:open}
\end{table}

The limits of the results are these. Every bound is a worst case over a class: the attaining economies use rich state spaces or many rare types, and a given economy can respond much less. Theorems~\ref{n3:thm4} and~\ref{n3:thm5} and Proposition~\ref{n3:prop6} concern scalar actions on intervals, and the saving and risk examples of Section~\ref{n3:sec} are single illustrations from which no general comparative static follows. Theorem~\ref{n4:thm8} is a factor-two bracket in general, with equality only for the two response shapes stated. Sections~\ref{n7:sec7} and~\ref{n8:sec8} concern one investor, a conclusive test whose probability does not depend on the quality, and a wrong initial prior as the only misspecification. The limit $1-\exp(-1)$ of Corollary~\ref{n7:cor-central} is a limit of the worst expected price (Theorem~\ref{n7:thm19} also gives the second moment), with the date taken to infinity before the error goes to zero (at each fixed date the gap tends to zero with the error), for a permanent stock, a test probability equal to the investment, objective quality zero and an investor who pays none of the cleanup cost. Theorem~\ref{n7:thm20} is for $h(a)=a$ only. Theorem~\ref{n8:thm21} is an upper bound of order $e$ for errors below an explicit cap; the exact linear path of Proposition~\ref{n8:prop-path} holds without tests and for $e\le\min\{1/(4\beta),\mu/2\}$, and for large errors the stock can fill to its cap. Theorems~\ref{n8:thm22} and~\ref{n8:thm23} give leading terms as the error tends to zero at fixed primitives; ``of order $e$'' and ``of order $\sqrt e$'' hold only in this asymptotic sense, the constants of Theorem~\ref{n8:thm23} are for a fixed $\eta>0$, and for small $p$ the limiting constants describe only very small errors. Theorems~\ref{n8:thm21}, \ref{n8:thm22} and~\ref{n8:thm23} and Proposition~\ref{n8:prop-sqrt} are proved in the text, but our programs test them only numerically, by dynamic programs on grids. The convergence of the finite planning horizon to the stationary problem is proved in the running text of Section~\ref{n7:sec7} and was tested in one numerical case only.

\section{How this work was carried out}\label{sec:how}

{\sloppy The modeling work in this paper was carried out by the author with the use of two AI systems, \mbox{Astra~6.3} (OpenAI) and \mbox{Claude Fable~5.2} (Anthropic), along with his own AI modeling tool, Economic Modeling Studio (``The Studio''), \url{https://github.com/tatashbar/Economic-Modeling-Studio}, under the author's direction and step-by-step guidance. The author chose the problem, directed the work at each stage, decided which results to pursue and set the standards of verification. Under that direction the results, their proofs and the first version of the text were obtained with Astra; separate checks, made with \mbox{Claude Fable~5.2}, went through the proofs, recomputed the examples and the numbers in exact arithmetic and compared the cited results with their sources, and led to corrections (some statements were restricted to the cases their proofs cover, some summary claims were narrowed to what the theorems show, results stated in running text were made numbered statements, several proofs were written out in full, symbols with two meanings were renamed, credits to earlier work were added and the description of several cited results was corrected). The author has read the statements of the results and followed the overall structure of the proofs, but has not checked every argument line by line. The line-by-line verification was delegated to a second AI system, \mbox{Claude Fable~5.2}, which checked the arguments in separate readings and corrected them where needed. The author is responsible for the content and for any errors. The results have not yet been peer reviewed.\par}

{\sloppy\textbf{Status of the claims:} Every numbered statement is proved in the text; none rests only on a proof sketch, and none is conditional on an unproved hypothesis. The programs recompute the printed numbers and test the statements on examples, with the following strength. Tested, with the printed numbers and examples recomputed, in exact rational arithmetic: Theorem~\ref{thm:exact} (\prog{frontier/exact_error_bound.py}; its test of matching with several equilibria is in floating point), Corollary~\ref{cor:row} (\prog{headline/headline_numbers.py}, \prog{rates/nonlinear_examples.py}), Theorem~\ref{thm:path} (\prog{dynamics/path_bound.py}), Proposition~\ref{prop:tests} (\prog{dynamics/endogenous_tests.py}), Theorem~\ref{thm:loss} (\prog{welfare/downstream_loss_binary_grid.py}, \prog{welfare/welfare_random_tests.py}), Theorem~\ref{thm:aggregate} (\prog{welfare/aggregate_welfare_weighted.py}, \prog{welfare/attaining_networks.py}, \prog{welfare/welfare_numbers.py}), Proposition~\ref{prop:program} (\prog{welfare/finite_program.py}; its reduction of the number of atoms is checked in floating point), Theorem~\ref{thm:policy} (\prog{welfare/attaining_networks.py}, \prog{welfare/welfare_random_tests.py}; a further floating-point search is \prog{welfare/policy_loss_search.py}), Proposition~\ref{prop:twopolicy} (\prog{transitions/two_policy_bound.py}, and \prog{transitions/worked_example.py} for the worked example of Section~\ref{sec:transition} and its comparison in Section~\ref{sec:earlier}, where the numbers with logarithms and exponentials are computed to 50 digits), Proposition~\ref{n5:prop-regret} (\prog{welfare/private_regret_bound.py}), Proposition~\ref{n3:prop6} (\prog{preferences/rare_type_layers.py}; the root $r$ itself in floating point), Proposition~\ref{n4:prop7} (\prog{shared_models/joint_feasibility.py}), Theorem~\ref{n4:thm9} (\prog{shared_models/shared_class_frontier.py}), Theorem~\ref{n7:thm17} (\prog{information/finite_date_bound.py}), Theorem~\ref{n7:thm20} (\prog{information/worst_prior.py}) and Proposition~\ref{n58:prop-coupling} (\prog{transitions/repeated_transition_bound.py}, on random finite problems, with equality on a two-state instance). Tested partly in exact arithmetic and partly in floating point: Theorem~\ref{n3:thm4} (the coupling inequality and the attaining identities exactly, the equilibria of random economies to 40 digits: \prog{preferences/coupling_upper_bound.py}, \prog{preferences/three_label_attainment.py}), Theorem~\ref{n3:thm5} (\prog{preferences/uniform_robustness_intervals.py}), Theorem~\ref{n4:thm8} (the reply bound exactly, the constructions in double precision with tolerance $10^{-9}$: \prog{shared_models/shared_class_frontier.py}), Theorem~\ref{n7:thm16} (the identities of the proof in sympy, equation~\eqref{n7:eq22} against a floating-point Bellman iteration: \prog{information/optimal_investment.py}), Theorem~\ref{n7:thm18} (\prog{information/uniform_price_stability.py}), Theorem~\ref{n7:thm19} and Corollary~\ref{n7:cor-central} (closed forms in sympy, limits to 40 digits: \prog{information/long_run_price.py}, \prog{headline/summary_numbers.py}) and Proposition~\ref{n8:prop-path} (the first-order conditions and the exact shortfall identity in rational arithmetic, \prog{remediation/no_test_exact_path.py}; the large-error example after it is a computed illustration from a dynamic program on a grid). Tested in floating point only: Theorem~\ref{thm:uniform} (\prog{frontier/uniform_test.py}, which checks the sufficiency identity exactly and the inequalities of the splitting argument in floating point), Theorem~\ref{thm:network} (\prog{rates/network_exponents.py}, 80-digit arithmetic on one network with two critical blocks) and Theorem~\ref{thm:feedback} with the limits of Section~\ref{sec:threshold} (\prog{dynamics/feedback_threshold.py}, double precision on random networks; the two-agent numbers and the two-step cycle exactly). Tested only numerically, by dynamic programs on grids for a few parameter sets (such tests are not proofs): Theorem~\ref{n8:thm21} (\prog{remediation/cost_share_bound.py}), Theorem~\ref{n8:thm22} (\prog{remediation/linear_test_slope.py}), Proposition~\ref{n8:prop-sqrt} and Theorem~\ref{n8:thm23} (\prog{remediation/rayleigh_limit.py}); Theorems~\ref{n8:thm22} and~\ref{n8:thm23} are statements about the limit as the error tends to zero, and the programs show the approach at errors down to $10^{-4}$ and $10^{-5}$. Computer-assisted and exact: the interval for the slope in the example of Section~\ref{n8:sec8} (subsection ``Calculating and bounding the price response'') is computed in exact rational arithmetic from a 20-step grid value and the two error bounds proved there (\prog{remediation/slope_certificate.py}). The claims on costs, rates and examples in Sections~\ref{sec:rates} and~\ref{sec:nonlinear} are proved in the running text and recomputed by \prog{rates/cost_function_and_linear_networks.py} and \prog{rates/nonlinear_examples.py}; the two-agent examples of Section~\ref{sec:fixed} are recomputed by \prog{headline/headline_numbers.py}; the examples of Section~\ref{n3:sec} by \prog{preferences/preference_examples.py}, and those of Section~\ref{n4:sec} by \prog{shared_models/cartesian_support_examples.py}, \prog{shared_models/overlapping_signals.py} and \prog{shared_models/fixed_prior_correlated_errors.py}, all exactly; the finite planning horizon of Section~\ref{n7:sec7} by \prog{information/finite_planning_horizon.py} in floating point (its convergence at $\gamma=1$ in one numerical case), and the two-state tests and the welfare formulas of that section by \prog{information/two_state_tests.py} and \prog{information/welfare_and_regret.py}. Not tested by a program: the qualitative statements of Section~\ref{sec:fixed} on a fixed economy and local branches; the convergent sequence of finite programs in Section~\ref{n4:sec}, which is proved but not implemented, and the remark there on real closed fields, which is stated without proof. Figures~\ref{fig:displacement} and~\ref{n7:fig2} are computed in floating point from closed forms (\prog{figures/worst_case_displacement.py}, \prog{figures/permanent_stock.py}, which also checks the closed form of Figure~\ref{n7:fig2} exactly). Quoted from earlier work and not proved here: Brouwer's fixed-point theorem, the implicit function theorem, Carath\'eodory's convex hull theorem, the Perron--Frobenius theorem, the logarithm test for infinite products, maximal coupling, finite linear programming duality, Pinsker's inequality and Jensen's inequality; the results of the works discussed in Section~\ref{sec:earlier} and in the sections they concern are described there and are not used in the proofs.\par}

\textbf{Earlier work:} The robustness of equilibria to small changes in beliefs has been studied for incomplete-information elaborations of complete-information games (Kajii and Morris, 1997; Oyama and Tercieux, 2010; Carlsson and van Damme, 1993) and for essential equilibria under payoff perturbations (Carbonell-Nicolau, 2010). Kajii and Morris (1998) characterize strategically close priors by similar ex ante probabilities together with approximate common knowledge (Monderer and Samet, 1989) of similar conditional probabilities; Chen, Di Tillio, Faingold and Xiong (2017) characterize the strategic impact of misspecified beliefs, and Weinstein and Yildiz (2007) show that predictions robust to small misspecifications of interim beliefs are only those of rationalizability. Perov's vector contraction estimate (stated in Rus and \c{S}erban, 2014, Theorem~1.2) bounds the distance to a fixed point by $(I-S)^{-1}$ times a residual; Dashkovskiy, R\"uffer and Wirth (2007) give a small-gain theorem for networks, and Mironchenko, Kawan and Gl\"uck (2021, Proposition~7.1) show that its uniform version is equivalent to monotone bounded invertibility, which gives the sufficiency half of Theorem~\ref{thm:uniform}; the sufficiency half of Theorem~\ref{n3:thm5} is of the same uniform small-gain type. Parise and Ozdaglar (2019, Theorem~4) bound the movement of network equilibria under parameter changes. Ballester, Calv\'o-Armengol and Zenou (2006) link equilibrium effort to network centrality, and Golub and Morris (2020) relate equilibrium outcomes to higher-order expectations shaped by the network and by agents' priors, through an interaction structure that has the form of the matrix of our expected-visits test. For the curvature bound, dividing a change of marginal utility by a curvature bound is the familiar sensitivity estimate (Chaudhuri, Monteleoni and Sarwate, 2011, Lemma~7) and inverting a growth function is the method of Rachev and R\"omisch (2002); Pratt (1964) and Carroll, Holm and Kimball (2021) compare local and global risk attitudes and study liquidity constraints and precautionary saving. Whether posteriors are consistent with a common prior is a linear question (Rodrigues-Neto, 2012; see also Samet, 1998, and Feinberg, 2000), and Kamenica and Gentzkow (2011) and Arieli, Babichenko, Sandomirskiy and Tamuz (2021) characterize feasible distributions of posteriors. Amplification of small expectational errors by strategic complementarity is shown by Bomfim and Diebold (1997) and Hassan and Mertens (2017), and the question whether small deviations from rationality can make significant differences to equilibria is posed by Akerlof and Yellen (1985). Ferguson, Maheshwari, Wu and Sastry (2026) and Zhu and Han (2026) bound realized-versus-expected costs in quadratic network games with misspecified models. Robust policy under near-rational expectations is studied by Hansen and Sargent (2001) and Woodford (2010). Muth (1961) already discusses deviations from rational forecasts and Lucas (1972) derives a Phillips curve under rational expectations. Misspecified learning and self-confirming play are studied by Marcet and Sargent (1989), Fudenberg and Levine (1993), Esponda and Pouzo (2016, 2021), Esponda, Pouzo and Yamamoto (2021), Fudenberg, Lanzani and Strack (2021), Frick, Iijima and Ishii (2020), Berk (1966) and Kleijn and van der Vaart (2006); Wong (2026) studies monopoly pricing with misspecified consumers, and Ghosh (2025) bounds welfare differences under misspecified Bayesian learning. Uniqueness arguments of the kind used in Theorem~\ref{thm:feedback} for monotone maps are in Kennan (2001) and Krause (1986); the threshold and the application are ours. The tight fixed-policy value bound behind the first assertion of Proposition~\ref{prop:twopolicy}, and the overlap argument behind Proposition~\ref{n58:prop-coupling}, are due to Lobel and Parr (2024); Kara and Y\"uksel (2019) and Simchowitz et al.\ (2021) bound the cost of a wrong prior for one controller. Choosing actions that buy information goes back to Grossman, Kihlstrom and Mirman (1977) and Easley and Kiefer (1988), with a costly intensity of experimentation in Moscarini and Smith (2001) and conclusive news in Keller, Rady and Cripps (2005); Fajgelbaum, Schaal and Taschereau-Dumouchel (2017) study persistent regimes of high uncertainty and low investment. Section~\ref{sec:earlier} also compares, by the worked example of Section~\ref{sec:transition}, with the welfare bound of Ghosh (2025, Theorem~5). What this paper adds: the exact worst-case distance between equilibrium sets under a per-type total-variation cap on conditional probabilities, attained in the class and valid with multiple equilibria, and its extension to constrained scalar choices with bounded curvature; the necessity half of the uniform tests, across networks of growing size; exact leading rates including critical network components; the effect of a common prior or a shared likelihood on the attainable displacement; exact bounds along adjustment and learning paths; exact worst-case welfare and policy-regret bounds; and, for investment that buys a conclusive test, exact bounds on the stock built before learning and on the price it leaves, the time-first limit $1-\exp(-1)$ and the role of $h(a)/a$, and the order $e$ or $\sqrt e$ of the remaining gap when the investor bears a share of future cleanup costs. We read at the source (journal version or an earlier version) Carbonell-Nicolau (2010), Kajii and Morris (1997, and Proposition~5 of the 1998 paper), Oyama and Tercieux (2010), Rus and \c{S}erban (2014), Mironchenko, Kawan and Gl\"uck (arXiv version), Parise and Ozdaglar (arXiv version), Muth (1961), Ballester, Calv\'o-Armengol and Zenou (2006), Golub and Morris (arXiv version), Hassan and Mertens (Federal Reserve Bank of San Francisco working paper 2016-16), Ferguson et al.\ and Zhu and Han (arXiv), Hansen and Sargent (2001), Woodford (2009 manuscript), Marcet and Sargent (1989), Fudenberg and Levine (1993), Esponda and Pouzo (arXiv version of the 2016 paper, and the 2021 paper), the 2022 correction of Esponda, Pouzo and Yamamoto, Frick, Iijima and Ishii (2020), Kleijn and van der Vaart (2006), Wong (2026), Lobel and Parr (2024, arXiv version), Ghosh (2025, version~2 of the preprint), Santos (2000), Chaudhuri, Monteleoni and Sarwate (2011), Rachev and R\"omisch (2002, Remark~2.5), Pratt (1964), Carroll and Kimball (manuscript of 2005), Rodrigues-Neto (2012), Kamenica and Gentzkow (2011), Arieli et al.\ (arXiv version), Moscarini and Smith (2001), Keller, Rady and Cripps (manuscript of 2004), Fajgelbaum, Schaal and Taschereau-Dumouchel (2017), Kara and Y\"uksel (arXiv version) and Simchowitz et al.\ (2021); we know Carlsson and van Damme (1993), Lucas (1972), Bomfim and Diebold (1997), Berk (1966), Monderer and Samet (1989), Chen et al.\ (2017), Weinstein and Yildiz (2007), Dashkovskiy et al.\ (2007), Akerlof and Yellen (1985), Fudenberg, Lanzani and Strack (2021), Krause (1986), Kennan (2001), Samet (1998), Feinberg (2000), Grossman, Kihlstrom and Mirman (1977), Easley and Kiefer (1988) and the journal versions of Carroll, Holm and Kimball (2021) and of Kara and Y\"uksel (2019) only through abstracts, bibliographic records or other works.

{\sloppy\textbf{Programs and saved outputs:} The programs are written in Python~3; they use the standard library and, where they import them, sympy, mpmath, numpy, scipy and matplotlib. They are at \url{https://github.com/tatashbar/limits-of-rational-expectations}, in the folder \texttt{code}, and each runs from the repository root with \texttt{python3 -I -B code/<folder>/<name>.py} and ends with the line \texttt{RESULT: PASS}; the saved outputs are in \texttt{code/outputs}, under the same base names, and \texttt{code/README.md} gives the run time of each. \prog{headline/headline_numbers.py} recomputes the numbers of the introduction, Figure~\ref{fig:displacement} at chosen points and the two-agent examples of Section~\ref{sec:fixed}, and \prog{headline/summary_numbers.py} the numbers of the abstract, the introduction and Section~\ref{sec:open}; \prog{frontier/exact_error_bound.py} tests inequality~\eqref{eq:onestep}, the attaining construction and matching with several equilibria (Theorem~\ref{thm:exact}); \prog{frontier/uniform_test.py} tests Theorem~\ref{thm:uniform}; \prog{rates/cost_function_and_linear_networks.py} checks the cost function, the best constants and the clipped linear networks of Section~\ref{sec:rates}; \prog{rates/nonlinear_examples.py} checks the power, logarithmic, multiple-root, cycle, star and cancellation examples of Section~\ref{sec:nonlinear}; \prog{rates/network_exponents.py} tests Theorem~\ref{thm:network}; \prog{dynamics/path_bound.py} tests Theorem~\ref{thm:path} and the limits after it; \prog{dynamics/feedback_threshold.py} tests Theorem~\ref{thm:feedback} and Section~\ref{sec:threshold} (it runs about ten minutes); \prog{dynamics/endogenous_tests.py} tests Proposition~\ref{prop:tests} and the persistence example; \prog{welfare/downstream_loss_binary_grid.py} tests Theorem~\ref{thm:loss} on all binary laws of a grid; \prog{welfare/aggregate_welfare_weighted.py} checks formula~\eqref{eq:aggregate} with unequal stakes; \prog{welfare/attaining_networks.py} builds the attaining networks of Theorems~\ref{thm:aggregate} and~\ref{thm:policy} and the common-bound example of Section~\ref{sec:regret}; \prog{welfare/welfare_numbers.py} recomputes the welfare numbers; \prog{welfare/welfare_random_tests.py} tests Theorems~\ref{thm:loss}, \ref{thm:aggregate} and~\ref{thm:policy} on random laws; \prog{welfare/finite_program.py} tests Proposition~\ref{prop:program}; \prog{welfare/policy_loss_search.py} searches in floating point for a violation of \eqref{eq:policy}; \prog{welfare/private_regret_bound.py} checks equation~\eqref{n5:eq17}, its attainment by two commitments and the two constants after Proposition~\ref{n5:prop-regret}; \prog{transitions/two_policy_bound.py} tests Proposition~\ref{prop:twopolicy} by enumeration of paths; \prog{transitions/worked_example.py} recomputes the worked example of Section~\ref{sec:transition} and the numbers of its comparison with the bound of Ghosh (2025) in Section~\ref{sec:earlier}; \prog{transitions/repeated_transition_bound.py} tests Proposition~\ref{n58:prop-coupling} and the numbers of the second subjective model; \prog{preferences/coupling_upper_bound.py} tests the upper bound of Theorem~\ref{n3:thm4}; \prog{preferences/three_label_attainment.py} its attainment; \prog{preferences/uniform_robustness_intervals.py} tests Theorem~\ref{n3:thm5}; \prog{preferences/rare_type_layers.py} builds the economies of Proposition~\ref{n3:prop6}; \prog{preferences/preference_examples.py} recomputes the examples on curvature and saving; \prog{shared_models/joint_feasibility.py} tests Proposition~\ref{n4:prop7}; \prog{shared_models/shared_class_frontier.py} tests Theorems~\ref{n4:thm8} and~\ref{n4:thm9} on random models; \prog{shared_models/cartesian_support_examples.py}, \prog{shared_models/overlapping_signals.py} and \prog{shared_models/fixed_prior_correlated_errors.py} recompute the examples of Section~\ref{n4:sec}; \prog{information/optimal_investment.py} tests equation~\eqref{n7:eq22} and Theorem~\ref{n7:thm16}; \prog{information/finite_date_bound.py} tests Theorem~\ref{n7:thm17}; \prog{information/finite_planning_horizon.py} checks the finite planning horizon; \prog{information/uniform_price_stability.py} tests Theorem~\ref{n7:thm18} and the claims on depreciation and growth; \prog{information/long_run_price.py} tests Theorem~\ref{n7:thm19}, the table after it, Corollary~\ref{n7:cor-central} and the numbers of the example with investment $1/100$; \prog{information/two_state_tests.py} checks the experiment with two possible qualities; \prog{information/welfare_and_regret.py} checks equation~\eqref{n7:eq26} and the regrets after it; \prog{information/worst_prior.py} tests Theorem~\ref{n7:thm20} and its example; \prog{remediation/cost_share_bound.py} tests Theorem~\ref{n8:thm21} with grid dynamic programs; \prog{remediation/no_test_exact_path.py} checks Proposition~\ref{n8:prop-path} and computes the large-error example; \prog{remediation/linear_test_slope.py} tests Theorem~\ref{n8:thm22} with grid dynamic programs; \prog{remediation/slope_certificate.py} computes the certified slope interval of Section~\ref{n8:sec8}; \prog{remediation/rayleigh_limit.py} tests Proposition~\ref{n8:prop-sqrt} and Theorem~\ref{n8:thm23} with grid dynamic programs; and \prog{figures/worst_case_displacement.py} and \prog{figures/permanent_stock.py} draw Figures~\ref{fig:displacement} and~\ref{n7:fig2}. All programs together run about forty minutes. The proofs establish the results; the programs check the computed statements and test the theorems on examples.\par}

\end{document}